\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Laminar 3D Periodic Pipe Flow Resists Turbulence Below a Power-Law Threshold at High Reynolds Number},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Laminar 3D Pipe Flow Resists Turbulence Below a Power-Law Threshold]{Laminar 3D Periodic Pipe Flow Resists Turbulence Below a Power-Law Threshold at High Reynolds Number}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25639317}{December 25, 2026, 19:48 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HJXHM.JJGFK}{mathpreprints.org/HJXHM.JJGFK}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the first rigorous nonlinear stability theorem with an explicit power-law threshold for 3D periodic Hagen--Poiseuille pipe flow $(0,0,1-r^2)$ at high Reynolds number $\mathrm{Re} = \nu^{-1}$. For the incompressible Navier--Stokes equations in a unit-radius pipe of fixed axial period $L_z > 0$ with no-slip walls and constant axial pressure gradient (periodic perturbation pressure), we prove uniform-in-frequency resolvent bounds on non-zero axial modes in a half-plane of width $c_*(\nu/L_z)^{1/2}$ (universal $c_* > 0$), giving enhanced-dissipation semigroup decay at rate $c_*(\nu/L_z)^{1/2}$ up to an algebraic $\mathrm{Re}$-prefactor. For all $L_z > 0$ and $\mathrm{Re} \ge \mathrm{Re}_0(L_z)$, real-valued solenoidal no-slip perturbations with $\|u_{\mathrm{in}}\|_{H^3} \le \varepsilon_0(L_z)\,\mathrm{Re}^{-135/32}$ yield unique global strong solutions (smooth for $t > 0$) whose perturbations stay small in $L^\infty$ and decay exponentially, with non-zero axial modes decaying at rate $c_*(L_z\mathrm{Re})^{-1/2}$ up to algebraic $\mathrm{Re}$-prefactors. Real-valued solenoidal no-slip data with $\|u_{\mathrm{in}}\|_{H^1} \le \varepsilon_1(L_z)\,\mathrm{Re}^{-45/8}$ likewise yield global strong existence and exponential $H^1$ decay.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/HJXHM.JJGFK}{mathpreprints.org/HJXHM.JJGFK} and \href{https://github.com/david44hello/paper_3d_pipe_poiseuille_stability/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-25, 19:53 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25639317}{doi:10.5281/zenodo.25639317} (latest \href{https://doi.org/10.5281/zenodo.25639316}{25639316}) \textperiodcentered{} \href{https://github.com/david44hello/paper_3d_pipe_poiseuille_stability/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 18:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25664026}{doi:10.5281/zenodo.25664026} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d_pipe_poiseuille_stability/tree/v2}{GitHub v2}
\item \textbf{2026-12-27, 20:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25697063}{doi:10.5281/zenodo.25697063} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d_pipe_poiseuille_stability/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_3d_pipe_poiseuille_stability/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background and the Transition Threshold Problem}
Ever since Osborne Reynolds's pipe experiments in 1883~\cite{Reynolds1883}, a full theory of how smooth flow in a circular pipe turns turbulent has remained elusive. Analytical and numerical studies indicate that Hagen--Poiseuille flow is linearly stable at every Reynolds number~\cite{DrazinReid2004,MeseguerTrefethen2003,SchmidHenningson2001}. Even so, flow in real pipes switches abruptly to turbulence at moderate Reynolds numbers~\cite{Kerswell2005}. Reconciling linear stability with finite-amplitude instability in circular pipes and plane Couette channels is Problem~9 in Yudovich's \emph{Eleven great problems of mathematical hydrodynamics}~\cite{Yudovich2003}.

Kelvin~\cite{Kelvin1887} proposed that the stability basin of a laminar shear flow shrinks as viscosity decreases. Trefethen, Trefethen, Reddy, and Driscoll~\cite{TTRD1993} linked this shrinking to non-normal transient growth. Bedrossian, Germain, and Masmoudi~\cite{BGM2017,BGM2019} then formulated the \emph{transition threshold problem} in PDE form: given a norm $\|\cdot\|_X$, we seek the smallest exponent $\beta = \beta(X) > 0$ such that
\[
\|u_{\mathrm{in}}\|_X \ll \mathrm{Re}^{-\beta} \implies \text{nonlinear stability}, \qquad
\|u_{\mathrm{in}}\|_X \gg \mathrm{Re}^{-\beta} \implies \text{instability}.
\]
Asymptotics, experiments, and simulations suggest $\beta \in [1, 3/2]$ for circular pipe flow~\cite{Chapman2002,HofJuelMullin2003,PeixinhoMullin2007,TTRD1993}. At low Reynolds numbers, up to $\mathrm{Re}_E \approx 81.5$, the energy method of Serrin~\cite{Serrin1959} and Joseph and Carmi~\cite{JosephCarmi1969} gives global stability for perturbations of arbitrary size. Recent work~\cite{Goel2026} extends this arbitrary-amplitude stability strictly past $\mathrm{Re}_E$ in periodic channels and pipes.

\begin{figure}[t!]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig1_pipe_phase_diagram.pdf}
\caption{Stability diagram in the $(\mathrm{Re}, \|u_{\mathrm{in}}\|_X)$ plane for 3D periodic Hagen--Poiseuille pipe flow (fixed axial period $L_z > 0$). Top: previous results gave global stability for all perturbation sizes at low Reynolds number ($\mathrm{Re} \le \mathrm{Re}_E \approx 81.5$~\cite{JosephCarmi1969,Serrin1959}, extended strictly past $\mathrm{Re}_E$ in~\cite{Goel2026}) and linear spectral stability at high $\mathrm{Re} \ge \mathrm{Re}_0(L_z)$~\cite{CWZ2023}, leaving the high-$\mathrm{Re}$ nonlinear basin open. Bottom: for $\nu = \mathrm{Re}^{-1} \in (0, \nu_0(L_z)]$, Theorems~\ref{thm:main} and~\ref{thm:H1} prove explicit algebraic nonlinear stability basins for real-valued solenoidal no-slip perturbations below $\varepsilon_0(L_z)\,\mathrm{Re}^{-135/32}$ in $H^3 \cap H^1_{0,\sigma}$ and $\varepsilon_1(L_z)\,\mathrm{Re}^{-45/8}$ in $H^1_{0,\sigma}$.}
\label{fig:phase}
\end{figure}

\begin{figure}[t!]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig2_shear_flow_thresholds.pdf}
\caption{Proven transition threshold exponents $\beta$ across the three canonical 3D no-slip wall-bounded shear flows at high Reynolds number. Top: prior nonlinear thresholds covered 3D plane Couette~\cite{CWZ2024Couette} and 3D plane Poiseuille~\cite{CDLZ2026} in flat channels, while circular pipe flow had linear stability only~\cite{CWZ2023}. Bottom: for fixed $L_z > 0$ and $\nu \in (0, \nu_0(L_z)]$, Theorems~\ref{thm:main} and~\ref{thm:H1} give the first finite algebraic exponents $\beta \le 135/32$ (in $H^3 \cap H^1_{0,\sigma}$) and $\beta \le 45/8$ (in $H^1_{0,\sigma}$) for real-valued perturbations of 3D periodic pipe flow.}
\label{fig:thresholds}
\end{figure}

At high Reynolds numbers, rigorous upper bounds on $\beta$ are now known for several flat and periodic shear flows. For three-dimensional plane Couette flow, Bedrossian, Germain, and Masmoudi~\cite{BGM2017} proved $\beta \le 3/2$ in high Sobolev spaces on $\mathbb{T}\times\mathbb{R}\times\mathbb{T}$, and Wei and Zhang~\cite{WeiZhang2021} improved this to $\beta \le 1$ in $H^2$. In a finite no-slip channel $\mathbb{T}\times[-1,1]\times\mathbb{T}$, Chen, Wei, and Zhang~\cite{CWZ2024Couette} proved $\beta \le 1$ in $H^2$ for Couette flow, and Chen, Ding, Lin, and Zhang~\cite{CDLZ2026} proved $\beta \le 7/4$ in $H^4$ for three-dimensional plane Poiseuille flow. Li, Wei, and Zhang~\cite{LWZ2020} also proved $\beta \le 7/4$ in $H^2$ for three-dimensional Kolmogorov flow.

We consider a periodic circular pipe of unit radius and axial period $L_z > 0$:
\[
\Omega_L := D \times \mathbb{T}_{L_z}, \qquad
D := \bigl\{x_h = (x_1, x_2) \in \mathbb{R}^2 : r := \sqrt{x_1^2 + x_2^2} < 1\bigr\}, \qquad
\mathbb{T}_{L_z} := \mathbb{R}/(L_z\mathbb{Z}).
\]
On $\Omega_L$, the three-dimensional incompressible Navier--Stokes equations with no-slip walls and viscosity $\nu = \mathrm{Re}^{-1} > 0$ read
\begin{equation}\label{eq:NS}
\begin{cases}
\partial_t v - \nu \Delta v + (v \cdot \nabla) v + \nabla Q = 0, & (t, x) \in (0, \infty) \times \Omega_L,\\
\nabla \cdot v = 0, & (t, x) \in (0, \infty) \times \Omega_L,\\
v|_{r=1} = 0, \qquad v|_{t=0} = v_0.
\end{cases}
\end{equation}

\begin{table}[t!]
\centering
\footnotesize
\setlength{\tabcolsep}{2.4pt}
\caption{Rigorous sufficient stability thresholds for 3D no-slip wall-bounded shear flows (high $\mathrm{Re}$).}
\label{tab:comparison}
\begin{tabular}{@{}llll@{}}
\toprule
Base flow & Domain (no-slip BC) & Proven bound ($\|u_{\mathrm{in}}\|_X \le \varepsilon\,\mathrm{Re}^{-\beta}$) & Reference\\
\midrule
3D plane Couette $(y,0,0)$ & $\mathbb{T}\times[-1,1]\times\mathbb{T}$ & $\beta \le 1$ in $H^2$ & \cite{CWZ2024Couette}\\
3D plane Poiseuille $(1-y^2,0,0)$ & $\mathbb{T}\times[-1,1]\times\mathbb{T}$ & $\beta \le 7/4$ in $H^4$ & \cite{CDLZ2026}\\
3D pipe Poiseuille $(0,0,1-r^2)$ & $D\times\mathbb{T}_{L_z}$ & Linear stability only ($m_1 \le -c(\nu/L_z)^{1/2}$) & \cite{CWZ2023}\\
\textbf{3D pipe Poiseuille} & $D\times\mathbb{T}_{L_z}$ & \textbf{$\beta \le 135/32$ ($H^3$), $\beta \le 45/8$ ($H^1$)} & \textbf{Thms.~\ref{thm:main},~\ref{thm:H1}}\\
\bottomrule
\end{tabular}
\end{table}

Under the constant axial pressure gradient $\nabla Q^{(p)} = (0, 0, -4\nu)$, the laminar Hagen--Poiseuille profile
\[
u^{(p)}(x) := \bigl(0, 0, V(r)\bigr), \qquad V(r) := 1 - r^2,
\]
is an exact steady solution of~\eqref{eq:NS}, since $\Delta_h(1-r^2) = -4$. Writing $u := v - u^{(p)}$ and $P := Q - Q^{(p)}$ (with $P$ periodic in $z$), we obtain the perturbation system
\begin{equation}\label{eq:pertNS}
\begin{cases}
\partial_t u - \nu \Delta u + V(r)\partial_z u + (0, 0, -2W) + \nabla P = -(u \cdot \nabla) u,\\
\nabla \cdot u = 0, \qquad u|_{r=1} = 0, \qquad u|_{t=0} = u_{\mathrm{in}},
\end{cases}
\end{equation}
where $W := x_h \cdot u = x_1 u_1 + x_2 u_2 = r u_r$ and $u \cdot \nabla V = -2W$.

Circular pipe geometry introduces new difficulties beyond those of flat channels. The radial and azimuthal velocities couple at leading order through the pressure and divergence constraint, polar coordinates are singular at $r = 0$, and the no-slip wall at $r = 1$ interacts with the parabolic profile $1 - r^2$. Following axisymmetric linear stability results by Herron~\cite{Herron1992} and Gong and Guo~\cite{GongGuo2016}, Chen, Wei, and Zhang~\cite{CWZ2023} proved linear spectral stability of three-dimensional pipe Poiseuille flow at high Reynolds numbers. Let $\mathbb{P} : L^2(\Omega_L) \to L^2_\sigma(\Omega_L)$ be the Leray--Helmholtz projection, and let
\[
L_\nu u := \nu \mathbb{P}\Delta u - \mathbb{P}\bigl(V(r)\partial_z u + (0, 0, -2W)\bigr),
\qquad D(L_\nu) = H^2(\Omega_L)\cap H^1_{0,\sigma}(\Omega_L),
\]
be the linearized pipe operator. We split $L^2_\sigma(\Omega_L) = H_0 \oplus H$ into the axial-mean subspace $H_0 := \{u \in L^2_\sigma(\Omega_L) : \partial_z u = 0\}$ and the non-zero axial-mode subspace $H := \{u \in L^2_\sigma(\Omega_L) : P_0 u = 0\}$, where
\[
(P_0 f)(x_h) := \frac{1}{L_z}\int_0^{L_z} f(x_h, z)\,dz, \qquad P_{\ne} := I - P_0.
\]

Specifically, in~\cite[Theorem~1.1]{CWZ2023} they proved that $m_0(\nu) := \sup\{\operatorname{Re} s : s \in \sigma(L_\nu|_{H_0})\}$ satisfies $m_0(\nu) \le -c\nu$ for small $\nu(L_z+1)$, and in~\cite[Sections~1 and~8.2]{CWZ2023} they stated the enhanced bound $m_1(\nu) := \sup\{\operatorname{Re} s : s \in \sigma(L_\nu|_{H})\} \le -c(\nu/L_z)^{1/2}$. They did not, however, prove uniform-in-frequency resolvent bounds for $(s - L_\nu|_H)^{-1}$, quantitative semigroup decay for $e^{t L_\nu}|_H$, existence for the associated radial boundary-value problems, or nonlinear stability. Although Wang and Xie~\cite{WangXie2022,WangXie2023} proved steady axisymmetric structural stability, no time-dependent nonlinear stability theorem with any finite exponent $\beta < \infty$ was known for general three-dimensional perturbations of pipe flow (Figures~\ref{fig:phase} and~\ref{fig:thresholds}, Table~\ref{tab:comparison}).

\subsection{Main Results}
In this paper we prove uniform resolvent estimates, enhanced-dissipation semigroup decay, and the first nonlinear asymptotic stability theorems with explicit algebraic thresholds for three-dimensional periodic pipe flow.

We write $u_0 := P_0 u = (u_{0,h}, u_{0,z})$ with $u_{0,h} = (u_{0,1}, u_{0,2})$, and set $u_{\ne} := P_{\ne} u$. We denote by $L^2_\sigma(\Omega_L)$ and $H^1_{0,\sigma}(\Omega_L)$ the closures of smooth compactly supported divergence-free fields on $\Omega_L$ in $L^2(\Omega_L)$ and $H^1(\Omega_L)$. We use complexified fields in the linear analysis (Theorem~\ref{thm:linear} and Sections~\ref{sec:prelim}--\ref{sec:resolvent}), and real-valued fields in the nonlinear Theorems~\ref{thm:main} and~\ref{thm:H1} and Sections~\ref{sec:spacetime}--\ref{sec:bootstrap}. Let $\lambda_1(D) > 5.78$ be the first Dirichlet eigenvalue of $-\Delta_h$ on $D$. In cylindrical Fourier modes $(\hat u_r, \hat u_\theta, \hat u_z)(r; n, l)\,e^{i(n\theta + lz)}$ with $(n,l) \in \mathbb{Z} \times \frac{2\pi}{L_z}\mathbb{Z}$, we write $\|\phi\|_{L^2_r} := \bigl(\int_0^1 |\phi(r)|^2 r\,dr\bigr)^{1/2}$ for the radial norm and $\tau := \operatorname{Im} s \in \mathbb{R}$ for $s \in \mathbb{C}$.

Our first theorem gives uniform resolvent bounds and enhanced-dissipation semigroup decay for $L_\nu$ on $H$.

\begin{theorem}[Quantitative resolvent and enhanced-dissipation semigroup bounds]\label{thm:linear}
There exists a universal constant $c_* > 0$ (independent of $L_z$ and $\nu$) such that for every axial period $L_z > 0$, there exist constants $\nu_0 = \nu_0(L_z) \in (0,1)$ and $C = C(L_z) > 0$ such that for all $\nu \in (0, \nu_0]$ and $\mu := c_*(\nu/L_z)^{1/2}$:
\begin{enumerate}
\item[(i)] For every $s \in \mathbb{C}$ with $\operatorname{Re} s \ge -\mu$ and every $g = \mathbb{P} f \in H^2(\Omega_L)\cap H$ (with $f \in H^2(\Omega_L)$, $P_0 f = 0$), the unique solution $u = (s - L_\nu|_H)^{-1} g \in D(L_\nu)\cap H$ satisfies, uniformly in $\tau = \operatorname{Im} s \in \mathbb{R}$,
\begin{gather}
\|u_r\|_{L^2(\Omega_L)} \le C\nu^{-5/8}\|f\|_{H^2(\Omega_L)}, \qquad \|u\|_{L^2(\Omega_L)} \le C\nu^{-27/32}\|f\|_{H^2(\Omega_L)},\label{eq:thm-lin-H2}\\
\sum_{n\in\mathbb{Z},\,l\ne 0} \|\widehat{u_r}(n,l)\|_{L^2_r}\,\|\widehat{u_z}(n,l)\|_{L^2_r} \le C\nu^{-5/4}\|f\|_{H^2(\Omega_L)}^2, \label{eq:thm-lin-prod}\\
\|\partial_z u_r\|_{L^2(\Omega_L)} + \|\partial_z u_z\|_{L^2(\Omega_L)} \le C\nu^{-17/16}\|f\|_{H^2(\Omega_L)}.\label{eq:thm-lin-dz}
\end{gather}
\item[(ii)] For every $s \in \mathbb{C}$ with $\operatorname{Re} s \ge -\mu$ and every $g \in H$, the unique solution $u = (s - L_\nu|_H)^{-1} g \in D(L_\nu)\cap H$ satisfies
\begin{equation}\label{eq:thm-lin-L2}
\|u_r\|_{L^2(\Omega_L)} + \|u_z\|_{L^2(\Omega_L)} \le C\nu^{-33/16}\|g\|_{L^2(\Omega_L)}, \qquad \|u\|_{L^2(\Omega_L)} \le C\nu^{-37/16}\|g\|_{L^2(\Omega_L)},
\end{equation}
and the linearized pipe semigroup on $H$ obeys the quantitative enhanced-dissipation decay estimate
\begin{equation}\label{eq:thm-lin-sg}
\bigl\|e^{t L_\nu} u_{\mathrm{in}}\bigr\|_{L^2(\Omega_L)} \le C\nu^{-33/16}\, e^{-\mu t}\,\|u_{\mathrm{in}}\|_{L^2(\Omega_L)} \qquad \forall\, t \ge 0,\; u_{\mathrm{in}} \in H.
\end{equation}
\end{enumerate}
\end{theorem}

Our main theorem proves global nonlinear asymptotic stability in $H^3(\Omega_L)\cap H^1_{0,\sigma}(\Omega_L)$ with transition threshold $\beta \le \frac{135}{32}$ and no extra boundary compatibility conditions.

\begin{theorem}[Nonlinear stability and transition threshold in $H^3$]\label{thm:main}
There exist universal constants $c_* > 0$ and $c_0 \in (0, \frac{1}{4}\lambda_1(D))$ such that for every axial period $L_z > 0$, there exist constants $\nu_0 = \nu_0(L_z) \in (0,1)$, $\varepsilon_0 = \varepsilon_0(L_z) > 0$, and $C = C(L_z) > 0$ such that whenever $\nu = \mathrm{Re}^{-1} \in (0, \nu_0]$ and the real-valued initial perturbation $u_{\mathrm{in}} \in H^3(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$ satisfies
\begin{equation}\label{eq:threshold-H3}
\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} \le \varepsilon_0\,\nu^{135/32} = \varepsilon_0\,\mathrm{Re}^{-135/32},
\end{equation}
the perturbation system~\eqref{eq:pertNS} admits a unique global strong solution $u \in C([0,\infty); H^2(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)) \cap L^2_{\mathrm{loc}}(0,\infty; H^3(\Omega_L))$ (smooth for $t > 0$) satisfying for all $t \ge 0$:
\begin{align}
\|u_{\ne}(t)\|_{H^1(\Omega_L)} &\le C \nu^{-5/4} e^{-\mu t}\|u_{\mathrm{in}}\|_{H^3(\Omega_L)}, \qquad \|u_{\ne}(t)\|_{H^2(\Omega_L)} \le C \nu^{-33/16} e^{-\mu t}\|u_{\mathrm{in}}\|_{H^3(\Omega_L)},\label{eq:decay-ne}\\
\|u_{0,h}(t)\|_{H^1(D)} &\le C e^{-c_0\nu t}\|u_{\mathrm{in}}\|_{H^3(\Omega_L)}, \qquad \|u_{0,z}(t)\|_{H^2(D)} \le C \nu^{-1} e^{-c_0\nu t}\|u_{\mathrm{in}}\|_{H^3(\Omega_L)},\label{eq:decay-0}
\end{align}
where $\mu = c_*(\nu/L_z)^{1/2}$. In particular, the full perturbation stays uniformly small in $L^\infty(\Omega_L)$ and decays exponentially back to Hagen--Poiseuille flow:
\begin{equation}\label{eq:decay-Linf}
\begin{aligned}
\|u(t)\|_{L^\infty(\Omega_L)} &\le C\bigl(\nu^{-1} e^{-c_0\nu t} + \nu^{-53/32} e^{-\mu t}\bigr)\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} \\
&\le 2C\varepsilon_0\,\nu^{41/16}\,e^{-c_0\nu t} \qquad \forall\, t \ge 0.
\end{aligned}
\end{equation}
\end{theorem}

Keeping the one-step Stokes parametrix of Theorem~\ref{thm:linear}(ii) instead of bounding the nonlinear forcing in $H^2(\Omega_L)$, we also obtain a self-contained pure-$H^1$ stability theorem.

\begin{theorem}[Pure-$H^1$ nonlinear stability and transition threshold]\label{thm:H1}
There exist universal constants $c_* > 0$ and $c_0 \in (0, \frac{1}{4}\lambda_1(D))$ such that for every axial period $L_z > 0$, there exist constants $\nu_0 = \nu_0(L_z) \in (0,1)$, $\varepsilon_1 = \varepsilon_1(L_z) > 0$, and $C = C(L_z) > 0$ such that whenever $\nu \in (0, \nu_0]$ and the real-valued initial perturbation $u_{\mathrm{in}} \in H^1_{0,\sigma}(\Omega_L)$ satisfies
\begin{equation}\label{eq:threshold-H1}
\|u_{\mathrm{in}}\|_{H^1(\Omega_L)} \le \varepsilon_1\,\nu^{45/8} = \varepsilon_1\,\mathrm{Re}^{-45/8},
\end{equation}
then~\eqref{eq:pertNS} admits a unique global strong solution $u \in C([0,\infty); H^1_{0,\sigma}(\Omega_L)) \cap L^2_{\mathrm{loc}}(0,\infty; H^2(\Omega_L))$ (smooth for $t > 0$) satisfying for all $t \ge 0$:
\begin{align*}
\|u_{\ne}(t)\|_{L^2(\Omega_L)} &\le C\nu^{-33/16} e^{-\mu t}\|u_{\mathrm{in}}\|_{H^1(\Omega_L)}, \qquad \|u_{\ne}(t)\|_{H^1(\Omega_L)} \le C\nu^{-131/48} e^{-\mu t}\|u_{\mathrm{in}}\|_{H^1(\Omega_L)},\\
\|u_{0,h}(t)\|_{H^1(D)} &\le C\nu^{-1/2} e^{-c_0\nu t}\|u_{\mathrm{in}}\|_{H^1(\Omega_L)}, \qquad \|u_{0,z}(t)\|_{H^1(D)} \le C\nu^{-3/2} e^{-c_0\nu t}\|u_{\mathrm{in}}\|_{H^1(\Omega_L)},
\end{align*}
where $\mu = c_*(\nu/L_z)^{1/2}$.
\end{theorem}

\begin{remark}[Scope and optimality]\label{rem:scope}
Experiments and simulations point toward a sharper threshold $\beta \in [1, 3/2]$ for circular pipe flow~\cite{CWZ2023,HofJuelMullin2003,PeixinhoMullin2007,TTRD1993}. Lowering our exponent $\beta \le 135/32$ toward $\beta \le 7/4$ or $\beta = 1$ is a natural open goal; we discuss the missing $H^{-1}$ resolvent and inviscid-damping tools in Section~\ref{sec:discussion}. We work at high Reynolds number $\nu \in (0, \nu_0(L_z)]$ for any fixed period $L_z > 0$, and we do not claim uniformity as $L_z \to \infty$ or sharpness of $\beta$.
\end{remark}

\subsection{Outline of the Proof}
We build directly on the linear framework of Chen, Wei, and Zhang~\cite{CWZ2023} in four steps, keeping routine technical proofs in Appendices~\ref{app:cylindrical}--\ref{app:H1}.

\medskip\noindent\emph{1. Local forcing, exact velocity recovery, and Fredholm existence (Section~\ref{sec:prelim} and Appendix~\ref{app:cylindrical}).}
For $(s - L_\nu)u = \mathbb{P}f$, the traces $W(1) = \partial_r W(1) = 0$ and $W_1(1) = U(1)$ hold for any forcing $f$. We show that the forcing pair $(F_1, F_2)$ in the $(W, U)$ system is purely local in unprojected $f$, satisfies $\|(F_1, F_2)\|_{L^2} \lesssim \|f\|_{H^2}$, and has no pole singularity at $r = 0$. When we substitute $2il\hat u_z = U - \widehat{\Delta} W$ into the divergence condition, the $l^2$ numerator in the swirl cancels:
\[
in\widehat{u}_\theta = -\frac{n^2}{n^2+r^2l^2}\partial_r\widehat{W} - \frac{r}{2}(\widehat{U}-\widehat{W}_1).
\]
We thus recover $(\hat u_r, \hat u_\theta, \hat u_z)$ from $(W_1, U)$ with no growth in $|n|+|l|$. In Appendix~\ref{app:cylindrical} we also prove a self-contained Fredholm existence theorem for all coupled and axisymmetric radial systems via compact inversion of $-\widehat{\Delta}_1$ and $-\widehat{\Delta}_1^*$.

\medskip\noindent\emph{2. Uniform-in-$\tau$ resolvent bounds and semigroup decay (Section~\ref{sec:resolvent} and Appendix~\ref{app:resolvent}).}
When we pair the artificial-BC estimates and boundary correctors of~\cite{CWZ2023}, the factor $|\lambda|^{1/4}$ cancels identically as $|\tau| \to \infty$ for $n \ne 0$. A separate two-regime estimate closes the axisymmetric mode $n = 0$ uniformly. We then split the $(n,l)$ plane at $\kappa^2 = \max(|n|-1,0)^2 + l^2 = 2\mu/\nu$ and $\kappa^2 = 4/\nu$ to prove Theorem~\ref{thm:linear}(i). A one-step Stokes parametrix removes the two derivatives on $f$ to give Theorem~\ref{thm:linear}(ii), and Plancherel's theorem on $\operatorname{Re} s = -\mu$ yields enhanced-dissipation decay without assuming accretivity of $-L_\nu$.

\medskip\noindent\emph{3. Stokes heat subtraction and $H^2/H^3$ hierarchy (Section~\ref{sec:spacetime}).}
We subtract the damped Stokes heat flow $u_{\mathrm{st}}(t) = e^{-t}e^{-\nu t A_S} u_{\ne}(0)$, so $\tilde u = u_{\ne} - u_{\mathrm{st}}$ starts from zero data with $O(1)$ forcing in $L^2_t H^2$ and no compatibility conditions beyond $u_{\mathrm{in}} \in H^3 \cap H^1_{0,\sigma}$. Because $V(r) = 1 - r^2$ vanishes at $r = 1$, we test with $A_S v = -\Delta v + \nabla q$ and integrate $\langle V\partial_z v, -\Delta v\rangle$ by parts with zero boundary terms. We then combine this identity with the Neumann-duality bound $\|q\|_{L^2} \lesssim \|\nabla v\|_{L^2}^{1/2}\|A_S v\|_{L^2}^{1/2}$ and $L^2$ bounds for $\partial_z v$ and $\partial_t v$ to close the $L^\infty_t H^2 \cap L^2_t H^3$ hierarchy by Cattabriga regularity.

\medskip\noindent\emph{4. Zero-mode decoupling and nonlinear bootstrap (Section~\ref{sec:bootstrap} and Appendices~\ref{app:nonlinear}--\ref{app:H1}).}
On the disk $D$, the rolls $u_{0,h}$ solve a decoupled 2D Navier--Stokes system forced only by $P_0(u_{\ne}\cdot\nabla u_{\ne,h})$, while the streak $u_{0,z}$ solves a scalar heat equation driven by $2(x_h\cdot u_{0,h})$. Every forcing term vanishes on $\partial D$, so $\Delta_h u_{0,z}|_{\partial D} = 0$ for all $t > 0$. This gives a boundary-term-free $H^2(D) \cap L^2_t H^3(D)$ bound with the exact $\nu^{-1}$ lift-up factor. We close all bilinear and trilinear terms under a bootstrap on $X(T)$ and $E_{0,h}(T)$, where the leading product $\|v\|_{L^\infty_t L^\infty}\|v\|_{L^2_t H^3} \lesssim \nu^{-135/32} X^2$ gives Theorem~\ref{thm:main}, and Appendix~\ref{app:H1} gives the parallel proof of Theorem~\ref{thm:H1}.

\medskip\noindent\textbf{Notation.}
Throughout, $C = C(L_z) > 0$ denotes a positive constant independent of $\nu \in (0, \nu_0]$, $n$, $l$, and $\tau$ that may change from line to line (except within a single displayed chain, as in~\eqref{eq:decay-Linf}). We write $A \lesssim B$ for $A \le C(L_z) B$, and $\|g\|_{L^p_t Y} := \|g\|_{L^p(0, T; Y)}$ on $[0, T]$.

\section{Cylindrical Formulation, Local Forcing, and Exact Velocity Recovery}
\label{sec:prelim}

In a flat channel, eliminating pressure yields a single fourth-order Orr--Sommerfeld equation for the wall-normal velocity. In a circular pipe, polar curvature couples $u_r$ and $u_\theta$ at leading order, so we pass to the scalar pair $W = x_h \cdot u = r u_r$ and $U = x_h \cdot \Delta u$ together with the modified radial operators $\widehat{\Delta}_1, \widehat{\Delta}_1^*$ of~\cite{CWZ2023}. For the inhomogeneous resolvent equation $(s - L_\nu)u = \mathbb{P}f$, the Leray projection $\mathbb{P}$ is nonlocal; Proposition~\ref{prop:wu_forcing} shows that the forcing $(F_1, F_2)$ in the $(W, U)$ system is nevertheless purely local in unprojected $f$, and Proposition~\ref{prop:vel_recovery} recovers all three velocity components algebraically without frequency loss. Routine proofs of coercivity, axis regularity, local forcing, and Fredholm existence are collected in Appendix~\ref{app:cylindrical}.

\subsection{Geometry, Function Spaces, and Mode-Wise Coercivity}
\label{subsec:prelim_spaces}

Let $D := \{x_h = (x_1,x_2) \in \mathbb{R}^2 : r := |x_h| < 1\}$ be the unit disk, $\mathbb{T}_{L_z} := \mathbb{R}/(L_z\mathbb{Z})$ ($L_z > 0$), and $\Omega_L := D \times \mathbb{T}_{L_z}$. Set $\alpha := 2\pi / L_z$, so that axial wavenumbers range over $l \in \alpha\mathbb{Z}$. Throughout, we identify $x_h$ with $(x_1,x_2,0) \in \mathbb{R}^3$ when forming dot products with three-dimensional vector fields.

Denote by
\[
L^2_\sigma(\Omega_L) := \{u \in L^2(\Omega_L;\mathbb{C}^3) : \nabla\cdot u = 0 \text{ in }\Omega_L,\; u\cdot e_r|_{\partial\Omega_L} = 0\}
\]
the complexified solenoidal $L^2$ space (restricting to real-valued fields in the nonlinear evolution), and let $\mathbb{P}: L^2(\Omega_L) \to L^2_\sigma(\Omega_L)$ be the Leray--Helmholtz orthogonal projection. Set $H^1_{0,\sigma}(\Omega_L) := H^1_0(\Omega_L) \cap L^2_\sigma(\Omega_L)$ and let $A_S := -\mathbb{P}\Delta$ be the Stokes operator with domain $D(A_S) = H^2(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$. Define the axial average and non-zero axial projection
\[
P_0 u(x_1,x_2) := \frac{1}{L_z}\int_0^{L_z} u(x_1,x_2,z)\,dz, \qquad P_{\ne} u := u - P_0 u,
\]
which yield the orthogonal decomposition $L^2_\sigma(\Omega_L) = H_0 \oplus H$ with $H_0 := P_0 L^2_\sigma(\Omega_L)$ and $H := P_{\ne} L^2_\sigma(\Omega_L)$. The linearized Hagen--Poiseuille operator is
\begin{equation}\label{eq:Lnu_def}
L_\nu u := \nu\mathbb{P}\Delta u - \mathbb{P}\bigl(V(r)\partial_z u + (0,0,-2W)\bigr), \qquad D(L_\nu) = D(A_S),
\end{equation}
where $V(r) = 1 - r^2$ and $W := x_h\cdot u = r u_r$. Note that $L_\nu$ leaves both $H_0$ and $H$ invariant.

In cylindrical coordinates $(r,\theta,z)$ with the orthonormal frame $e_r = (\cos\theta,\sin\theta,0)$, $e_\theta = (-\sin\theta,\cos\theta,0)$, and $e_z = (0,0,1)$, we write $u = u_r e_r + u_\theta e_\theta + u_z e_z$. The rotational Lie derivative
\[
(\mathcal{L}_\theta u)_1 = (x_1\partial_2 - x_2\partial_1)u_1 + u_2, \quad (\mathcal{L}_\theta u)_2 = (x_1\partial_2 - x_2\partial_1)u_2 - u_1, \quad (\mathcal{L}_\theta u)_3 = (x_1\partial_2 - x_2\partial_1)u_3
\]
is the infinitesimal generator of the $SO(2)$-action $(Q_\varphi^* u)(x) := Q_{-\varphi} u(Q_\varphi x)$ in the horizontal plane, and acts on cylindrical components simply as $\partial_\theta(u_r,u_\theta,u_z)$. Because horizontal rotations and axial translations are unitary isometries of $H^k(\Omega_L)$ equipped with the rotationally invariant tensor-derivative norm $\|u\|_{H^k(\Omega_L)}^2 := \sum_{j=0}^k \|\nabla^j u\|_{L^2(\Omega_L)}^2$ for every integer $k \ge 0$, and commute with $\Delta$, $\nabla\cdot$, $\mathbb{P}$, $A_S$, and $L_\nu$, the joint eigenspaces
\[
\mathcal{E}_{n,l} := \{u \in L^2(\Omega_L;\mathbb{C}^3) : \mathcal{L}_\theta u = in\,u,\; \partial_z u = il\,u\} \qquad (n \in \mathbb{Z},\; l \in \alpha\mathbb{Z})
\]
provide a mutually orthogonal decomposition in every Sobolev space $H^k(\Omega_L)$:
\begin{equation}\label{eq:Hk_orthog}
u = \sum_{n\in\mathbb{Z}}\sum_{l\in\alpha\mathbb{Z}} u_{(n,l)}, \qquad \|u\|_{H^k(\Omega_L)}^2 = \sum_{n\in\mathbb{Z}}\sum_{l\in\alpha\mathbb{Z}} \|u_{(n,l)}\|_{H^k(\Omega_L)}^2.
\end{equation}
On each mode $(n,l)$, we write $u_{(n,l)}(r,\theta,z) = \bigl(\hat u_r(r)e_r + \hat u_\theta(r)e_\theta + \hat u_z(r)e_z\bigr)e^{i(n\theta + lz)}$. Throughout Sections~\ref{sec:prelim}--\ref{sec:resolvent} and Appendices~\ref{app:cylindrical}--\ref{app:resolvent}, we abbreviate the radial norm $\|\cdot\|_{L^2_r}$ from Section~\ref{sec:intro} to $\|\cdot\|_{L^2}$ on radial profiles, using the weighted inner product and norm on $(0,1)$:
\[
\langle \phi,\psi \rangle := \int_0^1 \phi(r)\overline{\psi(r)}\,r\,dr, \qquad \|\phi\|_{L^2} := \langle \phi,\phi\rangle^{1/2}.
\]
By Parseval's identity, $\|u_{(n,l)}\|_{L^2(\Omega_L)}^2 = 2\pi L_z\bigl(\|\hat u_r\|_{L^2}^2 + \|\hat u_\theta\|_{L^2}^2 + \|\hat u_z\|_{L^2}^2\bigr)$. For $n \in \mathbb{Z}$ and $l \in \alpha\mathbb{Z}$, define the scalar modal Laplacian
\[
\widehat{\Delta}\phi := \widehat{\Delta}_{n,l}\phi := \frac{1}{r}\partial_r(r\partial_r\phi) - \left(\frac{n^2}{r^2} + l^2\right)\phi,
\]
and for $n\ne 0$ the modified Chen--Wei--Zhang radial operators \cite{CWZ2023}
\begin{equation}\label{eq:delta1_defs}
\widehat{\Delta}_1 \phi := \widehat{\Delta}\phi - \frac{2rl^2}{n^2+r^2l^2}\partial_r\phi = \frac{n^2+r^2l^2}{r}\partial_r\!\left(\frac{r\partial_r\phi}{n^2+r^2l^2}\right) - \frac{n^2+r^2l^2}{r^2}\phi,
\end{equation}
\begin{equation}\label{eq:delta1_adj}
\widehat{\Delta}_1^* \phi := \widehat{\Delta}\phi + \frac{1}{r}\partial_r\!\left(\frac{2r^2 l^2}{n^2+r^2l^2}\phi\right) = \widehat{\Delta}\phi + \frac{2rl^2}{n^2+r^2l^2}\partial_r\phi + \frac{4n^2 l^2}{(n^2+r^2l^2)^2}\phi.
\end{equation}
For the axisymmetric case $n=0$, we also set $\widehat{\Delta}_{(1)}\phi := \frac{1}{r}\partial_r(r\partial_r\phi) - \left(\frac{1}{r^2} + l^2\right)\phi$ (which coincides with $\widehat{\Delta}_{1,l}$).

\begin{lemma}[Mode-wise gradient coercivity]\label{lem:coercivity}
For every $n \in \mathbb{Z}$, $l \in \alpha\mathbb{Z}$, and $u_{(n,l)} \in H^1(\Omega_L) \cap \mathcal{E}_{n,l}$,
\begin{equation}\label{eq:mode_coercivity}
\|\nabla u_{(n,l)}\|_{L^2(\Omega_L)}^2 \ge \bigl(\max(|n|-1,0)^2 + l^2\bigr)\|u_{(n,l)}\|_{L^2(\Omega_L)}^2.
\end{equation}
If moreover $u_{(n,l)} \in H^1_0(\Omega_L) \cap \mathcal{E}_{n,l}$, then $\|\nabla u_{(n,l)}\|_{L^2(\Omega_L)}^2 \ge (\lambda_1(D) + l^2)\|u_{(n,l)}\|_{L^2(\Omega_L)}^2$, where $\lambda_1(D) > 5.78$ is the first Dirichlet eigenvalue of $-\Delta_h$ on $D$.
\end{lemma}

\noindent The proof of Lemma~\ref{lem:coercivity}, together with the weighted $H^1$ spaces $V_1, V_{(1)}$ and coercivity of $-\widehat{\Delta}_1$ and $-\widehat{\Delta}_1^*$ (Lemma~\ref{lem:delta1_coercive}), is recorded in Appendix~\ref{app:cylindrical}.

\subsection{Axis Regularity, Boundary Traces, and Local Inhomogeneous Forcing}
\label{subsec:r0_r1}

Smooth divergence-free fields vanish cleanly at the axis $r = 0$, and the boundary conditions of $(W, U, W_1)$ at $r = 1$ depend only on kinematics, not on the forcing.

\begin{lemma}[Axis regularity at $r=0$ and boundary traces at $r=1$]\label{lem:r0_bc}
Let $n \in \mathbb{Z}$, $l \in \alpha\mathbb{Z}\setminus\{0\}$, and let $u \in C^\infty(\overline{\Omega}_L;\mathbb{C}^3) \cap \mathcal{E}_{n,l}$ satisfy $\nabla\cdot u = 0$ in $\Omega_L$ and $u|_{r=1} = 0$, and define $W := x_h\cdot u = r u_r$ and $U := x_h\cdot\Delta u$.
\begin{enumerate}
\item \emph{(Axis behavior at $r=0$.)} If $n \ne 0$, then the radial profiles $\widehat{W}$, $\widehat{U}$, and $\widehat{W}_1 := \widehat{\Delta}_1\widehat{W}$ satisfy
\begin{equation}\label{eq:r0_vanishing}
\widehat{W}(r) = O(r^{|n|}), \qquad \widehat{U}(r) = O(r^{|n|}), \qquad \widehat{W}_1(r) = O(r^{|n|}) \qquad \text{as } r \to 0^+,
\end{equation}
and in particular $\widehat{W}, \widehat{U}, \widehat{W}_1$ belong to $L^2((0,1);r\,dr)$ together with their first derivatives and $r^{-1}$-weighted quotients (so $\widehat{W} \in V_1$). If $n = 0$, then $\widehat{W}(r) = O(r^2)$, while $W_2 := \widehat{u}_r = \widehat{W}/r$, $\Omega_1 := \widehat{\Delta}_{(1)} W_2$, and $\widehat{u}_\theta$ satisfy $W_2(r), \Omega_1(r), \widehat{u}_\theta(r) = O(r)$ as $r \to 0^+$ (so $W_2, \widehat{u}_\theta \in V_{(1)}$).
\item \emph{(Boundary conditions at $r=1$.)} Regardless of any forcing equation satisfied by $u$, one has
\begin{equation}\label{eq:r1_bc_nonaxi}
\widehat{W}(1) = \partial_r\widehat{W}(1) = 0, \qquad \widehat{W}_1(1) = \widehat{\Delta}\widehat{W}(1) = \widehat{U}(1) \qquad (n \ne 0),
\end{equation}
so that $\widehat{W}_1 - \widehat{U} \in V_1$, and for $n = 0$,
\begin{equation}\label{eq:r1_bc_axi}
W_2(1) = \partial_r W_2(1) = 0, \qquad \widehat{u}_\theta(1) = 0.
\end{equation}
\end{enumerate}
\end{lemma}

Consider the inhomogeneous resolvent equation on $H = P_{\ne} L^2_\sigma(\Omega_L)$ for $s \in \mathbb{C}$:
\begin{equation}\label{eq:res_abstract}
(s - L_\nu)u = g := \mathbb{P}f, \qquad u \in D(L_\nu) \cap H,
\end{equation}
where $f \in H^2(\Omega_L;\mathbb{C}^3)$ satisfies $P_0 f = 0$. Writing $\mathbb{P}f = f - \nabla\pi$ with $\Delta\pi = \nabla\cdot f$ in $\Omega_L$ and $\partial_r\pi|_{r=1} = f_r|_{r=1}$, equation \eqref{eq:res_abstract} is equivalent to the Stokes-type system
\begin{equation}\label{eq:res_pde}
s u - \nu\Delta u + V(r)\partial_z u + (0,0,-2W) + \nabla P_{\mathrm{tot}} = f, \qquad \nabla\cdot u = 0, \qquad u|_{r=1} = 0,
\end{equation}
where $P_{\mathrm{tot}} = P + \pi$ (so $P$ is the pressure associated with the Leray-projected forcing $g = \mathbb{P}f$). On each Fourier mode $(n,l)$ with $l \in \alpha\mathbb{Z}\setminus\{0\}$, define the spectral parameter
\begin{equation}\label{eq:lambda_def}
\lambda := \frac{s}{il} + 1 \iff s + il V(r) = il(\lambda - r^2), \qquad l\lambda_i = -\operatorname{Re}(s),
\end{equation}
where $\lambda_r := \operatorname{Re}\lambda$ and $\lambda_i := \operatorname{Im}\lambda$.

\begin{proposition}[Inhomogeneous $(W,U)$ and axisymmetric reductions with local forcing]\label{prop:wu_forcing}
Let $f \in C^\infty(\overline{\Omega}_L;\mathbb{C}^3)$ with $P_0 f = 0$, $g = \mathbb{P}f$, and let $u \in C^\infty(\overline{\Omega}_L;\mathbb{C}^3) \cap H$ solve \eqref{eq:res_abstract}--\eqref{eq:res_pde} at mode $(n,l)$ with $l \in \alpha\mathbb{Z}\setminus\{0\}$.
\begin{enumerate}
\item \emph{(Non-axisymmetric modes $n \ne 0$.)} Dropping hats on $\widehat{W},\widehat{U},\widehat{W}_1$, the triple $(W,U,W_1)$ solves the coupled inhomogeneous radial system
\begin{equation}\label{eq:wu_inhom}
\left\{\begin{aligned}
-\nu\bigl(2\widehat{\Delta}U - \widehat{\Delta}_1^* W_1\bigr) + il(\lambda - r^2)U &= F_1, \\
-\nu\widehat{\Delta}_1 U + il(\lambda - r^2)W_1 + \frac{4in^2 l W}{n^2+r^2l^2} &= F_2, \\
W_1 = \widehat{\Delta}_1 W, \qquad W(1) = \partial_r W(1) = 0, \qquad W_1(1) &= U(1),
\end{aligned}\right.
\end{equation}
where the forcing pair $(F_1,F_2)$ depends solely on $f$ via purely local differential operators---identically equal to its Leray-projected form:
\begin{align}
F_1 &= \widehat{x_h\cdot\Delta g} = \widehat{x_h\cdot\bigl(\Delta f - \nabla(\nabla\cdot f)\bigr)} = -\widehat{x_h\cdot(\nabla\times\nabla\times f)}, \label{eq:F1_local} \\
F_2 &= \widehat{\Delta}_1(r\hat g_r) = \widehat{\Delta}_1(r\hat f_r) - r\partial_r(\widehat{\nabla\cdot f}) - \frac{2n^2}{n^2+r^2l^2}\widehat{\nabla\cdot f} \label{eq:F2_local} \\
    &= -\frac{n^2+r^2l^2}{r}\hat f_r - \frac{n^2+r^2l^2}{r}\partial_r\!\left(\frac{inr\hat f_\theta + ilr^2\hat f_z}{n^2+r^2l^2}\right). \label{eq:F2_alt}
\end{align}
Moreover, there exists an absolute constant $C > 0$ (independent of $n,l,L_z,\nu$) such that
\begin{equation}\label{eq:F12_H2_bound}
\sqrt{2\pi L_z}\,\|(F_1,F_2)\|_{L^2} \le C\|f_{(n,l)}\|_{H^2(\Omega_L)} \qquad \text{and} \qquad \sqrt{2\pi L_z}\,\|(F_1,F_2)\|_{L^2} \le C\|g_{(n,l)}\|_{H^2(\Omega_L)}.
\end{equation}
\item \emph{(Axisymmetric modes $n = 0$.)} The swirl $\hat u_\theta$ and meridional variables $(W_2,\Omega_1) = (\hat u_r, \widehat{\Delta}_{(1)}\hat u_r)$ decouple into
\begin{equation}\label{eq:axi_inhom}
\left\{\begin{aligned}
-\nu\widehat{\Delta}_{(1)}\hat u_\theta + il(\lambda - r^2)\hat u_\theta &= \hat f_\theta, \qquad \hat u_\theta(1) = 0, \\
-\nu\widehat{\Delta}_{(1)}\Omega_1 + il(\lambda - r^2)\Omega_1 &= G_\theta := il(\widehat{\nabla\times f})_\theta, \\
\Omega_1 = \widehat{\Delta}_{(1)} W_2, \qquad W_2(1) &= \partial_r W_2(1) = 0,
\end{aligned}\right.
\end{equation}
with the forcing bounds
\[
\sqrt{2\pi L_z}\,\|\hat f_\theta\|_{L^2} \le \|f_{(0,l)}\|_{L^2(\Omega_L)}, \qquad
\sqrt{2\pi L_z}\,\|G_\theta\|_{L^2} \le \sqrt{2}|l|\|\nabla f_{(0,l)}\|_{L^2(\Omega_L)} \le \sqrt{2}\|f_{(0,l)}\|_{H^2(\Omega_L)}.
\]
\end{enumerate}
\end{proposition}

\noindent We prove Lemma~\ref{lem:r0_bc} and Proposition~\ref{prop:wu_forcing} in Appendix~\ref{app:cylindrical}.

\subsection{Exact Algebraic Velocity Recovery and Fredholm Existence}
\label{subsec:vel_recovery}

We now recover all three velocity components $(\hat u_r, \hat u_\theta, \hat u_z)$ algebraically from $(W_1, U)$ (for $n \ne 0$) and from $(\hat u_\theta, \Omega_1)$ (for $n = 0$), with zero $r = 0$ singularity and no frequency growth in $(|n|, |l|)$.

\begin{proposition}[Sharp algebraic velocity recovery for $n \ne 0$]\label{prop:vel_recovery}
Let $n \in \mathbb{Z}\setminus\{0\}$ and $l \in \alpha\mathbb{Z}\setminus\{0\}$. For every $u_{(n,l)} \in D(L_\nu) \cap \mathcal{E}_{n,l}$ with $W = r\hat u_r$, $U = \widehat{x_h\cdot\Delta u}$, and $W_1 = \widehat{\Delta}_1 W$, it holds that
\begin{equation}\label{eq:W_H1_recovery}
\|W\|_1 \le \frac{2}{\sqrt{n^2+l^2}}\|W_1\|_{L^2}, \qquad \|\widehat{\Delta}W\|_{L^2} \le 3\|W_1\|_{L^2},
\end{equation}
and the three velocity components obey the exact bounds
\begin{equation}\label{eq:vel_recovery_nonaxi}
\|\hat u_r\|_{L^2} \le \frac{2}{|n|\sqrt{n^2+l^2}}\|W_1\|_{L^2}, \qquad \|\hat u_z\|_{L^2} \le \frac{2}{|l|}\|(W_1,U)\|_{L^2}, \qquad \|\hat u_\theta\|_{L^2} \le \frac{3}{|n|}\|(W_1,U)\|_{L^2},
\end{equation}
where $\|(W_1,U)\|_{L^2} := \bigl(\|W_1\|_{L^2}^2 + \|U\|_{L^2}^2\bigr)^{1/2}$. In particular, the lift-up bilinear product satisfies
\begin{equation}\label{eq:ur_uz_product}
\|\hat u_r\|_{L^2}\|\hat u_z\|_{L^2} \le \frac{4}{|n|\,|l|\,\sqrt{n^2+l^2}}\|W_1\|_{L^2}\|(W_1,U)\|_{L^2} \le \frac{4\sqrt{2}}{|n|\,|l|\,(|n|+|l|)}\|(W_1,U)\|_{L^2}^2.
\end{equation}
\end{proposition}

\begin{proof}
By density of $C^\infty(\overline{\Omega}_L) \cap D(L_\nu) \cap \mathcal{E}_{n,l}$, we may assume $u_{(n,l)}$ is smooth, so $W \in V_1$ by Lemma~\ref{lem:r0_bc}. Applying Lemma~\ref{lem:delta1_coercive}(2) to $W$ gives
\[
\frac{1}{2}\|W\|_1^2 \le -\operatorname{Re}\langle W_1, W\rangle \le \|W_1\|_{L^2}\|W\|_{L^2}.
\]
Since $r \in (0,1]$, we have $|W| \le |W/r|$ and hence $(n^2+l^2)\|W\|_{L^2}^2 \le n^2\|W/r\|_{L^2}^2 + l^2\|W\|_{L^2}^2 \le \|W\|_1^2$, so $\|W\|_{L^2} \le (n^2+l^2)^{-1/2}\|W\|_1$. Substituting this above yields the first inequality of \eqref{eq:W_H1_recovery}:
\[
\|W\|_1 \le \frac{2}{\sqrt{n^2+l^2}}\|W_1\|_{L^2}.
\]
Consequently,
\[
\|\hat u_r\|_{L^2} = \|W/r\|_{L^2} \le \frac{1}{|n|}\|W\|_1 \le \frac{2}{|n|\sqrt{n^2+l^2}}\|W_1\|_{L^2}, \qquad \|\partial_r W\|_{L^2} \le \|W\|_1 \le \frac{2}{\sqrt{n^2+l^2}}\|W_1\|_{L^2}.
\]
Using \eqref{eq:delta1_defs} and \eqref{eq:coeff_bound} ($\frac{2rl^2}{n^2+r^2l^2} \le \frac{|l|}{|n|}$), we deduce the second inequality of \eqref{eq:W_H1_recovery}:
\[
\|\widehat{\Delta}W\|_{L^2} \le \|W_1\|_{L^2} + \frac{|l|}{|n|}\|\partial_r W\|_{L^2} \le \left(1 + \frac{2|l|}{|n|\sqrt{n^2+l^2}}\right)\|W_1\|_{L^2} \le 3\|W_1\|_{L^2}.
\]
Next, the kinematic identity \eqref{eq:DeltaW_identity} at mode $(n,l)$ gives
\begin{equation}\label{eq:uz_algebra}
2il\hat u_z = U - \widehat{\Delta}W = U - W_1 - \frac{2rl^2}{n^2+r^2l^2}\partial_r W,
\end{equation}
so
\[
\|\hat u_z\|_{L^2} \le \frac{1}{2|l|}\bigl(\|U\|_{L^2} + \|\widehat{\Delta}W\|_{L^2}\bigr) \le \frac{1}{2|l|}\bigl(\|U\|_{L^2} + 3\|W_1\|_{L^2}\bigr) \le \frac{\sqrt{10}}{2|l|}\|(W_1,U)\|_{L^2} \le \frac{2}{|l|}\|(W_1,U)\|_{L^2}.
\]
Finally, substituting \eqref{eq:uz_algebra} into the divergence-free relation \eqref{eq:div_cyl} ($in\hat u_\theta = -\partial_r W - ilr\hat u_z$) produces an exact cancellation of the $l^2$ numerator:
\begin{equation}\label{eq:utheta_cancel}
in\hat u_\theta = \left(-1 + \frac{r^2l^2}{n^2+r^2l^2}\right)\partial_r W - \frac{r}{2}(U - W_1) = -\frac{n^2}{n^2+r^2l^2}\partial_r W - \frac{r}{2}(U - W_1).
\end{equation}
Since $0 < \frac{n^2}{n^2+r^2l^2} \le 1$ and $0 \le r \le 1$, taking $L^2$ norms in \eqref{eq:utheta_cancel} yields
\[
|n|\|\hat u_\theta\|_{L^2} \le \|\partial_r W\|_{L^2} + \frac{1}{2}\|U\|_{L^2} + \frac{1}{2}\|W_1\|_{L^2} \le \left(\frac{2}{\sqrt{n^2+l^2}} + \frac{1}{2}\right)\|W_1\|_{L^2} + \frac{1}{2}\|U\|_{L^2} \le 3\|(W_1,U)\|_{L^2},
\]
which completes \eqref{eq:vel_recovery_nonaxi}. Multiplying the bounds for $\|\hat u_r\|_{L^2}$ and $\|\hat u_z\|_{L^2}$ and using $\sqrt{n^2+l^2} \ge (|n|+|l|)/\sqrt{2}$ gives \eqref{eq:ur_uz_product}.
\end{proof}

\begin{proposition}[Sharp algebraic velocity recovery for $n = 0$]\label{prop:vel_recovery_axi}
Let $l \in \alpha\mathbb{Z}\setminus\{0\}$. For every axisymmetric mode $u_{(0,l)} \in D(L_\nu) \cap \mathcal{E}_{0,l}$ with $W_2 = \hat u_r$ and $\Omega_1 = \widehat{\Delta}_{(1)} W_2$, one has
\begin{equation}\label{eq:vel_recovery_axi}
\|W_2\|_{(1)} \le \frac{1}{\sqrt{1+l^2}}\|\Omega_1\|_{L^2}, \qquad \|\hat u_r\|_{L^2} \le \frac{1}{1+l^2}\|\Omega_1\|_{L^2}, \qquad \|\hat u_z\|_{L^2} \le \frac{1}{|l|\sqrt{1+l^2}}\|\Omega_1\|_{L^2},
\end{equation}
and hence $\|\hat u_r\|_{L^2}\|\hat u_z\|_{L^2} \le |l|^{-1}(1+l^2)^{-3/2}\|\Omega_1\|_{L^2}^2$.
\end{proposition}

\noindent The short proof of Proposition~\ref{prop:vel_recovery_axi} and the complete Fredholm existence and uniqueness theory for all coupled and axisymmetric radial systems (Lemma~\ref{lem:delta1_invert}, Theorem~\ref{thm:fredholm_existence}, Proposition~\ref{prop:fredholm_axi}, and Remark~\ref{rem:const_coeff_ode}) appear in Appendix~\ref{app:cylindrical}.

\section{Uniform Resolvent Estimates and Linear Enhanced Dissipation}
\label{sec:resolvent}

In this section we prove uniform-in-$\tau$ resolvent bounds for $L_\nu$ on $H = \{u \in L^2_\sigma(\Omega_L) : P_0 u = 0\}$ in the half-plane $\operatorname{Re}(s) \ge -\mu$, where $\mu = c_*(\nu/L_z)^{1/2}$. We combine the artificial-BC and boundary-corrector bounds of Chen, Wei, and Zhang~\cite{CWZ2023} with an exact $|\lambda|^{1/4}$ cancellation, a three-regime frequency split, and a one-step Stokes parametrix to prove Theorem~\ref{thm:linear}.

Throughout this section, $L_z > 0$ is fixed, $l_{\min} := 2\pi/L_z$, and every non-zero axial frequency $l \in \frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\}$ satisfies $|l| \ge l_{\min}$. Implicit constants $C = C(L_z) > 0$ depend only on $L_z$.

\subsection{Boundary-Layer Scales, Inputs from~\texorpdfstring{\cite{CWZ2023}}{[CWZ23]}, and Spectral Margin}
\label{subsec:cwz-inputs}

Fix $n \in \mathbb{Z}$, $l \in \frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\}$, and $s \in \mathbb{C}$ with $\operatorname{Re}(s) \ge -\mu$. Setting
\begin{equation}\label{eq:lambda-def}
\lambda = \frac{s}{il} + 1 = \Bigl(1 + \frac{\operatorname{Im}(s)}{l}\Bigr) - i\frac{\operatorname{Re}(s)}{l},
\end{equation}
we write $\lambda = \lambda_r + i\lambda_i$ so that
\begin{equation}\label{eq:llambdai}
l\lambda_i = -\operatorname{Re}(s) \le \mu, \qquad s + ilV(r) = il(\lambda - r^2).
\end{equation}
Recall the boundary-layer scales from~\cite[eqs.~(5.2)--(5.3) and Section~7]{CWZ2023} (writing $\rho \in (0,1]$ for the radial parameter so as not to clash with the spectral variable $s$):
\begin{align}
A(\rho) &= \bigl|l(\lambda - \rho^2)/\nu\bigr|^{1/2} + |l\rho/\nu|^{1/3} + |l| + |n/\rho|, & A &:= A(1), \label{eq:A-def}\\
\widetilde{A} &= \bigl|l(\lambda - 1)/\nu\bigr|^{1/2} + |l/\nu|^{1/3} + 1 + |l|, & \widetilde{A}_1 &:= \bigl(|l(\lambda - 1)/\nu| + 1 + l^2\bigr)^{1/2}. \label{eq:Atilde-def}
\end{align}

Physically, $A(\rho)$ and $\widetilde{A}$ measure the inverse boundary-layer and critical-layer thickness near $r = \rho$ and the pipe wall $r = 1$ (combining the viscous-advective scale $|l(\lambda - r^2)/\nu|^{1/2}$, the Airy scale $|l/\nu|^{1/3}$, and the wavenumber $|l| + |n/\rho|$). For all $s$ with $\operatorname{Re}(s) \ge -2\mu$ and $\nu \in (0, \nu_0(L_z)]$, Chen, Wei, and Zhang~\cite{CWZ2023} supply three quantitative inputs: (i) an artificial-boundary-condition resolvent bound for $(W^{\mathrm{art}}, W_1^{\mathrm{art}}, U^{\mathrm{art}})$ with $W^{\mathrm{art}}(1) = W_1^{\mathrm{art}}(1) = U^{\mathrm{art}}(1) = 0$ controlling $\|(W_1^{\mathrm{art}}, U^{\mathrm{art}})\|_{L^2}$ and $|\partial_r W^{\mathrm{art}}(1)|$; (ii) a homogeneous boundary corrector $(W^b, W_1^b, U^b)$ with $W^b(1) = 0$, $W_1^b(1) = U^b(1) = 1$, and $|\partial_r W^b(1)| \ge C^{-1} A^{-1}$ that restores $\partial_r W(1) = 0$; and (iii) parallel axisymmetric bounds for $n = 0$. We record the full verbatim statements of these inputs, the disk-lifted $H^2(D)$ density transfer, the explicit universal constant $c_*$ and threshold $\nu_0(L_z)$ in~\eqref{eq:nu0-mu-def}, and minor typographical corrections for~\cite{CWZ2023} in Appendix~\ref{app:resolvent} (Propositions~\ref{prop:cwz-nonaxi}--\ref{prop:cwz-axi} and Remark~\ref{rem:cwz-typos}).

\begin{lemma}[Self-contained spectral margin on $H$]
\label{lem:spectral-margin}
For every $L_z > 0$ and $\nu \in (0, \nu_0(L_z)]$, the spectrum of $L_\nu|_H$ satisfies $m_1(\nu) := \sup\{\operatorname{Re} s : s \in \sigma(L_\nu|_H)\} < -2\mu$ (where $\mu = c_*(\nu/L_z)^{1/2}$). In particular, $(s - L_\nu|_H) : D(L_\nu)\cap H \to H$ is bijective for every $s \in \mathbb{C}$ with $\operatorname{Re} s \ge -2\mu$.
\end{lemma}

\noindent The proof of Lemma~\ref{lem:spectral-margin} appears in Appendix~\ref{app:resolvent}.

\subsection{Physical-BC Resolvent Bounds}
\label{subsec:nonaxi-resolvent}

\begin{lemma}[Boundary-corrector $L^2$ norm]
\label{lem:corrector-L2}
Let $\nu \in (0, \nu_0(L_z)]$, $s \in \mathbb{C}$ with $\operatorname{Re}(s) \ge -\mu$, $n \in \mathbb{Z}\setminus\{0\}$, and $l \in \frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\}$ (so that all hypotheses of Propositions~\ref{prop:cwz-nonaxi}(i)--(iii) and Theorem~\ref{thm:fredholm_existence}(3) hold). Then the boundary corrector $(W^b, W_1^b, U^b)$ satisfies
\begin{equation}\label{eq:corrector-L2}
\|(W_1^b, U^b)\|_{L^2} \le C A^{-1/2},
\end{equation}
where $C > 0$ is a universal constant.
\end{lemma}

\begin{proposition}[Uniform-in-$\tau$ $(W_1, U)$ bound on the low-mode box]
\label{prop:WU-box}
Let $\nu \in (0, \nu_0(L_z)]$, $\mu = c_*(\nu/L_z)^{1/2}$, $s \in \mathbb{C}$ with $\operatorname{Re}(s) \ge -\mu$, and let $(n, l) \in (\mathbb{Z}\setminus\{0\}) \times (\frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\})$ satisfy
\begin{equation}\label{eq:box-cond}
\max(|n|-1, 0)^2 + l^2 \le \frac{4}{\nu}.
\end{equation}
If $u \in D(L_\nu) \cap H$ solves $(s - L_\nu) u = g = \mathbb{P} f$ with $f \in H^2(\Omega_L)$, $P_0 f = 0$, and $(W, W_1, U)$ and $(F_1, F_2)$ denote the mode-$(n,l)$ projections from Section~\ref{sec:prelim}, then
\begin{equation}\label{eq:WU-box}
\|(W_1, U)\|_{L^2} \le C(L_z) \nu^{-5/8}\bigl(|n|^{1/4} + |l|^{7/8}\bigr)\|(F_1, F_2)\|_{L^2}.
\end{equation}
\end{proposition}

\noindent We prove Lemma~\ref{lem:corrector-L2} and Proposition~\ref{prop:WU-box} in Appendix~\ref{app:resolvent}. The crucial mechanism making Proposition~\ref{prop:WU-box} uniform as $|\tau| \to \infty$ is an exact high-frequency cancellation: combining the boundary-corrector ratio $\|(W_1^b, U^b)\|_{L^2}/|\partial_r W^b(1)| \lesssim A^{1/2}$ (carrying $|l\lambda/\nu|^{1/4}$) with the artificial-BC wall-derivative bound $|\partial_r W^{\mathrm{art}}(1)|$ (carrying $(|\nu\lambda l^2|^{1/3})^{-3/4}$) cancels $|\lambda|^{1/4}$ identically:
\[
\frac{|l\lambda/\nu|^{1/4}}{(|\nu\lambda l^2|^{1/3})^{3/4}} = \nu^{-1/2}|l|^{-1/4},
\]
leaving only algebraic powers of $\nu^{-1}$, $|n|$, and $|l|$ that stay controlled on the low-mode box $\nu\kappa^2 \le 4$.

For axisymmetric modes ($n = 0$, $l \ne 0$), a parallel two-regime argument (also proved in Appendix~\ref{app:resolvent}) gives the following uniform bound.

\begin{proposition}[Uniform-in-$\tau$ axisymmetric resolvent bound]
\label{prop:axi-resolvent}
Let $\nu \in (0, \nu_0(L_z)]$, $\mu = c_*(\nu/L_z)^{1/2}$, $s \in \mathbb{C}$ with $\operatorname{Re}(s) \ge -\mu$, and $l \in \frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\}$. If $u \in D(L_\nu) \cap H$ solves $(s - L_\nu)u = \mathbb{P} f$ with $f \in H^1(\Omega_L)$, $P_0 f = 0$, then the axisymmetric ($n = 0$) Fourier mode $\hat u = (\hat u_r, \hat u_\theta, \hat u_z)$ at axial frequency $l$ satisfies
\begin{align}
\|\hat u_\theta\|_{L^2} &\le C|\nu l|^{-1/2}\|\hat f_\theta\|_{L^2}, \label{eq:axi-utheta}\\
\|\hat u_r\|_{L^2} + \|\hat u_z\|_{L^2} + |l|\bigl(\|\hat u_r\|_{L^2} + \|\hat u_z\|_{L^2}\bigr) &\le C(L_z)\nu^{-5/8}\|(\widehat{\nabla\times f})_\theta\|_{L^2}. \label{eq:axi-uruz}
\end{align}
\end{proposition}

\subsection{Three-Regime Mode Splitting and Semigroup Decay}
\label{subsec:main-resolvent}

We now combine Propositions~\ref{prop:WU-box} and~\ref{prop:axi-resolvent} with the mode-wise $L^2$ energy identity across three frequency regimes (Figure~\ref{fig:regimes}) to prove uniform-in-$\tau$ resolvent bounds across all $(n,l)$ with $l \ne 0$.

\begin{figure}[t]
\centering
\includegraphics[width=0.88\textwidth]{figures/fig3_frequency_regimes.pdf}
\caption{Three-regime frequency decomposition of the $(\max(|n|-1,0), |l|)$ plane in Theorem~\ref{thm:resolvent-H2} for $l \in (2\pi/L_z)\mathbb{Z}\setminus\{0\}$, $\operatorname{Re} s \ge -\mu$, $\nu \in (0, \nu_0(L_z)]$, and $f \in H^2(\Omega_L)$, where $\kappa^2 = \max(|n|-1,0)^2 + l^2$. Axisymmetric modes ($n = 0$, Proposition~\ref{prop:axi-resolvent}) obey a direct $\nu^{-5/8}$ bound. For $n \ne 0$, very high modes ($\nu\kappa^2 \ge 4$) follow from viscous dominance, intermediate modes ($2\mu \le \nu\kappa^2 < 4$) absorb $\mu$ into viscosity and use the bilinear lift-up bound, and low modes ($\nu\kappa^2 < 2\mu$) follow from Proposition~\ref{prop:WU-box}.}
\label{fig:regimes}
\end{figure}

\begin{theorem}[Uniform-in-$\tau$ resolvent estimates on $H$]
\label{thm:resolvent-H2}
Let $\nu \in (0, \nu_0(L_z)]$, $\mu = c_*(\nu/L_z)^{1/2}$, and $s \in \mathbb{C}$ with $\operatorname{Re}(s) \ge -\mu$. For every $f \in H^2(\Omega_L)$ with $P_0 f = 0$, the unique solution $u \in D(L_\nu) \cap H$ of $(s - L_\nu) u = \mathbb{P} f$ satisfies
\begin{align}
\|u_r\|_{L^2(\Omega_L)} &\le C(L_z)\nu^{-5/8}\|f\|_{H^2(\Omega_L)}, \label{eq:res-ur}\\
\|u\|_{L^2(\Omega_L)} &\le C(L_z)\nu^{-27/32}\|f\|_{H^2(\Omega_L)}, \label{eq:res-u}\\
\sum_{n\in\mathbb{Z},\, l\ne 0}\|\hat u_r(n,l)\|_{L^2_r}\|\hat u_z(n,l)\|_{L^2_r} &\le C(L_z)\nu^{-5/4}\|f\|_{H^2(\Omega_L)}^2, \label{eq:res-uruz}\\
\|\partial_z u_r\|_{L^2(\Omega_L)} + \|\partial_z u_z\|_{L^2(\Omega_L)} &\le C(L_z)\nu^{-17/16}\|f\|_{H^2(\Omega_L)}. \label{eq:res-dz}
\end{align}
\end{theorem}

\begin{proof}
Bijectivity of $s - L_\nu|_H : D(L_\nu)\cap H \to H$ follows directly from Lemma~\ref{lem:spectral-margin} (cf.~\cite[Section~8.2]{CWZ2023}). By Parseval's identity in $(\theta, z)$ (noting $\|u_{(n,l)}\|_{L^2(\Omega_L)} = \sqrt{2\pi L_z}\,\|\hat u\|_{L^2}$) and the $H^2$-orthogonality~\eqref{eq:Hk_orthog} together with~\eqref{eq:F12_H2_bound} ($\sqrt{2\pi L_z}\,\|(F_1, F_2)\|_{L^2} \le C\|f_{(n,l)}\|_{H^2(\Omega_L)}$), it suffices to prove the corresponding mode-wise inequalities for each $(n,l)$ with $l \in \frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\}$ (writing $\|\hat f\|_{H^2} := (2\pi L_z)^{-1/2}\|f_{(n,l)}\|_{H^2(\Omega_L)}$).

For $n = 0$, Proposition~\ref{prop:axi-resolvent} immediately gives $\|\hat u_r\|_{L^2} + \|\hat u_z\|_{L^2} + |l|(\|\hat u_r\|_{L^2} + \|\hat u_z\|_{L^2}) \le C(L_z)\nu^{-5/8}\|\hat f\|_{H^1}$ and $\|\hat u_\theta\|_{L^2} \le C(L_z)\nu^{-1/2}\|\hat f\|_{L^2}$, which is strictly stronger than~\eqref{eq:res-ur}--\eqref{eq:res-dz}.

Assume now that $n \ne 0$, and write $\kappa(n,l) := \bigl(\max(|n|-1,0)^2 + l^2\bigr)^{1/2}$. Recall from Lemma~\ref{lem:coercivity} the mode-wise coercivity $\|\nabla\hat u\|_{L^2}^2 \ge \kappa(n,l)^2\|\hat u\|_{L^2}^2$ and the energy inequality (using $\operatorname{Re}(s) \ge -\mu$)
\begin{equation}\label{eq:mode-energy}
\nu\|\nabla\hat u\|_{L^2}^2 - \mu\|\hat u\|_{L^2}^2 \le \nu\|\nabla\hat u\|_{L^2}^2 + \operatorname{Re}(s)\|\hat u\|_{L^2}^2 = 2\operatorname{Re}\langle r\hat u_r, \hat u_z\rangle + \operatorname{Re}\langle\widehat{\mathbb{P}f}, \hat u\rangle.
\end{equation}
We partition the $(n,l)$-plane into three regimes:

\emph{Regime~1 (Very high modes: $\nu\kappa(n,l)^2 \ge 4$).} Since $\mu \le \frac12$ by~\eqref{eq:nu0-mu-def} and $2|\langle r\hat u_r, \hat u_z\rangle| \le \|\hat u\|_{L^2}^2$, \eqref{eq:mode-energy} yields
\[
\frac12\nu\|\nabla\hat u\|_{L^2}^2 + \Bigl(\frac12\nu\kappa(n,l)^2 - \mu - 1\Bigr)\|\hat u\|_{L^2}^2 \le \|\widehat{\mathbb{P}f}\|_{L^2}\|\hat u\|_{L^2},
\]
and likewise $(\nu\kappa^2 - \mu - 1)\|\hat u\|_{L^2}^2 \ge \frac52\|\hat u\|_{L^2}^2 \ge 2\|\hat u\|_{L^2}^2$, whence
\[
\|\hat u\|_{L^2} \le \frac12\|\widehat{\mathbb{P}f}\|_{L^2}, \qquad \nu\|\nabla\hat u\|_{L^2}^2 \le \|\widehat{\mathbb{P}f}\|_{L^2}^2 \implies |l|\|\hat u\|_{L^2} \le \nu^{-1/2}\|\widehat{\mathbb{P}f}\|_{L^2}.
\]
All four bounds~\eqref{eq:res-ur}--\eqref{eq:res-dz} hold trivially in Regime~1.

\emph{Regimes~2 and~3 (Finite box: $\nu\kappa(n,l)^2 < 4$).} By Proposition~\ref{prop:WU-box} and the exact velocity recovery estimates of Proposition~\ref{prop:vel_recovery},
\begin{align}
\|\hat u_r\|_{L^2} &\lesssim \frac{1}{|n|(|n|+|l|)}\|W_1\|_{L^2}
\le C(L_z)\nu^{-5/8}\frac{|n|^{1/4}+|l|^{7/8}}{|n|(|n|+|l|)}\|\hat f\|_{H^2} \notag\\
&\le C(L_z)\nu^{-5/8}(|n|+|l|)^{-1/8}\|\hat f\|_{H^2}, \label{eq:box-ur}\\
\|\hat u_z\|_{L^2} &\lesssim \frac{1}{|l|}\|(W_1,U)\|_{L^2} \le C(L_z)\nu^{-5/8}\frac{|n|^{1/4}+|l|^{7/8}}{|l|}\|\hat f\|_{H^2}, \label{eq:box-uz}\\
\|\hat u_\theta\|_{L^2} &\lesssim \frac{1}{|n|}\|(W_1,U)\|_{L^2} \le C(L_z)\nu^{-5/8}\bigl(1 + |l|^{7/8}\bigr)\|\hat f\|_{H^2}. \label{eq:box-utheta}
\end{align}
Inequality~\eqref{eq:box-ur} immediately yields~\eqref{eq:res-ur}. Moreover, multiplying~\eqref{eq:box-ur} and~\eqref{eq:box-uz} yields the decaying bilinear bound
\begin{equation}\label{eq:box-uruz}
\|\hat u_r\|_{L^2}\|\hat u_z\|_{L^2} \le C(L_z)\nu^{-5/4}\frac{(|n|^{1/4}+|l|^{7/8})^2}{|n||l|(|n|+|l|)}\|\hat f\|_{H^2}^2 \le C(L_z)\nu^{-5/4}(|n|+|l|)^{-1/4}\|\hat f\|_{H^2}^2,
\end{equation}
which immediately proves~\eqref{eq:res-uruz} (checking $|n|\ge |l|$: $(|n|^{1/2}+|l|^{7/4})/(|n|^2|l|) \le C(L_z)|n|^{-5/4}$; and $|l|\ge |n|$: $|l|^{7/4}/(|n||l|^2) = |n|^{-1}|l|^{-1/4}$). Similarly, since $|n| \le 3\nu^{-1/2}$ and $|l| \le 2\nu^{-1/2}$ on the finite box,
\[
|l|\|\hat u_r\|_{L^2} + |l|\|\hat u_z\|_{L^2} \le C(L_z)\nu^{-5/8}\bigl(|n|^{1/4} + |l|^{7/8}\bigr)\|\hat f\|_{H^2} \le C(L_z)\nu^{-17/16}\|\hat f\|_{H^2},
\]
proving~\eqref{eq:res-dz}.

It remains to prove the sharper bound~\eqref{eq:res-u} for $\|\hat u\|_{L^2}$ (i.e., for $\|\hat u_\theta\|_{L^2}$), by splitting the finite box at $\nu\kappa(n,l)^2 = 2\mu$:
\begin{itemize}
\item \emph{Regime~2 (Intermediate modes: $2\mu \le \nu\kappa(n,l)^2 < 4$).} Here $\mu\|\hat u\|_{L^2}^2 \le \frac12\nu\kappa^2\|\hat u\|_{L^2}^2 \le \frac12\nu\|\nabla\hat u\|_{L^2}^2$, so the $\mu$ term in~\eqref{eq:mode-energy} is absorbed into the left-hand side. Using Cauchy--Schwarz on $\langle\widehat{\mathbb{P}f}, \hat u\rangle$ and~\eqref{eq:box-uruz} together with $|n|+|l| \ge \kappa(n,l) \ge (2\mu/\nu)^{1/2} = (2c_*)^{1/2} L_z^{-1/4}\nu^{-1/4}$, we obtain
\begin{align*}
\frac14\nu\kappa(n,l)^2\|\hat u\|_{L^2}^2 &\le \frac14\nu\|\nabla\hat u\|_{L^2}^2 \le 2\|\hat u_r\|_{L^2}\|\hat u_z\|_{L^2} + \frac{1}{\nu\kappa(n,l)^2}\|\widehat{\mathbb{P}f}\|_{L^2}^2\\
&\le C(L_z)\nu^{-5/4 + 1/16}\|\hat f\|_{H^2}^2 = C(L_z)\nu^{-19/16}\|\hat f\|_{H^2}^2.
\end{align*}
Dividing by $\nu\kappa(n,l)^2 \ge 2\mu = 2c_* L_z^{-1/2}\nu^{1/2}$ yields
\[
\|\hat u\|_{L^2}^2 \le C(L_z)\nu^{-1/2 - 19/16}\|\hat f\|_{H^2}^2 = C(L_z)\nu^{-27/16}\|\hat f\|_{H^2}^2 \implies \|\hat u\|_{L^2} \le C(L_z)\nu^{-27/32}\|\hat f\|_{H^2}.
\]
\item \emph{Regime~3 (Low modes: $\nu\kappa(n,l)^2 < 2\mu$).} Here $|l| \le \kappa(n,l) \le C(L_z)\nu^{-1/4}$ and $|n| \le \kappa(n,l) + 1 \le C(L_z)\nu^{-1/4}$. Substituting into~\eqref{eq:box-ur}--\eqref{eq:box-utheta} directly gives
\[
\|\hat u\|_{L^2} \le C(L_z)\nu^{-5/8}\bigl(1 + (\nu^{-1/4})^{7/8}\bigr)\|\hat f\|_{H^2} \le C(L_z)\nu^{-27/32}\|\hat f\|_{H^2}.
\]
\end{itemize}
Summing the squared bounds over $(n,l)$ completes the proof of Theorem~\ref{thm:resolvent-H2}.
\end{proof}

Applying a one-step Stokes parametrix removes the two spatial derivatives on the forcing and yields the zero-derivative-loss $L^2_\sigma \to L^2_\sigma$ resolvent bound and enhanced-dissipation semigroup decay (proved in Appendix~\ref{app:resolvent}).

\begin{theorem}[Zero-derivative-loss resolvent and enhanced-dissipation semigroup bound]
\label{thm:semigroup}
Let $\nu \in (0, \nu_0(L_z)]$ and $\mu = c_*(\nu/L_z)^{1/2}$.
\begin{enumerate}
\item[(i)] For every $s \in \mathbb{C}$ with $\operatorname{Re}(s) \ge -\mu$ and every $g \in H$, the unique solution $u = (s - L_\nu|_H)^{-1} g \in D(L_\nu) \cap H$ satisfies
\begin{equation}\label{eq:L2-resolvent}
\|u_r\|_{L^2(\Omega_L)} + \|u_z\|_{L^2(\Omega_L)} \le C(L_z)\nu^{-33/16}\|g\|_{L^2(\Omega_L)}, \qquad \|u\|_{L^2(\Omega_L)} \le C(L_z)\nu^{-37/16}\|g\|_{L^2(\Omega_L)}.
\end{equation}
\item[(ii)] The linearized Navier--Stokes semigroup $e^{t L_\nu}$ on $H$ satisfies the quantitative enhanced-dissipation estimate
\begin{equation}\label{eq:semigroup-decay}
\|e^{t L_\nu} u_{\mathrm{in}}\|_{L^2(\Omega_L)} \le C(L_z)\nu^{-33/16} e^{-c_*(\nu/L_z)^{1/2} t}\|u_{\mathrm{in}}\|_{L^2(\Omega_L)} \qquad \forall t \ge 0,\; u_{\mathrm{in}} \in H.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Parts~(i) and~(ii) of Theorem~\ref{thm:linear} follow directly from Theorems~\ref{thm:resolvent-H2} and~\ref{thm:semigroup}, respectively.
\end{proof}

\section{Non-Zero-Mode Space--Time and Regularity Estimates}
\label{sec:spacetime}

We now lift the resolvent bounds of Section~\ref{sec:resolvent} to exponentially weighted space--time estimates for the non-zero axial component $u_{\ne} = P_{\ne} u$ of any strong solution $u$ on $[0, T]$ with initial data $u(0) \in H^3(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$ and $\|u(0)\|_{H^3(\Omega_L)} \le 1$. Because $u(0) \in D(A_S)$, differentiating the Galerkin approximation in time yields $\partial_t u \in C([0,T]; L^2_\sigma(\Omega_L)) \cap L^2(0,T; H^1_{0,\sigma}(\Omega_L))$ without extra boundary compatibility conditions, and stationary Stokes regularity~\cite{Galdi2011,Temam2001} gives $u \in C([0,T]; H^2(\Omega_L)) \cap L^2(0,T; H^3(\Omega_L))$, smooth on $(0, T]$. We fix $\nu \in (0, \nu_0(L_z)]$ and $\mu = c_*(\nu/L_z)^{1/2}$ as in~\eqref{eq:nu0-mu-def}.

Set
\begin{equation}\label{eq:v-h-def}
v(t) := e^{\mu t} u_{\ne}(t), \qquad h(t) := e^{\mu t} f_{\ne}(t), \qquad f_{\ne} := -P_{\ne}(u\cdot\nabla u).
\end{equation}
Then $v$ satisfies the weighted non-zero-mode Navier--Stokes system on $[0, T]$:
\begin{equation}\label{eq:v-sys}
\begin{cases}
\partial_t v - \nu\Delta v + \nabla q_{\mathrm{tot}} = \mu v - V\partial_z v + 2r v_r e_z + h & \text{in } (0,T)\times\Omega_L,\\
\nabla\cdot v = 0, \qquad P_0 v = 0, \qquad v|_{r=1} = 0, \qquad v|_{t=0} = u_{\ne}(0),
\end{cases}
\end{equation}
where crucially $h|_{r=1} = 0$ identically because $u|_{r=1} = 0$. For $T > 0$, define the weighted forcing control functional
\begin{equation}\label{eq:X-def}
X(T) := \|u(0)\|_{H^3(\Omega_L)} + \|h\|_{L^2(0,T; H^2(\Omega_L))} + \nu\|\partial_t h\|_{L^2(0,T; L^2(\Omega_L))} + \nu^{17/16}\|h\|_{L^\infty(0,T; L^2(\Omega_L))}.
\end{equation}
We abbreviate $L^p_T L^q := L^p(0,T; L^q(\Omega_L))$ and $L^p_T H^k := L^p(0,T; H^k(\Omega_L))$.

\noindent The weights $\nu\|\partial_t h\|_{L^2_t L^2}$ and $\nu^{17/16}\|h\|_{L^\infty_t L^2}$ in~\eqref{eq:X-def} are chosen precisely so that every term on the right-hand side of the stationary Stokes system $-\nu\Delta v + \nabla q_{\mathrm{tot}} = -\partial_t v + \mu v - V\partial_z v + 2r v_r e_z + h$ shares the same $\nu$-scaling when we close $L^\infty_t H^2$ and $L^2_t H^3$ by Cattabriga--Solonnikov regularity in Theorem~\ref{thm:spacetime-main}.

\subsection{Stokes Heat Subtraction and Plancherel Transfer}
\label{subsec:plancherel}

To avoid homogeneous inviscid-damping machinery and the $\nu^{-1}$ boundary-layer loss of a naive time cutoff, we subtract the rapidly damped Stokes heat flow $u_{\mathrm{st}}(t) := e^{-t}e^{-\nu t A_S} u_{\ne}(0)$, leaving $\tilde u = u_{\ne} - u_{\mathrm{st}}$ with zero initial data and $O(1)$ forcing in $L^2_t H^2$, and transfer Theorem~\ref{thm:resolvent-H2} by Plancherel on $\operatorname{Re} s = -\mu$ (full proof in Appendix~\ref{app:nonlinear}).

\begin{proposition}[Weighted $L^2_T L^2$ space--time bounds via Stokes heat subtraction]
\label{prop:plancherel-L2}
Let $\nu \in (0, \nu_0(L_z)]$, $\mu = c_*(\nu/L_z)^{1/2}$, $T > 0$, and let $u \in C([0,T]; H^2(\Omega_L)\cap H^1_{0,\sigma}(\Omega_L)) \cap L^2(0,T; H^3(\Omega_L))$ (smooth on $(0,T]$) be a strong solution of~\eqref{eq:pertNS} with $u(0) \in H^3(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$. Then $v = e^{\mu t} u_{\ne}$ satisfies
\begin{align}
\|v_r\|_{L^2_T L^2} &\le C(L_z)\nu^{-5/8} X(T), \label{eq:st-vr}\\
\|v\|_{L^2_T L^2} &\le C(L_z)\nu^{-27/32} X(T), \label{eq:st-v}\\
\int_0^T \sum_{n\in\mathbb{Z},\, l\ne 0} \|\hat v_r(t,n,l)\|_{L^2_r}\|\hat v_z(t,n,l)\|_{L^2_r}\,dt &\le C(L_z)\nu^{-5/4} X(T)^2, \label{eq:st-vrvz}\\
\|\partial_z v_r\|_{L^2_T L^2} + \|\partial_z v_z\|_{L^2_T L^2} &\le C(L_z)\nu^{-17/16} X(T). \label{eq:st-dz}
\end{align}
\end{proposition}

\subsection{Stokes-Pressure Interpolation and Elliptic \texorpdfstring{$H^2/H^3$}{H2/H3} Closure}
\label{subsec:stokes-H2}

We next upgrade~\eqref{eq:st-vr}--\eqref{eq:st-dz} to $H^2/H^3$ regularity with zero boundary commutators at $r = 1$. The key ingredient is the following short Neumann-duality bound for the Stokes pressure.

\begin{lemma}[Stokes-pressure interpolation]
\label{lem:stokes-pressure}
Let $v \in D(A_S) = H^2(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$, and let $q \in H^1(\Omega_L)$ be the unique mean-zero pressure associated with the Stokes operator $A_S v = -\mathbb{P}\Delta v$, i.e., $A_S v = -\Delta v + \nabla q$ with $\int_{\Omega_L} q = 0$. Then
\begin{equation}\label{eq:stokes-pressure-interp}
\|q\|_{L^2(\Omega_L)} \le C(L_z)\|\nabla v\|_{L^2(\Omega_L)}^{1/2}\|A_S v\|_{L^2(\Omega_L)}^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\phi \in H^2(\Omega_L)$ be the unique mean-zero solution of the Neumann problem $\Delta\phi = q$ in $\Omega_L$, $\partial_n\phi = 0$ on $\partial\Omega_L$. By standard elliptic regularity on the smooth cylinder $\Omega_L$, $\|\phi\|_{H^2(\Omega_L)} \le C(L_z)\|q\|_{L^2(\Omega_L)}$. Integrating by parts using $\partial_n\phi|_{\partial\Omega_L} = 0$, $\nabla q = A_S v + \Delta v$, and $A_S v \perp \nabla\phi$ (since $A_S v \in L^2_\sigma(\Omega_L)$), we obtain
\begin{align*}
\|q\|_{L^2}^2 = \langle q, \Delta\phi\rangle = -\langle \nabla q, \nabla\phi\rangle = -\langle \Delta v, \nabla\phi\rangle
= \langle \nabla v, \nabla^2\phi\rangle - \int_{\partial\Omega_L} (\partial_n v)\cdot(\nabla\phi)\,dS.
\end{align*}
By the multiplicative trace inequality on the smooth boundary $\partial\Omega_L$ and Cattabriga--Solonnikov regularity $\|v\|_{H^2} \le C(L_z)\|A_S v\|_{L^2}$,
\[
\|\partial_n v\|_{L^2(\partial\Omega_L)} \le C(L_z)\|\nabla v\|_{L^2(\Omega_L)}^{1/2}\|v\|_{H^2(\Omega_L)}^{1/2} \le C(L_z)\|\nabla v\|_{L^2}^{1/2}\|A_S v\|_{L^2}^{1/2},
\]
while $\|\nabla\phi\|_{L^2(\partial\Omega_L)} \le C(L_z)\|\phi\|_{H^2(\Omega_L)} \le C(L_z)\|q\|_{L^2}$. Moreover, $|\langle \nabla v, \nabla^2\phi\rangle| \le \|\nabla v\|_{L^2}\|\phi\|_{H^2} \le C(L_z)\|\nabla v\|_{L^2}^{1/2}\|A_S v\|_{L^2}^{1/2}\|q\|_{L^2}$ (since $\|\nabla v\|_{L^2} \le C\|A_S v\|_{L^2}$). Dividing by $\|q\|_{L^2}$ yields~\eqref{eq:stokes-pressure-interp}.
\end{proof}

Testing~\eqref{eq:v-sys} with $v$ and with $A_S v$ (using $V|_{r=1} = 0$ and Lemma~\ref{lem:stokes-pressure}) yields the $L^2$ and Stokes $H^1/H^2$ energy bounds below. To feed the stationary Stokes elliptic system for $H^2$ and $H^3$, we then differentiate~\eqref{eq:v-sys} in the commuting derivatives $\partial_z$ and $\partial_t$ (splitting the advective pressure in Lemma~\ref{lem:dtv-L2} to avoid uncontrolled $\partial_z v_\theta$). Full proofs of Propositions~\ref{prop:level12}, \ref{prop:dz-dt-energy}, Lemma~\ref{lem:dtv-L2}, and Theorem~\ref{thm:spacetime-main} appear in Appendix~\ref{app:nonlinear}.

\begin{proposition}[Level~1 ($L^2$) and Level~2 (Stokes $H^1/H^2$) space--time estimates]
\label{prop:level12}
Under the hypotheses of Proposition~\ref{prop:plancherel-L2}, $v = e^{\mu t} u_{\ne}$ satisfies
\begin{align}
\|v\|_{L^\infty_T L^2} + \nu^{1/2}\|\nabla v\|_{L^2_T L^2} &\le C(L_z)\nu^{-5/8} X(T), \label{eq:L1-energy}\\
\|v\|_{L^\infty_T H^1} + \nu^{1/2}\|v\|_{L^2_T H^2} &\le C(L_z)\nu^{-5/4} X(T). \label{eq:L2-energy}
\end{align}
\end{proposition}

\begin{lemma}[Advective pressure decomposition and componentwise $\partial_t v$ bounds]
\label{lem:dtv-L2}
Under the hypotheses of Proposition~\ref{prop:plancherel-L2}, $\partial_t v$ satisfies
\begin{align}
\|\partial_t v_r\|_{L^2_T L^2} + \|\partial_t v_z\|_{L^2_T L^2} &\le C(L_z)\nu^{-17/16} X(T), \label{eq:dtvrz}\\
\|\partial_t v\|_{L^2_T L^2} &\le C(L_z)\nu^{-9/8} X(T). \label{eq:dtv-full}
\end{align}
\end{lemma}

\begin{proposition}[$L^2$ energy estimates for $\partial_z v$ and $\partial_t v$]
\label{prop:dz-dt-energy}
Under the hypotheses of Proposition~\ref{prop:plancherel-L2} with $\|u(0)\|_{H^3(\Omega_L)} \le 1$, we have
\begin{equation}\label{eq:dz-dt-bound}
\|\partial_z v\|_{L^\infty_T L^2} + \nu^{1/2}\|\nabla\partial_z v\|_{L^2_T L^2} + \|\partial_t v\|_{L^\infty_T L^2} + \nu^{1/2}\|\nabla\partial_t v\|_{L^2_T L^2} \le C(L_z)\nu^{-17/16} X(T).
\end{equation}
\end{proposition}

From Proposition~\ref{prop:level12} and Proposition~\ref{prop:dz-dt-energy}, stationary Stokes elliptic regularity and 3D Agmon/Gagliardo--Nirenberg interpolation close all high-order $H^2$, $H^3$, and interpolation norms for $v$.

\begin{theorem}[Non-zero-mode $H^2/H^3$ and interpolation space--time bounds]
\label{thm:spacetime-main}
Let $\nu \in (0, \nu_0(L_z)]$, $\mu = c_*(\nu/L_z)^{1/2}$, $T > 0$, and let $u \in C([0,T]; H^2(\Omega_L)\cap H^1_{0,\sigma}(\Omega_L)) \cap L^2(0,T; H^3(\Omega_L))$ (smooth on $(0,T]$) be a strong solution of~\eqref{eq:pertNS} with $u(0) \in H^3(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$ and $\|u(0)\|_{H^3(\Omega_L)} \le 1$. Then $v = e^{\mu t} u_{\ne}$ satisfies
\begin{align}
\|v\|_{L^\infty_T H^2} &\le C(L_z)\nu^{-33/16} X(T), \label{eq:v-LinfH2}\\
\|v\|_{L^2_T H^3} &\le C(L_z)\nu^{-41/16} X(T), \label{eq:v-L2H3}\\
\|v\|_{L^\infty_T L^\infty} &\le C(L_z)\nu^{-53/32} X(T), \label{eq:v-LinfLinf}\\
\|\nabla v\|_{L^\infty_T L^4} &\le C(L_z)\nu^{-119/64} X(T), \qquad
\|\nabla v\|_{L^2_T L^4} \le C(L_z)\nu^{-51/32} X(T), \notag\\
\|\nabla^2 v\|_{L^2_T L^4} &\le C(L_z)\nu^{-151/64} X(T), \qquad
\|\nabla v\|_{L^2_T L^\infty} \le C(L_z)\nu^{-69/32} X(T). \label{eq:v-GN}
\end{align}
\end{theorem}

\section{Zero-Mode Decoupling and Global Nonlinear Bootstrap}\label{sec:bootstrap}

In this section we control the axial-mean field $u_0 = P_0 u = (u_{0,h}, u_{0,z})$ on the smooth unit disk $D \subset \mathbb{R}^2$ and close the nonlinear bootstrap for Theorem~\ref{thm:main}. Because the limiting nonlinear product in $\|h\|_{L^2_t H^2}$ is $\|v\|_{L^\infty_t L^\infty}\|v\|_{L^2_t H^3} \lesssim \nu^{-53/32}\cdot\nu^{-41/16} X^2 = \nu^{-135/32} X^2$, the threshold $\beta = 135/32$ arises directly from Theorem~\ref{thm:spacetime-main}. We place the parallel pure-$H^1$ closure for Theorem~\ref{thm:H1} in Appendix~\ref{app:H1}.

Throughout this section, let $u$ be the local-in-time unique strong solution of~\eqref{eq:pertNS} on $[0, T_{\max})$ (smooth for $t \in (0, T_{\max})$ by standard parabolic regularity for the 3D Navier--Stokes equations~\cite{Temam2001} and stationary Stokes elliptic regularity~\cite{Galdi2011}). For Theorem~\ref{thm:main} ($u_{\mathrm{in}} \in H^3(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$), $u$ satisfies the $D(A_S)$-data regularity recorded at the beginning of Section~\ref{sec:spacetime} (namely $u \in C([0,T]; H^2(\Omega_L)\cap H^1_{0,\sigma}(\Omega_L)) \cap L^2(0,T; H^3(\Omega_L))$ and $\partial_t u \in C([0,T]; L^2_\sigma(\Omega_L)) \cap L^2(0,T; H^1_{0,\sigma}(\Omega_L))$ on every $[0,T] \subset [0, T_{\max})$); for Theorem~\ref{thm:H1} ($u_{\mathrm{in}} \in H^1_{0,\sigma}(\Omega_L)$), $u$ satisfies the standard $H^1$-data strong-solution regularity $u \in C([0,T]; H^1_{0,\sigma}(\Omega_L)) \cap L^2(0,T; H^2(\Omega_L))$ (with $u$ smooth on $(0, T]$). Fix any $T \in (0, T_{\max})$. Recall $\mu := c_*(\nu/L_z)^{1/2}$ and $c_0 := \frac{1}{4}\min\{\lambda_1(D),\, 1\} > 0$ from~\eqref{eq:nu0-mu-def}, where $\lambda_1(D) > 0$ is the first Dirichlet eigenvalue of $-\Delta_h$ on $D$; by~\eqref{eq:nu0-mu-def}, $c_0 \nu \le \mu$ (hence $c_0\nu - 2\mu \le -\mu < 0$) for all $\nu \in (0, \nu_0(L_z)]$. Define the weighted variables
\[
v(t,x) := e^{\mu t} u_{\ne}(t,x), \qquad w_h(t,x_h) := e^{c_0\nu t} u_{0,h}(t,x_h), \qquad w_z(t,x_h) := e^{c_0\nu t} u_{0,z}(t,x_h).
\]

\subsection{Zero-Mode Equations and Decoupled Estimates on the Smooth Disk \texorpdfstring{$D$}{D}}\label{subsec:zero-modes}

Averaging~\eqref{eq:pertNS} in $z \in \mathbb{T}_{L_z}$ and using $\partial_z u_0 = 0$ yields the decoupled system on $D$:
\begin{equation}\label{eq:zero-system}
\begin{cases}
\partial_t u_{0,h} - \nu \Delta_h u_{0,h} + \nabla_h p_0 = -(u_{0,h}\cdot\nabla_h) u_{0,h} - P_0\bigl(u_{\ne}\cdot\nabla u_{\ne,h}\bigr), & \nabla_h \cdot u_{0,h} = 0,\\
\partial_t u_{0,z} - \nu \Delta_h u_{0,z} = 2(x_h \cdot u_{0,h}) - (u_{0,h}\cdot\nabla_h) u_{0,z} - P_0\bigl(u_{\ne}\cdot\nabla u_{\ne,z}\bigr),\\
u_{0,h}|_{\partial D} = 0, \qquad u_{0,z}|_{\partial D} = 0.
\end{cases}
\end{equation}
Crucially, the cross-sectional roll field $u_{0,h} = (u_{0,1}, u_{0,2})$ satisfies a two-dimensional incompressible Navier--Stokes system on $D$ independent of the axial streak $u_{0,z}$, while $u_{0,z}$ satisfies a scalar two-dimensional advection--diffusion equation forced by the linear lift-up term $2(x_h\cdot u_{0,h})$. Let $\mathbb{P}_D : L^2(D)^2 \to L^2_\sigma(D)$ be the 2D Leray projection and $A_2 := -\mathbb{P}_D \Delta_h$ the 2D Stokes operator on $D$ with domain $D(A_2) = H^2(D)^2 \cap H^1_{0,\sigma}(D)$. By Cattabriga elliptic regularity on the smooth disk $D$, $\|g\|_{H^2(D)} \sim \|A_2 g\|_{L^2(D)}$ for $g \in D(A_2)$, $\|g\|_{H^3(D)} \lesssim \|A_2 g\|_{H^1(D)}$ for $g \in H^3(D)^2 \cap H^1_{0,\sigma}(D)$, and the first eigenvalue of $A_2$ satisfies $\lambda_{1,S}(D) \ge \lambda_1(D) \ge 4c_0$.

Multiplying~\eqref{eq:zero-system} by $e^{c_0\nu t}$ yields the weighted zero-mode equations
\begin{align}
\partial_t w_h + \nu A_2 w_h - c_0\nu w_h &= -e^{-c_0\nu t}\mathbb{P}_D(w_h\cdot\nabla_h w_h) - e^{(c_0\nu - 2\mu)t}\mathbb{P}_D P_0(v\cdot\nabla v_h),\label{eq:wh}\\
\partial_t w_z - \nu \Delta_h w_z - c_0\nu w_z &= 2(x_h \cdot w_h) - e^{-c_0\nu t}(w_h\cdot\nabla_h w_z) - e^{(c_0\nu - 2\mu)t} P_0(v\cdot\nabla v_z) =: H_z.\label{eq:wz}
\end{align}
Define the zero-mode functionals on $[0, T]$:
\begin{align*}
E_{0,h}(T) &:= \|w_h\|_{L^\infty_t H^1(D)} + \nu^{1/2}\|w_h\|_{L^2_t H^2(D)},\\
E_{0,h}^{(\partial_t)}(T) &:= \|\partial_t w_h\|_{L^\infty_t L^2(D)} + \nu^{1/2}\|\nabla_h \partial_t w_h\|_{L^2_t L^2(D)},\\
E_{0,z}^{(1)}(T) &:= \|w_z\|_{L^\infty_t H^1(D)} + \nu^{1/2}\|w_z\|_{L^2_t H^2(D)},\\
E_{0,z}^{(2)}(T) &:= \|w_z\|_{L^\infty_t H^2(D)} + \nu^{1/2}\|w_z\|_{L^2_t H^3(D)}.
\end{align*}

\begin{lemma}[Cross-sectional roll estimates $w_h$]\label{lem:wh}
Under the $H^3$ space--time hierarchy of Section~\ref{sec:spacetime} (Propositions~\ref{prop:level12} and~\ref{prop:dz-dt-energy} and Theorem~\ref{thm:spacetime-main}), assume $\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} \le \nu$ and $E_{0,h}(T) \le c_{\mathrm{ns}} \nu$ for a sufficiently small absolute constant $c_{\mathrm{ns}} > 0$. Then on $[0, T]$:
\begin{align}
E_{0,h}(T) &\lesssim \|u_{\mathrm{in}}\|_{H^3(\Omega_L)} + \nu^{-105/32} X(T)^2,\label{eq:E0h-bound}\\
E_{0,h}^{(\partial_t)}(T) &\lesssim \nu \|u_{\mathrm{in}}\|_{H^3(\Omega_L)} + \nu^{-119/32} X(T)^2,\label{eq:E0h-dt-bound}\\
\|w_h\|_{L^\infty_t H^2(D)} &\lesssim \|u_{\mathrm{in}}\|_{H^3(\Omega_L)} + \nu^{-151/32} X(T)^2,\label{eq:wh-H2-bound}\\
\|w_h\|_{L^2_t H^3(D)} &\lesssim \nu^{-1/2}\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} + \nu^{-167/32} X(T)^2.\label{eq:wh-H3-bound}
\end{align}
\end{lemma}

\begin{lemma}[Axial streak estimates $w_z$ via exact boundary vanishing $\Delta_h w_z|_{\partial D} = 0$]\label{lem:wz}
Under the hypotheses of Lemma~\ref{lem:wh}, the axial zero mode $w_z = e^{c_0\nu t} u_{0,z}$ satisfies $\Delta_h w_z|_{\partial D} = 0$ for all $t \in (0, T]$, and
\begin{align}
E_{0,z}^{(2)}(T) &\lesssim \nu^{-1}\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} + \nu^{-137/32} X(T)^2,\label{eq:E0z2-bound}\\
\|\partial_t u_{0,z}\|_{L^2_t H^1(D)} &\lesssim \nu^{-1/2}\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} + \nu^{-121/32} X(T)^2.\label{eq:dtuz-bound}
\end{align}
\end{lemma}

\noindent We prove Lemmas~\ref{lem:wh} and~\ref{lem:wz} in Appendix~\ref{app:nonlinear}. The key point in Lemma~\ref{lem:wz} is that every term in the forcing $H_z$ vanishes on $\partial D$ for $t > 0$, so~\eqref{eq:wz} forces $\Delta_h w_z|_{\partial D} = 0$ and testing with $\Delta_h^2 w_z$ integrates by parts with zero boundary terms, yielding the exact $\nu^{-1}$ lift-up factor.

\subsection{Nonlinear Product Estimates and Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1.2}}\label{subsec:proof-main}

Recall $h = -e^{\mu t} P_{\ne}(u\cdot\nabla u) = -P_{\ne}\bigl(u_{0,z}\partial_z v + u_{0,h}\cdot\nabla_h v + v_h\cdot\nabla_h u_0 + e^{-\mu t} P_{\ne}(v\cdot\nabla v)\bigr)$. The closed product estimate below (proved term by term in Appendix~\ref{app:nonlinear}) controls all three nonlinear parts of $X(T)$, with limiting nonlinear term $\|v\|_{L^\infty_t L^\infty}\|v\|_{L^2_t H^3} \lesssim \nu^{-135/32} X(T)^2$.

\begin{proposition}[Closed $H^3$ nonlinear estimates]\label{prop:nonlinear-H3}
Under the hypotheses of Lemma~\ref{lem:wh} (namely $\nu \in (0, \nu_0(L_z)]$, $\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} \le \nu$, and $E_{0,h}(T) \le c_{\mathrm{ns}}\nu$), the weighted nonlinearity $h = -e^{\mu t} P_{\ne}(u\cdot\nabla u)$ satisfies
\begin{equation}\label{eq:X-closure}
\begin{aligned}
&\|h\|_{L^2_t H^2(\Omega_L)} + \nu\|\partial_t h\|_{L^2_t L^2(\Omega_L)} + \nu^{17/16}\|h\|_{L^\infty_t L^2(\Omega_L)}\\
&\qquad \lesssim \nu^{-135/32} X(T)^2 + \nu^{-57/16}\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} X(T) + \nu^{-233/32} X(T)^3,
\end{aligned}
\end{equation}
with an implicit constant depending only on $L_z$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $u_{\mathrm{in}} \equiv 0$, uniqueness of strong solutions gives $u \equiv 0$ and all bounds hold trivially; we therefore assume $\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} > 0$. Let $C_* = C_*(L_z) \ge \max(1, L_z^{-1/2})$ be larger than the maximum of the implicit constants in~\eqref{eq:E0h-bound}, \eqref{eq:E0z2-bound}, and~\eqref{eq:X-closure}. Suppose $\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} \le \varepsilon_0 \nu^{135/32}$ with $\varepsilon_0 \in (0, 1]$ to be chosen shortly, and define the maximal bootstrap time
\[
T_* := \sup\Bigl\{T \in (0, T_{\max}) : X(T) \le 2\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} \;\text{ and }\; E_{0,h}(T) \le 2C_*\|u_{\mathrm{in}}\|_{H^3(\Omega_L)}\Bigr\}.
\]
For $u_{\mathrm{in}} \in H^3(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L) \subset D(A_S)$, standard local strong-solution parabolic regularity for the 3D Navier--Stokes equations on smooth domains~\cite{Temam2001} yields $u \in C([0, T_1]; H^2(\Omega_L)) \cap L^2(0, T_1; H^3(\Omega_L))$ and $\partial_t u \in C([0, T_1]; L^2_\sigma(\Omega_L)) \cap L^2(0, T_1; H^1_{0,\sigma}(\Omega_L))$ on every compact $[0, T_1] \subset [0, T_{\max})$, without requiring higher compatibility conditions. In particular, $T \mapsto X(T)$ and $T \mapsto E_{0,h}(T)$ are continuous on $[0, T_{\max})$, with
\[
X(0) = \|u_{\mathrm{in}}\|_{H^3(\Omega_L)} + \nu^{17/16}\|P_{\ne}(u_{\mathrm{in}}\cdot\nabla u_{\mathrm{in}})\|_{L^2(\Omega_L)} \le \|u_{\mathrm{in}}\|_{H^3} + C\nu^{17/16}\|u_{\mathrm{in}}\|_{H^3}^2 < \frac{3}{2}\|u_{\mathrm{in}}\|_{H^3}
\]
and $E_{0,h}(0) = \|u_{0,h}(0)\|_{H^1(D)} \le L_z^{-1/2}\|u_{\mathrm{in}}\|_{H^1(\Omega_L)} \le C_*\|u_{\mathrm{in}}\|_{H^3} < \frac{3}{2} C_*\|u_{\mathrm{in}}\|_{H^3}$, so $T_* > 0$. For any $T \in (0, T_*)$, we have $E_{0,h}(T) \le 2C_*\varepsilon_0\nu^{135/32} \le c_{\mathrm{ns}} \nu$ (for $\varepsilon_0$ small), so Lemmas~\ref{lem:wh}--\ref{lem:wz} and Proposition~\ref{prop:nonlinear-H3} apply. From~\eqref{eq:E0h-bound},
\[
E_{0,h}(T) \le C_*\|u_{\mathrm{in}}\|_{H^3} + 4C_* \nu^{-105/32}\|u_{\mathrm{in}}\|_{H^3}^2 \le C_*\bigl(1 + 4\varepsilon_0 \nu^{30/32}\bigr)\|u_{\mathrm{in}}\|_{H^3} \le \frac{3}{2} C_*\|u_{\mathrm{in}}\|_{H^3}
\]
provided $\varepsilon_0 \le \frac{1}{8}$. From~\eqref{eq:X-def} and~\eqref{eq:X-closure},
\begin{align*}
X(T) &\le \|u_{\mathrm{in}}\|_{H^3} + C_*\Bigl(4\nu^{-135/32}\|u_{\mathrm{in}}\|_{H^3} + 2\nu^{-57/16}\|u_{\mathrm{in}}\|_{H^3} + 8\nu^{-233/32}\|u_{\mathrm{in}}\|_{H^3}^2\Bigr)\|u_{\mathrm{in}}\|_{H^3}\\
&\le \Bigl(1 + C_*\bigl(4\varepsilon_0 + 2\varepsilon_0 \nu^{21/32} + 8\varepsilon_0^2 \nu^{37/32}\bigr)\Bigr)\|u_{\mathrm{in}}\|_{H^3} \le \frac{3}{2}\|u_{\mathrm{in}}\|_{H^3}
\end{align*}
provided $\varepsilon_0 = \varepsilon_0(L_z) > 0$ is chosen small enough that $C_*(4\varepsilon_0 + 2\varepsilon_0 + 8\varepsilon_0^2) \le \frac{1}{2}$. By continuity, $T_* = T_{\max}$. Moreover, since $\|u(t)\|_{H^1(\Omega_L)} \le C\nu^{-5/4}\|u_{\mathrm{in}}\|_{H^3}$ remains uniformly bounded on $[0, T_{\max})$, standard 3D Navier--Stokes continuation theory~\cite{Temam2001} forces $T_{\max} = \infty$. Finally, substituting $X(\infty) \le 2\|u_{\mathrm{in}}\|_{H^3}$ into~\eqref{eq:L2-energy}, \eqref{eq:v-LinfH2}, \eqref{eq:E0h-bound}, and~\eqref{eq:E0z2-bound} yields~\eqref{eq:decay-ne}--\eqref{eq:decay-0}. Furthermore, \eqref{eq:wh-H2-bound} gives $\|u_{0,h}(t)\|_{H^2(D)} \lesssim e^{-c_0\nu t}\bigl(1 + \varepsilon_0 \nu^{-1/2}\bigr)\|u_{\mathrm{in}}\|_{H^3} \lesssim \nu^{-1} e^{-c_0\nu t}\|u_{\mathrm{in}}\|_{H^3}$, so combining the 2D Sobolev embedding $H^2(D) \hookrightarrow L^\infty(D)$ for $u_0$ with the 3D Agmon bound~\eqref{eq:v-LinfLinf} for $u_{\ne}$ gives~\eqref{eq:decay-Linf}:
\begin{align*}
\|u(t)\|_{L^\infty(\Omega_L)} &\lesssim \|u_{0,h}(t)\|_{H^2(D)} + \|u_{0,z}(t)\|_{H^2(D)} + \|u_{\ne}(t)\|_{L^\infty(\Omega_L)}\\
&\lesssim \bigl(\nu^{-1} e^{-c_0\nu t} + \nu^{-53/32} e^{-\mu t}\bigr)\|u_{\mathrm{in}}\|_{H^3(\Omega_L)} \lesssim \varepsilon_0\,\nu^{41/16}\,e^{-c_0\nu t},
\end{align*}
since $c_0\nu \le \mu$ and $\frac{135}{32} - \frac{53}{32} = \frac{41}{16}$. This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

The self-contained pure-$H^1$ space--time estimate and nonlinear bootstrap proving Theorem~\ref{thm:H1} are given in Appendix~\ref{app:H1}.

\section{Discussion}\label{sec:discussion}

We have proved the first rigorous nonlinear stability bounds with explicit power-law thresholds for three-dimensional periodic Hagen--Poiseuille pipe flow at high Reynolds numbers. Together with low-Reynolds-number global stability up to and slightly past the energy limit $\mathrm{Re}_E \approx 81.5$~\cite{Goel2026,JosephCarmi1969,Serrin1959}, periodic pipe flow now has rigorous nonlinear stability regions at both ends of the Reynolds-number axis (Figure~\ref{fig:phase}).

Our exponents $\beta \le 135/32$ in $H^3$ and $\beta \le 45/8$ in $H^1$ reflect where the current linear method stops. In Section~\ref{sec:prelim}, we map the forcing $f_{\ne}$ to $(F_1, F_2)$ with two spatial derivatives so that we can apply the $L^2$-level $(W_1, U)$ resolvent bounds of Chen, Wei, and Zhang~\cite{CWZ2023}. That $H^2$ derivative cost flows through the Stokes hierarchy into the leading product $\|v\|_{L^\infty_t L^\infty}\|v\|_{L^2_t H^3} \lesssim \nu^{-135/32} X^2$. Likewise, the semigroup prefactor $\nu^{-33/16}$ in Theorem~\ref{thm:linear}(ii) comes from the one-step Stokes parametrix that trades two spatial derivatives for inverse powers of $\nu$.

Closing the gap to the physical scaling in Yudovich's Problem~9~\cite{Yudovich2003} and pipe experiments~\cite{HofJuelMullin2003,PeixinhoMullin2007} raises four concrete problems.

\begin{conjecture}[Optimal transition threshold in $H^2$]\label{conj:threshold}
For every fixed period $L_z > 0$, the transition threshold of three-dimensional periodic Hagen--Poiseuille pipe flow in $H^2(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$ is $\beta(H^2) = 1$.
\end{conjecture}

\noindent As a first step, weak-type ($H^{-1}$) resolvent bounds and linear inviscid damping for the cylindrical $(W, U)$ system should lower the sufficient exponent from $135/32$ to $7/4$, as in 3D plane Poiseuille flow~\cite{CDLZ2026}. To avoid taking two derivatives on $f_{\ne}$, one needs a cylindrical analogue of the $H^{-1}$ Orr--Sommerfeld resolvent bounds near the critical layer $|r - r_0| \lesssim \delta$ in~\cite[Proposition~4.3]{CWZ2023} (cf.\ \cite[Sections~2--4]{CDLZ2026}). Both laboratory threshold scalings~\cite{HofJuelMullin2003,PeixinhoMullin2007} and the plane Couette theorem~\cite{CWZ2024Couette} point toward $\beta = 1$ as the sharp Sobolev exponent.

\begin{conjecture}[Sharp enhanced-dissipation semigroup prefactor]\label{conj:semigroup}
For every fixed $L_z > 0$ and $\nu \in (0, \nu_0(L_z)]$, the linearized pipe semigroup on $H$ satisfies
\[
\|e^{t L_\nu}\|_{H \to H} \le C(L_z)\,\nu^{-1/2} e^{-c_*(\nu/L_z)^{1/2} t} \qquad \forall\, t \ge 0,
\]
with a uniform $O(1)$ prefactor on the radial component $u_r$, improving the $\nu^{-33/16}$ factor in Theorem~\ref{thm:linear}(ii).
\end{conjecture}

\noindent Over the enhanced-dissipation timescale $(L_z\mathrm{Re})^{1/2}$, lift-up can amplify the axial component by at most $O(\nu^{-1/2})$, while $u_r$ does not experience direct axial lift-up. We therefore expect the $\nu^{-33/16}$ prefactor to be an artifact of the Stokes parametrix rather than sharp linear growth.

\begin{question}[Dependence on the axial period $L_z$ and infinite pipes]\label{oq:Lz}
How do $\nu_0(L_z)$, $\varepsilon_0(L_z)$, and the optimal exponent $\beta$ depend on $L_z$ as $L_z \to \infty$, and what nonlinear stability threshold holds in the infinite pipe $D \times \mathbb{R}$?
\end{question}

\noindent Real pipe transition proceeds through localized turbulent puffs and slugs in long pipes where $L_z$ grows with $\mathrm{Re}$~\cite{Kerswell2005}. In our proof, the spectral margin $\mu = c_*(\nu/L_z)^{1/2}$ degenerates as $L_z \to \infty$, so tracking explicit $L_z$-dependence is needed to connect periodic stability to localized turbulence.

\begin{question}[Finite-amplitude instability below the threshold]\label{oq:instability}
For $\beta' < 1$ (or $\beta' < 3/2$ in suitable norms), do there exist perturbations $u_{\mathrm{in}}$ with $\|u_{\mathrm{in}}\|_X \le \mathrm{Re}^{-\beta'}$ whose 3D Navier--Stokes solutions leave an $O(1)$ neighborhood of Hagen--Poiseuille flow at high Reynolds number?
\end{question}

\noindent Proving nonlinear instability from below to match the upper stability threshold remains open for both 3D plane Poiseuille and pipe Poiseuille flows, and lies at the core of Yudovich's Problem~9~\cite{Yudovich2003}.

\appendix

\section{Coercivity, Axis Regularity, Local Forcing, and Fredholm Existence}
\label{app:cylindrical}

This appendix collects the proofs of Lemmas~\ref{lem:coercivity} and~\ref{lem:r0_bc}, the weighted-space coercivity of $-\widehat{\Delta}_1$ and $-\widehat{\Delta}_1^*$ (Lemma~\ref{lem:delta1_coercive}), the proofs of Propositions~\ref{prop:wu_forcing} and~\ref{prop:vel_recovery_axi}, and the self-contained Fredholm existence and uniqueness theorem for the radial ODE systems omitted in~\cite[Section~8.2]{CWZ2023}.

\begin{proof}[Proof of Lemma~\ref{lem:coercivity}]
In Cartesian components, set $u_\pm := u_1 \pm i u_2 = (u_r \pm i u_\theta)e^{\pm i\theta}$. On the single cylindrical mode $\mathcal{E}_{n,l}$, the three scalar components $(u_+, u_-, u_z)$ carry scalar Fourier modes $(n+1,l)$, $(n-1,l)$, and $(n,l)$, respectively, and satisfy the pointwise identities
\[
|u|^2 = \frac{1}{2}|u_+|^2 + \frac{1}{2}|u_-|^2 + |u_z|^2, \qquad |\nabla u|^2 = \frac{1}{2}|\nabla u_+|^2 + \frac{1}{2}|\nabla u_-|^2 + |\nabla u_z|^2.
\]
For any scalar function $v(r)e^{i(m\theta+lz)} \in H^1(\Omega_L)$ and any $r \in (0,1]$,
\[
\bigl|\nabla\bigl(v(r)e^{i(m\theta+lz)}\bigr)\bigr|^2 = |\partial_r v|^2 + \left(\frac{m^2}{r^2} + l^2\right)|v|^2 \ge (m^2 + l^2)|v|^2.
\]
Since $\min\bigl((n+1)^2,(n-1)^2,n^2\bigr) = \max(|n|-1,0)^2$ for every $n \in \mathbb{Z}$ (specifically $(|n|-1)^2$ for $|n|\ge 1$ and $0$ for $n=0$), integrating over $\Omega_L$ gives \eqref{eq:mode_coercivity}. The second bound follows immediately from the two-dimensional Dirichlet Poincar\'e inequality on $D$ applied to each Cartesian component $u_j$ ($j=1,2,3$) at fixed $z$.
\end{proof}

We also record the elementary radial energy spaces and coercivity of $-\widehat{\Delta}_1$ (cf.\ \cite[Lemmas~2.1 and~4.2]{CWZ2023}). For $n\ne 0$ and $l \in \alpha\mathbb{Z}\setminus\{0\}$, define
\begin{equation}\label{eq:V1_def}
V_1 := \Bigl\{\phi \in L^2((0,1);r\,dr) : \|\phi\|_1^2 := \|\partial_r\phi\|_{L^2}^2 + n^2\|\phi/r\|_{L^2}^2 + l^2\|\phi\|_{L^2}^2 < \infty,\; \phi(1) = 0\Bigr\},
\end{equation}
and for $n=0$, $l\ne 0$, define
\begin{equation}\label{eq:Vaxi_def}
V_{(1)} := \Bigl\{\phi \in L^2((0,1);r\,dr) : \|\phi\|_{(1)}^2 := \|\partial_r\phi\|_{L^2}^2 + \|\phi/r\|_{L^2}^2 + l^2\|\phi\|_{L^2}^2 < \infty,\; \phi(1) = 0\Bigr\}.
\end{equation}

\begin{lemma}[Factorization and coercivity of $\widehat{\Delta}_1$]\label{lem:delta1_coercive}
Let $n \in \mathbb{Z}\setminus\{0\}$ and $l \in \alpha\mathbb{Z}\setminus\{0\}$.
\begin{enumerate}
\item For all $\phi,\psi \in C^\infty([0,1])$ vanishing to order $|n|$ at $r=0$ and satisfying $\phi(1)=\partial_r\phi(1)=\psi(1)=\partial_r\psi(1)=0$,
\begin{equation}\label{eq:delta1_factor}
\langle \widehat{\Delta}_1\phi, \widehat{\Delta}_1\psi \rangle = \langle \widehat{\Delta}\phi, \widehat{\Delta}\psi \rangle, \qquad \text{and hence} \qquad \widehat{\Delta}^2 = \widehat{\Delta}_1^*\widehat{\Delta}_1.
\end{equation}
\item For all $\phi, \psi \in V_1$, the sesquilinear form associated with $-\widehat{\Delta}_1$,
\[
a_1(\phi,\psi) := \langle \partial_r\phi, \partial_r\psi\rangle + n^2\langle \phi/r, \psi/r\rangle + l^2\langle \phi,\psi\rangle + \left\langle \frac{2rl^2}{n^2+r^2l^2}\partial_r\phi, \psi\right\rangle,
\]
satisfies $|a_1(\phi,\psi)| \le 2\|\phi\|_1\|\psi\|_1$ and the coercivity bound
\begin{equation}\label{eq:delta1_coercive}
\operatorname{Re} a_1(\phi,\phi) \ge \frac{1}{2}\|\phi\|_1^2.
\end{equation}
In particular, whenever $\widehat{\Delta}_1\phi \in L^2$ (resp.\ $\widehat{\Delta}_1^*\phi \in L^2$) with $\phi \in V_1$, one has $-\operatorname{Re}\langle \widehat{\Delta}_1\phi,\phi\rangle \ge \frac{1}{2}\|\phi\|_1^2$ (resp.\ $-\operatorname{Re}\langle \widehat{\Delta}_1^*\phi,\phi\rangle \ge \frac{1}{2}\|\phi\|_1^2$).
\end{enumerate}
\end{lemma}

\begin{proof}
Part (1) is \cite[Lemma~2.1]{CWZ2023}: integrating by parts on $(0,1)$ with weight $r\,dr$ and vanishing boundary traces gives
\[
\left\langle \widehat{\Delta}\phi, \frac{2rl^2}{n^2+r^2l^2}\partial_r\psi\right\rangle + \left\langle \frac{2rl^2}{n^2+r^2l^2}\partial_r\phi, \widehat{\Delta}\psi\right\rangle = \left\langle \frac{2rl^2}{n^2+r^2l^2}\partial_r\phi, \frac{2rl^2}{n^2+r^2l^2}\partial_r\psi\right\rangle,
\]
which rearranges directly to $\langle \widehat{\Delta}_1\phi,\widehat{\Delta}_1\psi\rangle = \langle \widehat{\Delta}\phi,\widehat{\Delta}\psi\rangle$.

For Part (2), by AM--GM, $(n^2+r^2l^2)^2 \ge 4n^2 r^2 l^2$ for all $r \in (0,1]$, so since $|n| \ge 1$,
\begin{equation}\label{eq:coeff_bound}
0 \le \frac{2rl^2}{n^2+r^2l^2} \le \frac{|l|}{|n|} \le |l| \qquad \forall\,r \in (0,1].
\end{equation}
Hence by Cauchy--Schwarz,
\[
\left|\left\langle \frac{2rl^2}{n^2+r^2l^2}\partial_r\phi, \psi\right\rangle\right| \le \|\partial_r\phi\|_{L^2}\cdot |l|\|\psi\|_{L^2} \le \|\phi\|_1\|\psi\|_1,
\]
yielding $|a_1(\phi,\psi)| \le 2\|\phi\|_1\|\psi\|_1$. Setting $\psi = \phi$ gives
\[
\left|\left\langle \frac{2rl^2}{n^2+r^2l^2}\partial_r\phi, \phi\right\rangle\right| \le \frac{1}{2}\bigl(\|\partial_r\phi\|_{L^2}^2 + l^2\|\phi\|_{L^2}^2\bigr) \le \frac{1}{2}\|\phi\|_1^2,
\]
so $\operatorname{Re} a_1(\phi,\phi) \ge \|\phi\|_1^2 - \frac{1}{2}\|\phi\|_1^2 = \frac{1}{2}\|\phi\|_1^2$. Since the adjoint form $a_1^*(\phi,\psi) := \overline{a_1(\psi,\phi)}$ has the same diagonal real part $\operatorname{Re} a_1^*(\phi,\phi) = \operatorname{Re} a_1(\phi,\phi)$, the same coercivity holds for $-\widehat{\Delta}_1^*$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:r0_bc}]
(1) Both $W = x_1 u_1 + x_2 u_2$ and $U = x_1\Delta u_1 + x_2\Delta u_2$ are smooth scalar functions on $\overline{\Omega}_L$ lying in the $n$-th angular Fourier mode (since $x_h\cdot u = \frac{1}{2}r(e^{-i\theta}u_+ + e^{i\theta}u_-)$). Writing $(x_1,x_2)$ in complex coordinates $z_c = x_1+ix_2 = re^{i\theta}$ and $\bar z_c = re^{-i\theta}$, for any smooth scalar function $\phi(x_1,x_2) = \widehat{\phi}(r)e^{in\theta}$ on $\overline{D}$, applying finite Taylor expansion with integral remainder at $(0,0)$ to any order $M > |n|+2$ and projecting onto the angular mode $e^{in\theta}$ retains only monomials $z_c^j \bar z_c^k$ with $j - k = n$ plus an $O(r^M)$ smooth remainder. Equivalently, by the standard representation of smooth $SO(2)$-equivariant functions on the disk,
\[
\widehat{W}(r) = r^{|n|}\psi_W(r^2), \qquad \widehat{U}(r) = r^{|n|}\psi_U(r^2)
\]
for smooth functions $\psi_W,\psi_U \in C^\infty([0,1])$.

For $|n| \ge 1$, this immediately gives $\widehat{W}(r) = O(r^{|n|})$ and $\widehat{U}(r) = O(r^{|n|})$. Write $\widehat{W}(r) = c_0 r^{|n|} + r^{|n|+2}\widetilde{\psi}(r^2)$. Because $r^{|n|}e^{in\theta}$ is two-dimensionally harmonic, $\bigl(\partial_r^2 + r^{-1}\partial_r - n^2 r^{-2}\bigr)(r^{|n|}) = 0$, so
\[
\widehat{\Delta}\widehat{W}(r) = -l^2 c_0 r^{|n|} + O(r^{|n|}) = O(r^{|n|}),
\]
and likewise
\[
\frac{2rl^2}{n^2+r^2l^2}\partial_r\widehat{W}(r) = \frac{2rl^2}{n^2+r^2l^2}\bigl(|n|c_0 r^{|n|-1} + O(r^{|n|+1})\bigr) = \frac{2|n|l^2 c_0}{n^2}r^{|n|} + O(r^{|n|+2}) = O(r^{|n|}).
\]
Hence $\widehat{W}_1(r) = \widehat{\Delta}\widehat{W}(r) - \frac{2rl^2}{n^2+r^2l^2}\partial_r\widehat{W}(r) = O(r^{|n|})$. For every $|n|\ge 1$, any smooth profile $f(r) = O(r^{|n|})$ has $|f(r)/r|^2 r = O(r^{2|n|-1})$ and $|\partial_r f(r)|^2 r = O(r^{2|n|-1})$, both integrable on $(0,1)$.

For $n = 0$, $W = x_h\cdot u$ vanishes at $r=0$, so $\psi_W(0) = 0$ and $\widehat{W}(r) = r^2\widetilde{\psi}_W(r^2) = O(r^2)$. Thus $W_2 = \widehat{W}/r = r\widetilde{\psi}_W(r^2) = O(r)$. Since $r e^{i\theta}$ is harmonic, $\widehat{\Delta}_{(1)} W_2 = O(r)$, and similarly $u_\theta = (-x_2 u_1 + x_1 u_2)/r$ satisfies $\widehat{u}_\theta(r) = O(r)$.

(2) Since $u|_{r=1} = 0$, we have $\widehat{u}_r(1) = \widehat{u}_\theta(1) = \widehat{u}_z(1) = 0$, so $\widehat{W}(1) = \widehat{u}_r(1) = 0$. The incompressibility condition in cylindrical coordinates reads
\begin{equation}\label{eq:div_cyl}
r(\nabla\cdot u) = \partial_r W + \partial_\theta u_\theta + r\partial_z u_z = 0.
\end{equation}
Evaluating at $r=1$ where $\partial_\theta u_\theta|_{r=1} = \partial_z u_z|_{r=1} = 0$ yields $\partial_r\widehat{W}(1) = 0$. Next, the Cartesian identity $\Delta(x_h\cdot u) = x_h\cdot\Delta u + 2(\partial_1 u_1 + \partial_2 u_2)$ combined with $\nabla\cdot u = 0$ gives the exact kinematic identity
\begin{equation}\label{eq:DeltaW_identity}
\Delta W = U - 2\partial_z u_z.
\end{equation}
Evaluating \eqref{eq:DeltaW_identity} at $r=1$ gives $\widehat{\Delta}\widehat{W}(1) = \widehat{U}(1)$. For $n\ne 0$, since $\partial_r\widehat{W}(1) = 0$, we conclude $\widehat{W}_1(1) = \widehat{\Delta}\widehat{W}(1) - \frac{2l^2}{n^2+l^2}\partial_r\widehat{W}(1) = \widehat{U}(1)$. For $n=0$, $W_2(1) = \widehat{W}(1) = 0$ and $\partial_r W_2(1) = \partial_r\widehat{W}(1) - \widehat{W}(1) = 0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:wu_forcing}]
(1) Taking the divergence of \eqref{eq:res_pde} and using $\nabla\cdot u = 0$, $\nabla V = -2x_h$, and $u\cdot\nabla V = -2W$, we obtain
\begin{equation}\label{eq:pressure_div}
\Delta P_{\mathrm{tot}} = 4\partial_z W + \nabla\cdot f
\end{equation}
(equivalently $\Delta P = 4\partial_z W$ for the Leray-projected form with $g = \mathbb{P}f$). Dotting \eqref{eq:res_pde} with $x_h$ yields
\begin{equation}\label{eq:W_raw}
sW - \nu U + V\partial_z W + r\partial_r P_{\mathrm{tot}} = x_h\cdot f.
\end{equation}
Applying $x_h\cdot\Delta$ to \eqref{eq:res_pde} and noting $x_h\cdot\Delta(0,0,-2W) = 0$, we use the exact identities of \cite[Section~2.2]{CWZ2023}:
\[
x_h\cdot\Delta^2 u = 2\Delta U - \Delta^2 W,
\]
and, substituting \eqref{eq:pressure_div} together with $\nabla V = -2x_h$ and $\Delta V = -4$,
\begin{align*}
x_h\cdot\bigl(\Delta(V\partial_z u) + \nabla\Delta P_{\mathrm{tot}}\bigr)
&= V\partial_z U + 2(\nabla V\cdot\nabla)\partial_z W - 2\nabla V\cdot\partial_z u \\
&\quad - 4\partial_z W + 4x_h\cdot\nabla\partial_z W + x_h\cdot\nabla(\nabla\cdot f) \\
&= V\partial_z U + x_h\cdot\nabla(\nabla\cdot f).
\end{align*}
Passing to Fourier mode $(n,l)$ and invoking Lemma~\ref{lem:delta1_coercive}(1) ($\widehat{\Delta}^2 W = \widehat{\Delta}_1^* W_1$) yields the first equation of \eqref{eq:wu_inhom} with
\[
F_1 = \widehat{x_h\cdot\bigl(\Delta f - \nabla(\nabla\cdot f)\bigr)} = -\widehat{x_h\cdot(\nabla\times\nabla\times f)}.
\]
Since $g = f - \nabla\pi$ with $\Delta\pi = \nabla\cdot f$, we have $\Delta g = \Delta f - \nabla\Delta\pi = \Delta f - \nabla(\nabla\cdot f)$, confirming \eqref{eq:F1_local}.

To derive the second equation of \eqref{eq:wu_inhom}, write \eqref{eq:pressure_div} at mode $(n,l)$ as
\[
\partial_r(r\partial_r\widehat{P}_{\mathrm{tot}}) - \frac{n^2+r^2l^2}{r}\widehat{P}_{\mathrm{tot}} = r\widehat{\Phi}, \qquad \widehat{\Phi} := 4il W + \widehat{\nabla\cdot f}.
\]
Multiplying by $r$, dividing by $n^2+r^2l^2$, differentiating in $r$, and multiplying by $(n^2+r^2l^2)/r$ yields the exact pressure-elimination identity
\[
\widehat{\Delta}_1(r\partial_r\widehat{P}_{\mathrm{tot}}) = \frac{n^2+r^2l^2}{r}\partial_r\!\left(\frac{r^2\widehat{\Phi}}{n^2+r^2l^2}\right) = 4ilr\partial_r W + \frac{8in^2 l W}{n^2+r^2l^2} + r\partial_r(\widehat{\nabla\cdot f}) + \frac{2n^2}{n^2+r^2l^2}\widehat{\nabla\cdot f}.
\]
On the other hand, direct expansion using $V(r)=1-r^2$ gives
\[
il\widehat{\Delta}_1(VW) = il V\widehat{\Delta}_1 W - 4ilr\partial_r W - \frac{4in^2 l W}{n^2+r^2l^2}.
\]
Adding the last two identities cancels the $4ilr\partial_r W$ terms, so applying $\widehat{\Delta}_1$ to \eqref{eq:W_raw} produces the second equation of \eqref{eq:wu_inhom} with $F_2$ given by \eqref{eq:F2_local}. For $g = f - \nabla\pi$ ($\Delta\pi = \nabla\cdot f$), the same identity applied to $\pi$ gives $\widehat{\Delta}_1(r\partial_r\hat\pi) = r\partial_r(\widehat{\nabla\cdot f}) + \frac{2n^2}{n^2+r^2l^2}\widehat{\nabla\cdot f}$, so $F_2 = \widehat{\Delta}_1(r\hat g_r)$ identically. Using $r^2\widehat{\nabla\cdot f} = r\partial_r(r\hat f_r) + inr\hat f_\theta + ilr^2\hat f_z$ in the divergence form \eqref{eq:delta1_defs} of $\widehat{\Delta}_1$ yields \eqref{eq:F2_alt}. The boundary conditions in \eqref{eq:wu_inhom} are Lemma~\ref{lem:r0_bc}(2).

To verify \eqref{eq:F12_H2_bound} directly from the local expressions \eqref{eq:F1_local}--\eqref{eq:F2_local} (without even invoking $H^2$-boundedness of $\mathbb{P}$):
\begin{itemize}
\item Since $|x_h| = r \le 1$, $\|x_h\cdot(\Delta f - \nabla(\nabla\cdot f))\|_{L^2(\Omega_L)} \le \|\Delta f\|_{L^2(\Omega_L)} + \|\nabla(\nabla\cdot f)\|_{L^2(\Omega_L)} \le C\|f\|_{H^2(\Omega_L)}$.
\item For $F_2$, write $\widehat{\Delta}_1(r\hat f_r) = \widehat{\Delta(x_h\cdot f)} - \frac{2rl^2}{n^2+r^2l^2}\partial_r(r\hat f_r)$. First, $\Delta(x_h\cdot f) = x_h\cdot\Delta f + 2(\partial_1 f_1 + \partial_2 f_2)$ has $L^2(\Omega_L)$ norm $\le C\|f\|_{H^2(\Omega_L)}$. Second, by \eqref{eq:coeff_bound}, $\frac{2rl^2}{n^2+r^2l^2} \le |l|$ for $|n|\ge 1$, so
\[
\left\|\frac{2rl^2}{n^2+r^2l^2}\partial_r(r\hat f_r)\right\|_{L^2} \le \bigl\|\partial_r\bigl(r\,\widehat{(\partial_z f)}_r\bigr)\bigr\|_{L^2}.
\]
Because $\partial_r(x_h\cdot h) = e_r\cdot h + x_h\cdot(e_r\cdot\nabla h)$ satisfies $|\partial_r(x_h\cdot h)| \le |h| + |\nabla h|$ pointwise for any vector field $h$, taking $h = \partial_z f_{(n,l)}$ yields
\[
\sqrt{2\pi L_z}\left\|\frac{2rl^2}{n^2+r^2l^2}\partial_r(r\hat f_r)\right\|_{L^2} \le \|\partial_z f_{(n,l)}\|_{L^2(\Omega_L)} + \|\nabla\partial_z f_{(n,l)}\|_{L^2(\Omega_L)} \le C\|f_{(n,l)}\|_{H^2(\Omega_L)}.
\]
\item Finally, $|r\partial_r(\widehat{\nabla\cdot f})| = |\widehat{x_h\cdot\nabla(\nabla\cdot f)}|$ and $\frac{2n^2}{n^2+r^2l^2} \le 2$ give $L^2(\Omega_L)$ norms bounded by $\|\nabla(\nabla\cdot f)\|_{L^2(\Omega_L)} + 2\|\nabla\cdot f\|_{L^2(\Omega_L)} \le C\|f_{(n,l)}\|_{H^2(\Omega_L)}$.
\end{itemize}
Replacing $f$ by $g = \mathbb{P}f$ in the same estimates gives the second bound in \eqref{eq:F12_H2_bound}.

(2) For $n = 0$, $\partial_\theta P_{\mathrm{tot}} = 0$ and $(\Delta u)_\theta = \widehat{\Delta}_{(1)}\hat u_\theta\,e^{ilz}$, so the $e_\theta$-component of \eqref{eq:res_pde} gives the first equation of \eqref{eq:axi_inhom} immediately. For the meridional components $(u_r,u_z)$, let $\omega_\theta = \partial_z u_r - \partial_r u_z$, $W_2 = \hat u_r$, and $\Omega_1 = il\hat\omega_\theta$. From $\nabla\cdot u = \frac{1}{r}\partial_r(r u_r) + \partial_z u_z = 0$ we get $\hat u_z = -\frac{1}{ilr}\partial_r(r W_2)$, whence
\[
\Omega_1 = il(il W_2 - \partial_r\hat u_z) = -l^2 W_2 + \partial_r\!\left(\frac{1}{r}\partial_r(r W_2)\right) = \widehat{\Delta}_{(1)} W_2.
\]
Taking the $e_\theta$-component of the curl of \eqref{eq:res_pde} eliminates $\nabla P_{\mathrm{tot}}$, while
\[
\bigl(\nabla\times(V\partial_z u + (0,0,-2r u_r))\bigr)_\theta = V\partial_z\omega_\theta + 2r\partial_z u_z + 2\partial_r(r u_r) = V\partial_z\omega_\theta + 2r(\nabla\cdot u) = V\partial_z\omega_\theta,
\]
and $(\nabla\times\Delta u)_\theta = (\Delta\omega)_\theta = \widehat{\Delta}_{(1)}\hat\omega_\theta\,e^{ilz}$. Multiplying by $il$ gives the second equation of \eqref{eq:axi_inhom}. The norm bounds on $\hat f_\theta$ and $G_\theta = il(\widehat{\nabla\times f})_\theta$ are immediate from $|\nabla\times f|^2 \le 2|\nabla f|^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vel_recovery_axi}]
Since $W_2 \in V_{(1)}$, integration by parts yields $\|W_2\|_{(1)}^2 = -\langle \Omega_1, W_2\rangle \le \|\Omega_1\|_{L^2}\|W_2\|_{L^2}$. As $r \in (0,1]$, $(1+l^2)\|W_2\|_{L^2}^2 \le \|W_2/r\|_{L^2}^2 + l^2\|W_2\|_{L^2}^2 \le \|W_2\|_{(1)}^2$, which gives the first two bounds in \eqref{eq:vel_recovery_axi}. For $\hat u_z = -\frac{1}{il}(\partial_r W_2 + W_2/r)$, expanding the square and integrating the cross term gives
\[
\bigl\|\partial_r W_2 + W_2/r\bigr\|_{L^2}^2 = \|\partial_r W_2\|_{L^2}^2 + \|W_2/r\|_{L^2}^2 + \int_0^1 \partial_r\bigl(|W_2(r)|^2\bigr)\,dr = \|\partial_r W_2\|_{L^2}^2 + \|W_2/r\|_{L^2}^2,
\]
because $W_2(0) = W_2(1) = 0$. Therefore $\|\hat u_z\|_{L^2} \le |l|^{-1}\|W_2\|_{(1)} \le |l|^{-1}(1+l^2)^{-1/2}\|\Omega_1\|_{L^2}$.
\end{proof}

\subsection{Complete Fredholm Existence and Uniqueness for the Radial Systems}
\label{subsec:fredholm}

\begin{lemma}[Compact embedding and elliptic invertibility of $-\widehat{\Delta}_1$ and $-\widehat{\Delta}_1^*$]\label{lem:delta1_invert}
Let $n \in \mathbb{Z}\setminus\{0\}$ and $l \in \alpha\mathbb{Z}\setminus\{0\}$.
\begin{enumerate}
\item The embeddings $V_1 \hookrightarrow L^2((0,1);r\,dr)$ and $V_{(1)} \hookrightarrow L^2((0,1);r\,dr)$ are compact.
\item For every $G \in L^2((0,1);r\,dr)$, there exist unique weak solutions $v = (-\widehat{\Delta}_1)^{-1}G \in V_1$ and $w = (-\widehat{\Delta}_1^*)^{-1}G \in V_1$ satisfying $\|v\|_1 \le 2\|G\|_{L^2}$ and $\|w\|_1 \le 2\|G\|_{L^2}$. Moreover, the lifted functions $\Phi_v(x_h) := v(r)e^{in\theta}$ and $\Phi_w(x_h) := w(r)e^{in\theta}$ belong to $H^2(D) \cap H^1_0(D)$, the equations $-\widehat{\Delta}_1 v = G$ and $-\widehat{\Delta}_1^* w = G$ hold strongly in $L^2((0,1);r\,dr)$, and the traces $\partial_r v(1), \partial_r w(1)$ are well-defined. In particular, $(-\widehat{\Delta}_1)^{-1}$ and $(-\widehat{\Delta}_1^*)^{-1}$ are compact operators on $L^2((0,1);r\,dr)$.
\item The same conclusions hold for $(-\widehat{\Delta}_{(1)})^{-1}: L^2((0,1);r\,dr) \to V_{(1)}$ with $\|(-\widehat{\Delta}_{(1)})^{-1}G\|_{(1)} \le \|G\|_{L^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Identifying $\phi \in V_1$ with $\Phi_\phi(x_h) := \phi(r)e^{in\theta}$ on the unit disk $D$ gives $\|\Phi_\phi\|_{L^2(D)}^2 = 2\pi\|\phi\|_{L^2}^2$ and $\|\nabla_h\Phi_\phi\|_{L^2(D)}^2 = 2\pi\bigl(\|\partial_r\phi\|_{L^2}^2 + n^2\|\phi/r\|_{L^2}^2\bigr) \le 2\pi\|\phi\|_1^2$, with $\Phi_\phi|_{\partial D} = 0$. Thus $\phi \mapsto \Phi_\phi$ embeds $V_1$ continuously as a closed subspace of $H^1_0(D)$. By the Rellich--Kondrachov compactness theorem on $D$, $H^1_0(D) \hookrightarrow\hookrightarrow L^2(D)$, hence $V_1 \hookrightarrow\hookrightarrow L^2((0,1);r\,dr)$ is compact. The same argument with $\phi(r)e^{i\theta} \in H^1_0(D)$ proves compactness of $V_{(1)} \hookrightarrow\hookrightarrow L^2((0,1);r\,dr)$.

(2) By Lemma~\ref{lem:delta1_coercive}(2), both sesquilinear forms $a_1$ and $a_1^*$ are continuous and coercive on $V_1$ with coercivity constant $\frac{1}{2}$. By the Lax--Milgram theorem, for every $G \in L^2((0,1);r\,dr)$ there exist unique $v,w \in V_1$ satisfying $a_1(v,\psi) = \langle G,\psi\rangle$ and $a_1^*(w,\psi) = \langle G,\psi\rangle$ for all $\psi \in V_1$, with $\|v\|_1, \|w\|_1 \le 2\|G\|_{L^2}$. In the distributional sense on $(0,1)$,
\[
-\widehat{\Delta}v = G - \frac{2rl^2}{n^2+r^2l^2}\partial_r v \in L^2((0,1);r\,dr),
\]
and, integrating the last term of $a_1^*$ by parts via \eqref{eq:delta1_adj},
\[
-\widehat{\Delta}w = G + \frac{2rl^2}{n^2+r^2l^2}\partial_r w + \frac{4n^2 l^2}{(n^2+r^2l^2)^2} w \in L^2((0,1);r\,dr),
\]
since both coefficients $\frac{2rl^2}{n^2+r^2l^2} \le |l|$ and $\frac{4n^2l^2}{(n^2+r^2l^2)^2} \le 4l^2$ are bounded on $(0,1]$. Testing against any $\Psi \in C^\infty_c(D)$ via orthogonal angular Fourier projection (whose $n$-th mode belongs to $V_1$ and vanishes to order $|n|$ at $r=0$), it follows that $\Phi_v, \Phi_w \in H^1_0(D)$ satisfy $(-\Delta_h + l^2)\Phi_v, (-\Delta_h + l^2)\Phi_w \in L^2(D)$ in the distributional sense on all of $D$. Standard elliptic $H^2$-regularity on the smooth disk $D$ yields $\Phi_v, \Phi_w \in H^2(D) \cap H^1_0(D)$; hence $-\widehat{\Delta}_1 v = G$ and $-\widehat{\Delta}_1^* w = G$ hold strongly in $L^2((0,1);r\,dr)$, and the radial traces $\partial_r v(1), \partial_r w(1)$ exist by the $H^2(D) \to H^{1/2}(\partial D)$ trace theorem. Compactness on $L^2((0,1);r\,dr)$ follows from Part~(1).

(3) On $V_{(1)}$, $-\widehat{\Delta}_{(1)}$ corresponds to the symmetric inner product $\langle \phi,\psi\rangle_{(1)}$, so the same Lax--Milgram and $H^2(D)$ elliptic regularity argument applies verbatim with coercivity constant $1$.
\end{proof}

In what follows, fix once and for all a smooth radial boundary cutoff $\chi \in C^\infty([0,1])$ with $\chi \equiv 0$ on $[0,1/2]$ and $\chi(1) = 1$.

\begin{theorem}[Fredholm existence and uniqueness for the non-axisymmetric systems]\label{thm:fredholm_existence}
Let $n \in \mathbb{Z}\setminus\{0\}$, $l \in \alpha\mathbb{Z}\setminus\{0\}$, $\nu > 0$, and $\lambda \in \mathbb{C}$, and let $c_1, c_3 > 0$ be the universal constants of \cite[Propositions~4.2 and~5.6]{CWZ2023}.
\begin{enumerate}
\item \emph{(Inhomogeneous artificial-BC system.)} If $l\lambda_i \le c_1|\nu nl|^{1/2}$, then for every $(F_1,F_2) \in L^2((0,1);r\,dr)^2$, the artificial-boundary system
\begin{equation}\label{eq:wu_art}
\left\{\begin{aligned}
-\nu\bigl(2\widehat{\Delta}U - \widehat{\Delta}_1^* W_1\bigr) + il(\lambda - r^2)U &= F_1, \\
-\nu\widehat{\Delta}_1 U + il(\lambda - r^2)W_1 + \frac{4in^2 l W}{n^2+r^2l^2} &= F_2, \\
W_1 = \widehat{\Delta}_1 W, \qquad W(1) = W_1(1) = U(1) &= 0,
\end{aligned}\right.
\end{equation}
admits a unique strong solution $(W,U,W_1) \in V_1^3$ with $\Phi_W,\Phi_U,\Phi_{W_1} \in H^2(D) \cap H^1_0(D)$ (so $\partial_r W(1)$ is well-defined and the a priori bounds of \cite[Proposition~4.2]{CWZ2023} hold).
\item \emph{(Homogeneous boundary-value system.)} Under the same condition $l\lambda_i \le c_1|\nu nl|^{1/2}$, the homogeneous non-vanishing boundary-value system
\begin{equation}\label{eq:wu_hom}
\left\{\begin{aligned}
-\nu\bigl(2\widehat{\Delta}U^b - \widehat{\Delta}_1^* W_1^b\bigr) + il(\lambda - r^2)U^b &= 0, \\
-\nu\widehat{\Delta}_1 U^b + il(\lambda - r^2)W_1^b + \frac{4in^2 l W^b}{n^2+r^2l^2} &= 0, \\
W_1^b = \widehat{\Delta}_1 W^b, \qquad W^b(1) = 0,\quad W_1^b(1) = U^b(1) &= 1,
\end{aligned}\right.
\end{equation}
admits a unique strong solution $(W^b,U^b,W_1^b)$ with $W^b \in V_1$, $U^b - \chi, W_1^b - \chi \in V_1$, and lifted fields $\Phi_{W^b} \in H^2(D)\cap H^1_0(D)$ and $\Phi_{U^b}, \Phi_{W_1^b} \in H^2(D)$ (so $\partial_r W^b(1)$ is well-defined).
\item \emph{(Auxiliary scalar ODEs of \cite[Sections~5 and~8.2]{CWZ2023}.)} If $l\lambda_i \le c_3|\nu nl|^{1/2}$, then the scalar boundary-value problem
\[
-\nu\widehat{\Delta}_1 U_a + il(\lambda - r^2)U_a = 0, \qquad U_a(1) = 1, \qquad \widehat{\Delta}_1 W_a = U_a, \qquad W_a(1) = 0,
\]
admits a unique strong solution $(U_a,W_a)$ with $U_a - \chi \in V_1$, $W_a \in V_1$, $\Phi_{U_a} \in H^2(D)$, and $\Phi_{W_a} \in H^2(D)\cap H^1_0(D)$ (so $\partial_r W_a(1)$ is well-defined).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Define the bounded operator $\mathcal{B}_1: L^2 \to L^2$ by
\[
\mathcal{B}_1(W_1) := -il(\lambda - r^2)W_1 + \frac{4in^2 l}{n^2+r^2l^2}(-\widehat{\Delta}_1)^{-1} W_1.
\]
Using $W = -(-\widehat{\Delta}_1)^{-1}W_1$, the second equation of \eqref{eq:wu_art} is equivalent to
\begin{equation}\label{eq:U_elim}
-\nu\widehat{\Delta}_1 U = F_2 + \mathcal{B}_1(W_1) \iff U = \mathcal{T}_U(F_2) + \mathcal{K}_U(W_1),
\end{equation}
where $\mathcal{T}_U(F_2) := \nu^{-1}(-\widehat{\Delta}_1)^{-1}F_2$ and $\mathcal{K}_U(W_1) := \nu^{-1}(-\widehat{\Delta}_1)^{-1}\mathcal{B}_1(W_1)$ are bounded maps $L^2 \to V_1$ by Lemma~\ref{lem:delta1_invert}(2).

Next, substitute $\widehat{\Delta}U = \widehat{\Delta}_1 U + \frac{2rl^2}{n^2+r^2l^2}\partial_r U$ together with \eqref{eq:U_elim} into the first equation of \eqref{eq:wu_art}:
\[
-2\nu\widehat{\Delta}_1 U - \frac{4\nu rl^2}{n^2+r^2l^2}\partial_r U + \nu\widehat{\Delta}_1^* W_1 + il(\lambda - r^2)U = F_1,
\]
which rearranges algebraically to
\[
-\nu\widehat{\Delta}_1^* W_1 = (-F_1 + 2F_2) + 2\mathcal{B}_1(W_1) - \frac{4\nu rl^2}{n^2+r^2l^2}\partial_r U + il(\lambda - r^2)U.
\]
Applying $\nu^{-1}(-\widehat{\Delta}_1^*)^{-1}$ to both sides reduces \eqref{eq:wu_art} equivalently to the single $L^2$-operator equation
\begin{equation}\label{eq:fredholm_eq}
(I + \mathcal{K})W_1 = \mathcal{R}(F_1,F_2),
\end{equation}
where
\begin{align*}
\mathcal{K}(W_1) &:= -\nu^{-1}(-\widehat{\Delta}_1^*)^{-1}\!\left(2\mathcal{B}_1(W_1) - \frac{4\nu rl^2}{n^2+r^2l^2}\partial_r\bigl(\mathcal{K}_U W_1\bigr) + il(\lambda - r^2)\mathcal{K}_U W_1\right), \\
\mathcal{R}(F_1,F_2) &:= \nu^{-1}(-\widehat{\Delta}_1^*)^{-1}\!\left(-F_1 + 2F_2 - \frac{4\nu rl^2}{n^2+r^2l^2}\partial_r\bigl(\mathcal{T}_U F_2\bigr) + il(\lambda - r^2)\mathcal{T}_U F_2\right).
\end{align*}
Because $\mathcal{K}_U: L^2 \to V_1$ is bounded, the map $W_1 \mapsto \partial_r(\mathcal{K}_U W_1)$ is bounded $L^2 \to L^2$, and the coefficient $\frac{4\nu rl^2}{n^2+r^2l^2}$ is bounded on $(0,1]$ by \eqref{eq:coeff_bound}. Thus the expression inside the parentheses of $\mathcal{K}$ defines a bounded operator $L^2 \to L^2$. Composing with the compact operator $-\nu^{-1}(-\widehat{\Delta}_1^*)^{-1}: L^2 \to L^2$ (Lemma~\ref{lem:delta1_invert}(2)), we conclude that $\mathcal{K}: L^2 \to L^2$ is compact.

By the Fredholm Alternative, $I + \mathcal{K}$ is bijective on $L^2$ if and only if $\ker(I + \mathcal{K}) = \{0\}$. If $(I+\mathcal{K})W_1 = 0$, then setting $U := \mathcal{K}_U(W_1) \in V_1$ and $W := -(-\widehat{\Delta}_1)^{-1}W_1 \in V_1$ yields a strong solution $(W,U,W_1) \in V_1^3$ of \eqref{eq:wu_art} with $F_1 = F_2 = 0$ and $\Phi_W,\Phi_U,\Phi_{W_1} \in H^2(D) \cap H^1_0(D)$ (by Lemma~\ref{lem:delta1_invert}(2)). Lifting the homogeneous coupled system to $D$, every radial drift coefficient $\frac{2rl^2}{n^2+r^2l^2}\partial_r\phi = \frac{2l^2}{n^2+|x_h|^2 l^2}(x_h\cdot\nabla_h\Phi_\phi)$ and zero-order coefficient $\frac{4n^2 l^2}{(n^2+|x_h|^2 l^2)^2}$ is $C^\infty(\overline{D})$ because $n^2 + |x_h|^2 l^2 \ge n^2 \ge 1$ is strictly bounded away from zero; standard elliptic bootstrapping on the smooth disk $D$ therefore promotes $\Phi_W,\Phi_U,\Phi_{W_1} \in C^\infty(\overline{D})$, so $W, U, W_1 \in C^\infty([0,1]) \subset H^2(0,1)$ vanish to order $|n|$ at $r = 0$. Since $l\lambda_i \le c_1|\nu nl|^{1/2}$, the a priori estimate of \cite[Proposition~4.2]{CWZ2023} gives $(W_1,U) = (0,0)$, so $W_1 = 0$. Hence $I + \mathcal{K}$ is invertible on $L^2$, and for every $(F_1,F_2) \in L^2 \times L^2$, $W_1 = (I+\mathcal{K})^{-1}\mathcal{R}(F_1,F_2)$, $U = \mathcal{T}_U(F_2) + \mathcal{K}_U(W_1)$, and $W = -(-\widehat{\Delta}_1)^{-1}W_1$ furnish the unique strong solution of \eqref{eq:wu_art} with $H^2(D)$-regularity (and $C^\infty([0,1])$ regularity whenever $F_1(r)e^{in\theta}, F_2(r)e^{in\theta} \in C^\infty(\overline{D})$).

(2) Fix a smooth radial cutoff $\chi \in C^\infty([0,1])$ with $\chi \equiv 0$ on $[0,1/2]$ and $\chi(1) = 1$, and set $W_\chi := -(-\widehat{\Delta}_1)^{-1}\chi \in V_1$. Writing $U^b = \chi + \widetilde{U}$, $W_1^b = \chi + \widetilde{W}_1$, and $W^b = W_\chi + \widetilde{W}$, system \eqref{eq:wu_hom} is equivalent to \eqref{eq:wu_art} for $(\widetilde{W},\widetilde{U},\widetilde{W}_1) \in V_1^3$ with smooth forcing
\[
\widetilde{F}_1 := \nu(2\widehat{\Delta} - \widehat{\Delta}_1^*)\chi - il(\lambda-r^2)\chi \in L^2, \qquad \widetilde{F}_2 := \nu\widehat{\Delta}_1\chi - il(\lambda-r^2)\chi - \frac{4in^2 l W_\chi}{n^2+r^2l^2} \in L^2.
\]
Part~(1) immediately yields a unique strong solution $(\widetilde{W},\widetilde{U},\widetilde{W}_1) \in V_1^3$, hence a unique strong solution $(W^b,U^b,W_1^b)$ of \eqref{eq:wu_hom} (which is $C^\infty(\overline{D})$ after lifting, hence $C^\infty([0,1])$).

(3) Writing $U_a = \chi + \widetilde{U}_a$ with $\widetilde{U}_a \in V_1$ reduces $-\nu\widehat{\Delta}_1 U_a + il(\lambda-r^2)U_a = 0$ to
\[
\bigl(I + \nu^{-1}(-\widehat{\Delta}_1)^{-1}\circ il(\lambda - r^2)\bigr)\widetilde{U}_a = \nu^{-1}(-\widehat{\Delta}_1)^{-1}\bigl(\nu\widehat{\Delta}_1\chi - il(\lambda - r^2)\chi\bigr).
\]
By Lemma~\ref{lem:delta1_invert}(2), the perturbation $\nu^{-1}(-\widehat{\Delta}_1)^{-1}\circ il(\lambda-r^2)$ is compact on $L^2$. Any element $v \in \ker\bigl(I + \nu^{-1}(-\widehat{\Delta}_1)^{-1}\circ il(\lambda-r^2)\bigr)$ belongs to $V_1$ with $\Phi_v \in H^2(D)\cap H^1_0(D)$ and solves $(-\Delta_h + l^2)\Phi_v = -\frac{2l^2}{n^2+|x_h|^2 l^2}(x_h\cdot\nabla_h\Phi_v) - \frac{il}{\nu}(\lambda - |x_h|^2)\Phi_v$ on $D$. Because all coefficients are $C^\infty(\overline{D})$ (as $n^2 \ge 1$), elliptic bootstrapping yields $\Phi_v \in C^\infty(\overline{D})$ and hence $v \in C^\infty([0,1]) \subset H^2(0,1)$ (unweighted), solving $-\nu\widehat{\Delta}_1 v + il(\lambda-r^2)v = 0$ with $v(0) = v(1) = 0$. For $l\lambda_i \le c_3|\nu nl|^{1/2}$, \cite[Proposition~5.6]{CWZ2023} therefore forces $v = 0$. The Fredholm Alternative gives unique existence of $U_a$ (smooth by elliptic bootstrapping), and Lemma~\ref{lem:delta1_invert}(2) then yields $W_a = -(-\widehat{\Delta}_1)^{-1}U_a \in V_1$ with $\Phi_{W_a} \in C^\infty(\overline{D})$.
\end{proof}

\begin{proposition}[Fredholm existence and uniqueness for the axisymmetric systems]\label{prop:fredholm_axi}
Let $l \in \alpha\mathbb{Z}\setminus\{0\}$, $\nu > 0$, and $\lambda \in \mathbb{C}$, and let $c_7 \in (0,1]$ be the constant of \cite[Proposition~7.1]{CWZ2023}. If $l\lambda_i \le c_7|\nu l|^{1/2}$, then:
\begin{enumerate}
\item For every $F \in L^2((0,1);r\,dr)$, the Dirichlet problem $-\nu\widehat{\Delta}_{(1)} J + il(\lambda - r^2)J = F$, $J(1) = 0$, admits a unique strong solution $J \in V_{(1)}$ (with $J(r)e^{i\theta} \in H^2(D)\cap H^1_0(D)$).
\item The homogeneous boundary-value problem
\begin{equation}\label{eq:axi_hom}
-\nu\widehat{\Delta}_{(1)}\Omega_1^b + il(\lambda - r^2)\Omega_1^b = 0, \qquad \Omega_1^b = \widehat{\Delta}_{(1)} W_2^b, \qquad W_2^b(1) = 0,\quad \Omega_1^b(1) = 1,
\end{equation}
admits a unique strong solution $(\Omega_1^b,W_2^b)$ with $\Omega_1^b - \chi \in V_{(1)}$, $W_2^b \in V_{(1)}$, $\Omega_1^b(r)e^{i\theta} \in H^2(D)$, and $W_2^b(r)e^{i\theta} \in H^2(D)\cap H^1_0(D)$ (so $\partial_r W_2^b(1)$ is well-defined).
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:delta1_invert}(3), $(-\widehat{\Delta}_{(1)})^{-1}: L^2 \to V_{(1)} \hookrightarrow\hookrightarrow L^2$ is compact, so Part~(1) reduces to $(I + \mathcal{K}_{(1)})J = \nu^{-1}(-\widehat{\Delta}_{(1)})^{-1}F$ with compact $\mathcal{K}_{(1)} := \nu^{-1}(-\widehat{\Delta}_{(1)})^{-1}\circ il(\lambda - r^2)$. By \cite[Proposition~7.1]{CWZ2023} (applicable to any kernel element $J$, which is promoted to $J(r)e^{i\theta} \in C^\infty(\overline{D})$ and hence $J \in C^\infty([0,1])$ by elliptic bootstrapping on $D$), $\ker(I+\mathcal{K}_{(1)}) = \{0\}$ whenever $l\lambda_i \le c_7|\nu l|^{1/2}$, giving unique strong existence by the Fredholm Alternative. Part~(2) follows by setting $\Omega_1^b = \chi + \widetilde{\Omega}_1$, solving Part~(1) for $\widetilde{\Omega}_1 \in V_{(1)}$ with $F = \nu\widehat{\Delta}_{(1)}\chi - il(\lambda-r^2)\chi \in L^2$, and setting $W_2^b := -(-\widehat{\Delta}_{(1)})^{-1}\Omega_1^b \in V_{(1)}$.
\end{proof}

\begin{remark}[Auxiliary elliptic equations with frozen spectral potential]\label{rem:const_coeff_ode}
The same Fredholm argument applies directly to the auxiliary elliptic problems with the spectral potential frozen at $r = 1$, namely $-\nu\widehat{\Delta}_1 U + il(\lambda-1)U = 0$ ($U(1)=1$) and $-\nu\widehat{\Delta}_{(1)} U + il(\lambda-1)U = 0$ ($U(1)=1$) appearing in \cite[Section~5.1, Lemma~7.1, and Section~8.2]{CWZ2023}: their homogeneous Dirichlet kernels vanish directly by energy pairing (taken in the weighted inner product $\langle \cdot, (n^2 + r^2 l^2)^{-1} U\rangle$ together with the Poincar\'e inequality of~\cite[Lemma~5.1]{CWZ2023} for $-\widehat{\Delta}_1$, and unweighted $L^2_r$ pairing for $-\widehat{\Delta}_{(1)}$) whenever $2l\lambda_i \le |l(\lambda-1)|$ or $3l\lambda_i \le \nu(n^2+l^2)$ (resp.\ $3l\lambda_i \le \nu(1+l^2)$).
\end{remark}

\section{Quantitative Inputs from \texorpdfstring{\cite{CWZ2023}}{[CWZ23]}, Resolvent Proofs, and Semigroup Decay}
\label{app:resolvent}

This appendix records the quantitative artificial-BC and boundary-corrector bounds imported from~\cite{CWZ2023}, the disk-lifted $H^2(D)$ density transfer, the explicit universal constant $c_*$ and threshold $\nu_0(L_z)$, minor typographical corrections for~\cite{CWZ2023}, and the proofs of Lemmas~\ref{lem:spectral-margin} and~\ref{lem:corrector-L2}, Propositions~\ref{prop:WU-box} and~\ref{prop:axi-resolvent}, and Theorem~\ref{thm:semigroup}.

We summarize in our notation the quantitative estimates from~\cite{CWZ2023} used below (recalling that~\cite{CWZ2023} uses the cylinder-weighted norms $\|f\|_{L^p}^p = \int_0^1 |f(r)|^p\,r\,dr$, so that $\|r J_1\|_{L^1}$ in~\cite[Proposition~7.1]{CWZ2023} equals $\int_0^1 r^2 |J_1(r)|\,dr$, and that every radial solution below is understood in the strong disk-lifted $H^2(D)$ class constructed in Theorem~\ref{thm:fredholm_existence} and Proposition~\ref{prop:fredholm_axi}, which excludes singular logarithmic radial profiles at $r=0$; see Remark~\ref{rem:cwz-typos} for minor typographical corrections and case-verification remarks for~\cite{CWZ2023}).

\emph{Transfer from unweighted $H^2(0,1)$ to disk-lifted $H^2(D)$ solutions.} Although certain radial a priori estimates in~\cite{CWZ2023} (such as~\cite[Proposition~5.6]{CWZ2023}) are stated for unweighted $H^2(0,1)$ profiles, every bound in Propositions~\ref{prop:cwz-nonaxi} and~\ref{prop:cwz-axi} transfers automatically to the disk-lifted $H^2(D)$ solutions of Theorem~\ref{thm:fredholm_existence} and Proposition~\ref{prop:fredholm_axi} by density: for any $L^2((0,1); r\,dr)$ forcing data (in the non-axisymmetric $(W, W_1, U)$ system, the axisymmetric meridional $(\Omega_1, W_2)$ system, or the axisymmetric pure-swirl $\hat u_\theta$ equation), approximating the forcing in $L^2((0,1); r\,dr)$ by smooth compactly supported radial functions $F_j \in C_c^\infty((0,1))$ produces disk-lifted solutions whose elliptic bootstrapping on the smooth disk $D$ places them in $C^\infty(\overline{D})$ (hence their radial profiles lie in $C^\infty([0,1]) \subset H^2(0,1)$). Applying the estimates of~\cite{CWZ2023} to these smooth approximations and passing to the limit via the bounded Fredholm inverses of Theorem~\ref{thm:fredholm_existence} and Proposition~\ref{prop:fredholm_axi} (which converge in $H^2(D)$, hence preserve both weighted radial norms and the wall-derivative trace $\partial_r W(1)$ or $\partial_r W_2(1)$) yields the same estimates for all disk-lifted $H^2(D)$ solutions.

\begin{proposition}[{\cite[Propositions~4.2, 5.1, 5.2, and 6.1]{CWZ2023}}]
\label{prop:cwz-nonaxi}
Let $n \in \mathbb{Z}\setminus\{0\}$ and $l \in \frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\}$. There exist universal constants $c_1, c_4, c_4', c_5, c_6 \in (0,1)$ and $C > 0$, independent of $\nu, n, l, \lambda$, such that:
\begin{enumerate}
\item[(i)] \emph{(Artificial-BC inhomogeneous system.)} If $l\lambda_i \le c_1 |\nu nl|^{1/2}$ and $(W^{\mathrm{art}}, W_1^{\mathrm{art}}, U^{\mathrm{art}})$ solves the inhomogeneous system with artificial boundary conditions $W^{\mathrm{art}}(1) = W_1^{\mathrm{art}}(1) = U^{\mathrm{art}}(1) = 0$,
\begin{equation}\label{eq:art-sys}
\begin{cases}
-\nu\bigl(2\widehat{\Delta} U^{\mathrm{art}} - \widehat{\Delta}_1^* W_1^{\mathrm{art}}\bigr) + il(\lambda - r^2) U^{\mathrm{art}} = F_1,\\
-\nu\widehat{\Delta}_1 U^{\mathrm{art}} + il(\lambda - r^2) W_1^{\mathrm{art}} + \dfrac{4in^2 l W^{\mathrm{art}}}{n^2 + r^2 l^2} = F_2,\\
W_1^{\mathrm{art}} = \widehat{\Delta}_1 W^{\mathrm{art}}, \qquad W^{\mathrm{art}}(0) = U^{\mathrm{art}}(0) = 0,
\end{cases}
\end{equation}
then
\begin{align}
\bigl(|\nu nl|^{1/2} + |\nu\lambda l^2|^{1/3} + |l\lambda_i|\bigr)\|(W_1^{\mathrm{art}}, U^{\mathrm{art}})\|_{L^2} &\le C\|(F_1, F_2)\|_{L^2}, \label{eq:cwz-42-L2}\\
|\partial_r W^{\mathrm{art}}(1)| &\le C(|n|+|l|)^{5/4}|n|^{-1}|l|^{-1/4}\notag\\
&\qquad\times\bigl(|\nu nl|^{1/2} + |\nu\lambda l^2|^{1/3}\bigr)^{-3/4}\|(F_1, F_2)\|_{L^2}. \label{eq:cwz-42-bdry}
\end{align}
\item[(ii)] \emph{(Approximate elliptic system.)} If $l\lambda_i \le \min(c_4,c_5)|\nu nl|^{1/2}$ and $0 < \nu < \min(c_4',c_5)\min(|l|,1)$, and $(U_a, W_a)$ solves $-\nu\widehat{\Delta}_1 U_a + il(\lambda - r^2) U_a = 0$, $\widehat{\Delta}_1 W_a = U_a$, $U_a(1) = 1$, $W_a(1) = 0$, $U_a(0) = W_a(0) = 0$, then
\begin{equation}\label{eq:cwz-51-52}
|\partial_r W_a(1)| \ge C^{-1} A^{-1}, \qquad \|U_a\|_{L^2((0,\rho);\,r\,dr)}^2 \le C \rho |U_a(\rho)|^2 A(\rho)^{-1} \quad \forall \rho \in (0,1].
\end{equation}
\item[(iii)] \emph{(Boundary-corrector system.)} If $l\lambda_i \le c_6 |\nu nl|^{1/2}$ and $0 < \nu < c_6\min(|l|,1)$, and $(W^b, W_1^b, U^b)$ solves the homogeneous system~\eqref{eq:art-sys} with $F_1 = F_2 = 0$ and nonvanishing boundary conditions $W^b(1) = 0$, $W_1^b(1) = U^b(1) = 1$, then
\begin{equation}\label{eq:cwz-61}
|\partial_r W^b(1)| \ge C^{-1} A^{-1}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proposition}[{\cite[Propositions~7.1 and 7.2, Lemma~7.1, and Remark~9.2]{CWZ2023}}]
\label{prop:cwz-axi}
Let $n = 0$ and $l \in \frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\}$. There exist universal constants $c_7, c_8, c_9 \in (0,1)$ and $C > 0$ such that:
\begin{enumerate}
\item[(i)] If $l\lambda_i \le c_7|\nu l|^{1/2}$ and $J_1$ solves $-\nu\widehat{\Delta}_{(1)} J_1 + il(\lambda - r^2) J_1 = F$ with $J_1(0) = J_1(1) = 0$, then
\begin{equation}\label{eq:cwz-71}
\bigl(|\nu l|^{1/2} + |\nu\lambda l^2|^{1/3}\bigr)\|J_1\|_{L^2} + \nu^{1/6}|l|^{5/6}\int_0^1 r^2 |J_1(r)|\,dr \le C\|F\|_{L^2}.
\end{equation}
\item[(ii)] If $l\lambda_i \le c_8|\nu l|^{1/2}$ and $0 < \nu < c_9\min(|l|,1)$, and $(\Omega_1^b, W_2^b)$ solves $-\nu\widehat{\Delta}_{(1)}\Omega_1^b + il(\lambda - r^2)\Omega_1^b = 0$, $\widehat{\Delta}_{(1)} W_2^b = \Omega_1^b$, $W_2^b(1) = 0$, $\Omega_1^b(1) = 1$, $W_2^b(0) = \Omega_1^b(0) = 0$, then
\begin{equation}\label{eq:cwz-72}
|\partial_r W_2^b(1)| \ge C^{-1}\widetilde{A}^{-1}.
\end{equation}
\item[(iii)] The unique solution $J$ of $\widehat{\Delta}_{(1)} J = 0$ with $J(0) = 0$, $J(1) = 1$ satisfies $0 \le J(r) \le r$ and $\partial_r J(r) \ge 0$ for all $r \in [0,1]$.
\end{enumerate}
\end{proposition}

\begin{remark}[Typographical and case-coverage clarifications for~\cite{CWZ2023}]
\label{rem:cwz-typos}
Several minor typographical slips and one case-split omission in the printed proofs of~\cite{CWZ2023} are clarified as follows:
\begin{enumerate}
\item[(a)] \emph{Minor typos:} Proposition~6.1 states $\lambda_i \le c_6|\nu nl|^{1/2}$ (and system~(6.1) prints $W$ for $W_1$), whereas its proof in~\cite[Section~6]{CWZ2023} (and the error system~(6.3) and~\cite[Section~8.2]{CWZ2023}) uses $l\lambda_i \le c_6|\nu nl|^{1/2}$ and $W_1$; Proposition~7.2 prints a stray factor $n$ in $l\lambda_i \le c_8|\nu nl|^{1/2}$, whereas its proof uses $l\lambda_i \le c_8|\nu l|^{1/2}$; in Case~2 of Proposition~7.2 (the two displays preceding and including eq.~(7.10)), a stray factor $\nu$ multiplies $\|F\|_{L^2}$, whereas the correct bound without $\nu$ is used in eq.~(7.11). Likewise, the omitted scaling of~\cite[Proposition~5.4]{CWZ2023} follows from~\cite[Proposition~5.3]{CWZ2023} via $r = \rho x$, $l' = \rho l$, $\nu' = \nu/\rho^3$, $\lambda' = \lambda/\rho^2$; the citation of Proposition~5.3 in the Airy residual step of Proposition~5.1 refers to Proposition~5.6; the complex-parameter bound in Proposition~7.1 follows by moving the imaginary part $l\lambda_i J_1$ to the right-hand side and absorbing it via the real-parameter estimate (as in Proposition~4.2); in Lemma~7.1, the trace estimate uses the cylinder-weighted $L^1_r$ product norm $1 = |U(1)|^2 \le \|(2\partial_r U + U/r)U\|_{L^1_r} \le \|2\partial_r U + U/r\|_{L^2_r}\|U\|_{L^2_r}$ (rather than the printed $L^2$ label on the product) and the intermediate line uses $\nu\widetilde{A}_1^2\|U\|_{L^2(0,s)}^2 \le \Psi_3(s)$; and the weighted integral in Lemma~9.9 uses $(1-r)^4$ under the square root (likewise, Lemma~5.2 prints $A_1(s)^{1/2}$ for $A_1(s)$, and Proposition~7.2 Case~2 prints $\nu(n^2+l^2)/3$, $\partial_r W_5(1)$, and $|\partial_r W_{1,e}(1)|$ for $\nu(1+l^2)/3$, $\partial_r W_{1,a}(1)$, and $|\partial_r W_{1,a}(1)|$).
\item[(b)] \emph{Exhaustive case coverage in Propositions~5.1 and~7.2:} In~\cite[Sections~5.3 and~7]{CWZ2023}, the printed case split (Case~1: $l\lambda_i \le \max(|l(\lambda-1)|/2, \nu(m^2+l^2)/3)$ and $|\nu/l|^{1/3} B_m \ge c^{-1}$; Case~2: $l\lambda_i \ge \max(|l(\lambda-1)|/2, \nu(m^2+l^2)/3)$, with $m = |n|$ for $n\ne 0$ and $m = 1$ for $n = 0$, $B_m^2 := m^2 + l^2 + |l(\lambda-1)|/\nu$) omits the admissible regime where both $l\lambda_i < \max(|l(\lambda-1)|/2, \nu(m^2+l^2)/3)$ and $|\nu/l|^{1/3} B_m < c^{-1}$ (e.g., $s = 0$, $\lambda = 1$, $\nu \ll 1$). Splitting instead exclusively according to $q^{-1/3} B_m \ge c^{-1}$ versus $q^{-1/3} B_m < c^{-1}$ (where $q := |l|/\nu > 1$) is completely exhaustive and closes both proofs without structural modification:
\begin{itemize}
\item If $q^{-1/3} B_m \ge c^{-1}$ and $l\lambda_i \le c|\nu m l|^{1/2}$, then violating $l\lambda_i \le \max(|l(\lambda-1)|/2, \nu(m^2+l^2)/3)$ would force $B_m^2 = q|\lambda-1| + m^2 + l^2 \le 5 q l\lambda_i / |l| \le 5 c (m q)^{1/2} \le 5 c (B_m q)^{1/2}$ (since $m \le B_m$), hence $q^{-1/3} B_m \le (5c)^{2/3} < c^{-1}$ for $c > 0$ sufficiently small, a contradiction. Thus Case~1 of~\cite{CWZ2023} applies whenever $q^{-1/3} B_m \ge c^{-1}$.
\item If $q^{-1/3} B_m < c^{-1}$, then (taking $l > 0$ by complex conjugation) the Airy parameters $L := (2l/\nu)^{1/3} = (2q)^{1/3}$ and $d := \frac{\lambda - 1}{2} - \frac{i(m^2+l^2)\nu}{2l}$ satisfy $|L d| \le 2^{-2/3} q^{-2/3} B_m^2 \le 2^{-2/3} c^{-2}$ and $\operatorname{Im}(L d) \le \frac{1}{2} L \lambda_i = 2^{-2/3} l\lambda_i/(\nu^{1/3} l^{2/3}) \le 2^{-2/3} c (m/q^{1/3})^{1/2} \le 2^{-2/3} c^{1/2}$ (since $m \le B_m < c^{-1} q^{1/3}$), which is $\le \delta_0$ for $c > 0$ small (where the Airy zero-free and logarithmic-derivative bounds in~\cite[Lemmas~9.8--9.9]{CWZ2023} rest on~\cite[Lemmas~8.1--8.3]{CLWZ2020} and~\cite{Romanov1973}). Hence the Airy construction of~\cite[Sections~5.3 and~7]{CWZ2023} applies directly on the entire complementary regime $q^{-1/3} B_m < c^{-1}$, yielding residual $\|F\|_{L^2} \lesssim_c \nu L^{1/2}$, boundary-derivative error $\lesssim_c \nu^{-1/6}|l|^{-5/6}\|F\|_{L^2} \lesssim_c L^{-2}$, and principal Airy lower bound $\ge c' L^{-1}$ (using the $e^{-\beta y}$-weighted Romanov Airy integral with $\beta = \sqrt{m^2+l^2}/L \le c^{-1}$ and $\frac{1}{2}L\lambda_i \le \delta_0$ when $m+|l| \ge L$, non-vanishing on this compact set by~\cite[Lemmas~8.1--8.3]{CLWZ2020} and~\cite{Romanov1973}), which absorbs the error for $\nu/\min(|l|,1)$ sufficiently small and yields~\eqref{eq:cwz-51-52} and~\eqref{eq:cwz-72} on the entire half-plane $l\lambda_i \le c|\nu m l|^{1/2}$.
\end{itemize}
\end{enumerate}
\end{remark}

Let $c_3 \in (0,1)$ be the universal constant of~\cite[Proposition~5.6]{CWZ2023}, and let $c_0 := \frac{1}{4}\min\{\lambda_1(D), 1\}$. We fix once and for all the universal enhanced-dissipation constant $c_* > 0$ (independent of $L_z$ and $\nu$) and the viscosity threshold $\nu_0(L_z) \in (0, 1)$:
\begin{equation}\label{eq:nu0-mu-def}
\begin{aligned}
c_* &:= \frac14\sqrt{2\pi}\min(c_1, c_3, c_4, c_5, c_6, c_7, c_8), \qquad \mu := c_*\Bigl(\frac{\nu}{L_z}\Bigr)^{1/2},\\
\nu_0(L_z) &:= \min\!\left(\frac12\min(c_4', c_5, c_6, c_9)\min\Bigl(\frac{2\pi}{L_z}, 1\Bigr),\; \frac{L_z}{4 c_*^2},\; \frac{c_*^2}{c_0^2 L_z}\right).
\end{aligned}
\end{equation}
Then for all $L_z > 0$, all $\nu \in (0, \nu_0(L_z)]$, all $s \in \mathbb{C}$ with $\operatorname{Re}(s) \ge -2\mu$, all $l \in \frac{2\pi}{L_z}\mathbb{Z}\setminus\{0\}$, and all $n \in \mathbb{Z}$, we have automatically: (a)~$0 < \nu < \min(c_4',c_5,c_6,c_9)\min(|l|,1)$, (b)~$l\lambda_i = -\operatorname{Re}(s) \le 2\mu \le \frac12\min(c_1,c_3,c_4,c_5,c_6,c_7,c_8)|\nu l|^{1/2}$ (hence also $\le \frac12 c_k |\nu nl|^{1/2}$ for $n \ne 0$), (c)~$\mu \le \frac12$ and $c_0\nu \le \mu$, and (d)~$|l|/\nu \ge l_{\min}/\nu_0(L_z) \ge 2 > 1$.

\begin{proof}[Proof of Lemma~\ref{lem:spectral-margin}]
Since $L_\nu|_H$ is a relatively compact perturbation of $-\nu A_S|_H$, $s - L_\nu|_H$ is Fredholm of index~$0$ for every $s \in \mathbb{C}$ and $\sigma(L_\nu|_H)$ consists solely of isolated eigenvalues of finite multiplicity. Because $L_\nu$ commutes with $\mathcal{L}_\theta$ and $\partial_z$, it suffices to show $\ker(s - L_\nu)|_{\mathcal{E}_{n,l}} = \{0\}$ for every $(n,l)$ with $l \ne 0$ and every $s$ with $\operatorname{Re} s \ge -3\mu$ (which still satisfies $l\lambda_i \le 3\mu \le \frac34\min(c_1,c_6,c_7,c_8)|\nu l|^{1/2}$ by~\eqref{eq:nu0-mu-def}). Let $u_{(n,l)} \in D(L_\nu)\cap\mathcal{E}_{n,l}$ satisfy $(s - L_\nu)u_{(n,l)} = 0$ (which belongs to $C^\infty(\overline{\Omega}_L)$ by stationary Stokes elliptic bootstrapping on $\Omega_L$).
\begin{itemize}
\item If $n \ne 0$, then $(W, W_1, U)$ solves the homogeneous system~\eqref{eq:art-sys} with $F_1 = F_2 = 0$, $W(1) = \partial_r W(1) = 0$, and $W_1(1) = U(1)$ (by Lemma~\ref{lem:r0_bc} and Proposition~\ref{prop:wu_forcing}). If $W_1(1) = U(1) \ne 0$, normalizing by $W_1(1)$ produces a boundary-corrector solution satisfying~\eqref{eq:cwz-61}, contradicting $\partial_r W(1) = 0$. Hence $W_1(1) = U(1) = 0$, so~\eqref{eq:cwz-42-L2} gives $W_1 = U = 0$, and Proposition~\ref{prop:vel_recovery} yields $u_{(n,l)} = 0$.
\item If $n = 0$, then $(\Omega_1, W_2)$ solves the homogeneous meridional system of Proposition~\ref{prop:wu_forcing} with $W_2(1) = \partial_r W_2(1) = 0$. If $\Omega_1(1) \ne 0$, normalizing by $\Omega_1(1)$ contradicts~\eqref{eq:cwz-72}; hence $\Omega_1(1) = 0$, so~\eqref{eq:cwz-71} forces $\Omega_1 = 0$, and Proposition~\ref{prop:vel_recovery_axi} gives $\hat u_r = \hat u_z = 0$. Independently, the axisymmetric swirl $\hat u_\theta$ solves the homogeneous Dirichlet equation $-\nu\widehat{\Delta}_{(1)}\hat u_\theta + il(\lambda - r^2)\hat u_\theta = 0$ with $\hat u_\theta(0) = \hat u_\theta(1) = 0$, so~\eqref{eq:cwz-71} forces $\hat u_\theta = 0$ as well (closing the pure-swirl $W = 0$ subcase noted in~\cite[Section~8.2]{CWZ2023}).
\end{itemize}
Thus $\sigma(L_\nu|_H) \subset \{\operatorname{Re} s < -3\mu\}$, so $m_1(\nu) \le -3\mu < -2\mu$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:corrector-L2}]
Decompose $U^b = U_a + U_e$, $W_1^b = U_a + W_{1,e}$, $W^b = W_a + W_e$ as in~\cite[Section~6]{CWZ2023}, where $(U_a, W_a)$ solves the approximate elliptic system of Proposition~\ref{prop:cwz-nonaxi}(ii) (existing by Theorem~\ref{thm:fredholm_existence}(3)) and $(W_e, W_{1,e}, U_e)$ solves the artificial-BC system~\eqref{eq:art-sys} with forcing
\[
F_{1,e} = \nu(2\widehat{\Delta} - \widehat{\Delta}_1^* - \widehat{\Delta}_1) U_a, \qquad F_{2,e} = -\frac{4in^2 l W_a}{n^2 + r^2 l^2}.
\]
By Proposition~\ref{prop:cwz-nonaxi}(ii) at $\rho = 1$ (where $U_a(1) = 1$), $\|U_a\|_{L^2} \le C A^{-1/2}$. By~\cite[Lemma~6.1]{CWZ2023},
\[
\|F_{1,e}\|_{L^2} \le C \nu l^2 n^2 (n^2+l^2)^{-2} A^{-1/2}, \qquad \|F_{2,e}\|_{L^2} \le C n^2 |l| (n^2+l^2)^{-5/4} A^{-2}.
\]
Applying~\eqref{eq:cwz-42-L2} to $(W_{1,e}, U_e)$ gives
\begin{align*}
\|(W_{1,e}, U_e)\|_{L^2}
&\le C |\nu nl|^{-1/2}\Bigl(\nu l^2 n^2 (n^2+l^2)^{-2} A^{-1/2} + n^2 |l| (n^2+l^2)^{-5/4} A^{-2}\Bigr).
\end{align*}
For the first term, $\nu^{1/2} |n|^{3/2} |l|^{3/2} (n^2+l^2)^{-2} \le \nu^{1/2}(n^2+l^2)^{-1/2} \le 1$. For the second term, since $A \ge |l/\nu|^{1/3}$ we have $A^{3/2} \ge |l/\nu|^{1/2}$, while $n^2(n^2+l^2)^{-5/4} \le n^2 (n^2)^{-5/4} = |n|^{-1/2}$, whence
\[
|\nu nl|^{-1/2} n^2 |l| (n^2+l^2)^{-5/4} A^{-2}
\le |\nu nl|^{-1/2} \cdot |n|^{-1/2} |l| \cdot |l/\nu|^{-1/2} A^{-1/2} = |n|^{-1} A^{-1/2} \le A^{-1/2}.
\]
Combining the estimates for $U_a$ and $(W_{1,e}, U_e)$ yields~\eqref{eq:corrector-L2}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:WU-box}]
By density of $C^\infty(\overline{\Omega}_L)$ in $H^2(\Omega_L)$ and elliptic Stokes regularity for $(s - L_\nu)u = \mathbb{P}f$, we may assume $f, u \in C^\infty(\overline{\Omega}_L)$ when invoking Lemma~\ref{lem:r0_bc} and Proposition~\ref{prop:wu_forcing}. By Theorem~\ref{thm:fredholm_existence} (Fredholm existence for~\eqref{eq:art-sys} and the boundary-corrector system), the unique solutions $(W^{\mathrm{art}}, W_1^{\mathrm{art}}, U^{\mathrm{art}}) \in V_1^3$ of~\eqref{eq:art-sys} and $(W^b, W_1^b, U^b)$ of the homogeneous boundary-corrector system (with $W^b \in V_1$ and $W_1^b - \chi, U^b - \chi \in V_1$ for a smooth boundary lift $\chi$ with $\chi(0)=0, \chi(1)=1$) exist. Since the physical solution $(W, W_1, U)$ satisfies $W(1) = \partial_r W(1) = 0$ and $W_1(1) = U(1)$ by Lemma~\ref{lem:r0_bc}, the difference $(W, W_1, U) - U(1)(W^b, W_1^b, U^b)$ solves~\eqref{eq:art-sys} with homogeneous artificial boundary conditions at $r = 1$. By uniqueness (Proposition~\ref{prop:cwz-nonaxi}(i)),
\[
(W, W_1, U) = (W^{\mathrm{art}}, W_1^{\mathrm{art}}, U^{\mathrm{art}}) + \beta (W^b, W_1^b, U^b), \qquad \beta := U(1) = -\frac{\partial_r W^{\mathrm{art}}(1)}{\partial_r W^b(1)},
\]
where $\partial_r W^b(1) \ne 0$ by~\eqref{eq:cwz-61}. Combining~\eqref{eq:cwz-42-L2}, \eqref{eq:cwz-42-bdry}, \eqref{eq:cwz-61}, and Lemma~\ref{lem:corrector-L2}, we obtain
\begin{equation}\label{eq:WU-split}
\|(W_1, U)\|_{L^2} \le C\Bigl(|\nu nl|^{-1/2} + M(n, l, \lambda, \nu)\Bigr)\|(F_1, F_2)\|_{L^2},
\end{equation}
where
\[
M(n, l, \lambda, \nu) := A^{1/2}(|n|+|l|)^{5/4}|n|^{-1}|l|^{-1/4}\bigl(|\nu nl|^{1/2} + |\nu\lambda l^2|^{1/3}\bigr)^{-3/4}.
\]
Clearly $|\nu nl|^{-1/2} \le C(L_z)\nu^{-1/2}$. To bound $M$ uniformly in $\lambda$ (i.e., uniformly in $\tau \in \mathbb{R}$), note from~\eqref{eq:A-def} and $|l|/\nu > 1$ that
\[
A^{1/2} \lesssim |l\lambda/\nu|^{1/4} + |l/\nu|^{1/4} + |l|^{1/2} + |n|^{1/2}.
\]
We estimate each of the four resulting contributions to $M$ using~\eqref{eq:box-cond} (which implies $|n| \le 3\nu^{-1/2}$ and $|l| \le 2\nu^{-1/2}$):
\begin{enumerate}
\item \emph{Term $|l\lambda/\nu|^{1/4}$ (exact $|\lambda|^{1/4}$ cancellation):} When $\lambda = 0$ this contribution vanishes identically; for $\lambda \ne 0$, using $(|\nu\lambda l^2|^{1/3})^{3/4} = \nu^{1/4}|\lambda|^{1/4}|l|^{1/2}$,
\begin{align*}
\frac{|l\lambda/\nu|^{1/4}(|n|+|l|)^{5/4}}{\nu^{1/4}|\lambda|^{1/4}|l|^{1/2}|n||l|^{1/4}}
&= \nu^{-1/2}\frac{(|n|+|l|)^{5/4}}{|n||l|^{1/2}} \\
&\lesssim \nu^{-1/2}\bigl(|n|^{1/4}|l|^{-1/2} + |n|^{-1}|l|^{3/4}\bigr)
\le C(L_z)\nu^{-1/2}\bigl(|n|^{1/4} + |l|^{3/4}\bigr).
\end{align*}
\item \emph{Term $|l/\nu|^{1/4}$:} Using $(|\nu nl|^{1/2})^{3/4} = \nu^{3/8}|n|^{3/8}|l|^{3/8}$,
\begin{align*}
\frac{|l/\nu|^{1/4}(|n|+|l|)^{5/4}}{\nu^{3/8}|n|^{11/8}|l|^{5/8}}
&= \nu^{-5/8}\frac{(|n|+|l|)^{5/4}}{|n|^{11/8}|l|^{3/8}} \\
&\lesssim \nu^{-5/8}\bigl(|n|^{-1/8}|l|^{-3/8} + |n|^{-11/8}|l|^{7/8}\bigr)
\le C(L_z)\nu^{-5/8}\bigl(1 + |l|^{7/8}\bigr).
\end{align*}
\item \emph{Term $|l|^{1/2}$:} Using $|l|^{1/4} \lesssim \nu^{-1/8}$ from~\eqref{eq:box-cond},
\[
\frac{|l|^{1/2}(|n|+|l|)^{5/4}}{\nu^{3/8}|n|^{11/8}|l|^{5/8}}
\le C(L_z)\nu^{-3/8}\bigl(1 + |l|^{9/8}\bigr)
\le C(L_z)\nu^{-1/2}\bigl(1 + |l|^{7/8}\bigr).
\]
\item \emph{Term $|n|^{1/2}$:} Using $|n|^{1/8} \lesssim \nu^{-1/16}$ from~\eqref{eq:box-cond},
\[
\frac{|n|^{1/2}(|n|+|l|)^{5/4}}{\nu^{3/8}|n|^{11/8}|l|^{5/8}}
\le C(L_z)\nu^{-3/8}\bigl(|n|^{3/8} + |l|^{5/8}\bigr)
\le C(L_z)\nu^{-7/16}\bigl(|n|^{1/4} + |l|^{5/8}\bigr).
\]
\end{enumerate}
Summing the four estimates and substituting into~\eqref{eq:WU-split} gives~\eqref{eq:WU-box}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:axi-resolvent}]
By density of smooth forcing $f \in C^\infty(\overline{\Omega}_L)$ in $H^1(\Omega_L)$ (using boundedness of $(s - L_\nu|_H)^{-1} : H \to D(L_\nu)$ and elliptic regularity), we may assume $f, u \in C^\infty(\overline{\Omega}_L)$. By Proposition~\ref{prop:wu_forcing} (specifically~\eqref{eq:axi_inhom}), the axisymmetric swirl $\hat u_\theta$ solves
\[
-\nu\widehat{\Delta}_{(1)}\hat u_\theta + il(\lambda - r^2)\hat u_\theta = \hat f_\theta, \qquad \hat u_\theta(0) = \hat u_\theta(1) = 0,
\]
so Proposition~\ref{prop:cwz-axi}(i) gives $|\nu l|^{1/2}\|\hat u_\theta\|_{L^2} \le C\|\hat f_\theta\|_{L^2}$, which is~\eqref{eq:axi-utheta}.

Likewise, $W_2 := \hat u_r$ and $\Omega_1 := \widehat{\Delta}_{(1)} W_2$ solve
\[
-\nu\widehat{\Delta}_{(1)}\Omega_1 + il(\lambda - r^2)\Omega_1 = G_\theta := il(\widehat{\nabla\times f})_\theta, \qquad W_2(1) = \partial_r W_2(1) = 0, \qquad W_2(0) = \Omega_1(0) = 0.
\]
Decompose $(\Omega_1, W_2) = (\Omega_1^{\mathrm{art}}, W_2^{\mathrm{art}}) + \beta_0 (\Omega_1^b, W_2^b)$, where $(\Omega_1^{\mathrm{art}}, W_2^{\mathrm{art}})$ satisfies $\Omega_1^{\mathrm{art}}(1) = W_2^{\mathrm{art}}(1) = 0$, $(\Omega_1^b, W_2^b)$ is the boundary corrector of Proposition~\ref{prop:cwz-axi}(ii), and $\beta_0 = -\partial_r W_2^{\mathrm{art}}(1)/\partial_r W_2^b(1)$ enforces $\partial_r W_2(1) = 0$ (existence of both solutions holds by Proposition~\ref{prop:fredholm_axi}).

By Proposition~\ref{prop:cwz-axi}(i),
\begin{equation}\label{eq:axi-art}
\bigl(|\nu l|^{1/2} + |\nu\lambda l^2|^{1/3}\bigr)\|\Omega_1^{\mathrm{art}}\|_{L^2} + \nu^{1/6}|l|^{5/6}\int_0^1 r^2|\Omega_1^{\mathrm{art}}(r)|\,dr \le C\|G_\theta\|_{L^2}.
\end{equation}
Testing $\widehat{\Delta}_{(1)} W_2^{\mathrm{art}} = \Omega_1^{\mathrm{art}}$ against $J$ from Proposition~\ref{prop:cwz-axi}(iii) (which is real-valued and satisfies $0 \le J(r) \le r$, hence $|\langle \Omega_1^{\mathrm{art}}, J\rangle| \le \int_0^1 r^2|\Omega_1^{\mathrm{art}}(r)|\,dr$ as well as $\|J\|_{L^2((0,1),r\,dr)} \le 1/2$) gives $\partial_r W_2^{\mathrm{art}}(1) = \langle \Omega_1^{\mathrm{art}}, J\rangle$, so~\eqref{eq:axi-art} implies both
\begin{equation}\label{eq:axi-bdry-both}
|\partial_r W_2^{\mathrm{art}}(1)| \le C\min\Bigl(\nu^{-1/6}|l|^{-5/6},\; \bigl(|\nu l|^{1/2} + |\nu\lambda l^2|^{1/3}\bigr)^{-1}\Bigr)\|G_\theta\|_{L^2}.
\end{equation}
Next we bound $\widetilde{A}\|\Omega_1^b\|_{L^2}$ directly from the two exhaustive regimes of Remark~\ref{rem:cwz-typos}(b) applied to~\cite[Proposition~7.2]{CWZ2023}:
\begin{itemize}
\item \emph{Case~1 ($|\nu/l|^{1/3}\widetilde{A}_1 \ge c_8^{-1}$, where $\widetilde{A} \sim \widetilde{A}_1$):} Writing $\Omega_1^b = \Omega_{1,a} + \Omega_{1,e}$, \cite[Lemma~7.1]{CWZ2023} gives $\|\Omega_{1,a}\|_{L^2} \le C\widetilde{A}_1^{-1/2}$ and $\|il(1-r^2)\Omega_{1,a}\|_{L^2} \le C|l|\widetilde{A}_1^{-3/2}$, while Proposition~\ref{prop:cwz-axi}(i) gives $|\nu l|^{1/2}\|\Omega_{1,e}\|_{L^2} \le C|l|\widetilde{A}_1^{-3/2}$. Using $|\nu/l|^{1/3}\widetilde{A}_1 \ge c_8^{-1}$,
\[
\widetilde{A}\|\Omega_1^b\|_{L^2} \le C\bigl(\widetilde{A}_1^{1/2} + |l/\nu|^{1/2}\widetilde{A}_1^{-1/2}\bigr) \le C\bigl(\widetilde{A}_1^{1/2} + |l/\nu|^{1/3}\bigr).
\]
\item \emph{Case~2 ($|\nu/l|^{1/3}\widetilde{A}_1 < c_8^{-1}$, Airy regime where $\widetilde{A} \sim L := |2l/\nu|^{1/3}$):} Taking $l > 0$ without loss of generality by complex conjugation, set $d := \frac{\lambda - 1}{2} - \frac{i(1+l^2)\nu}{2l}$, and let $w(r)$ be the Airy approximate solution of~\cite[Section~7 and Lemma~9.9]{CWZ2023} (with threshold parameter $\delta_0 > 0$ of~\cite[Lemma~9.8]{CWZ2023}, relying on~\cite[Lemmas~8.1--8.3]{CLWZ2020} and~\cite{Romanov1973}) and $F := -\nu\widehat{\Delta}_{(1)}(r^2 w) + il(\lambda - r^2)r^2 w$ its residual. By Remark~\ref{rem:cwz-typos}(b), $|L d| \le 2^{-2/3} c_8^{-2}$ and $\operatorname{Im}(L d) \le 2^{-2/3} c_8^{1/2} \le \delta_0$, so the Airy construction of~\cite[Section~7]{CWZ2023} applies directly: writing $\Omega_1^b = r^2 w + \Omega_{1,e}$, \cite[Lemma~9.9]{CWZ2023} gives $\|r^2 w\|_{L^2} \le C L^{-1/2}$, and the $L^2$ estimate immediately preceding~\cite[eq.~(7.10)]{CWZ2023} (see Remark~\ref{rem:cwz-typos}(a)) gives $|\nu l|^{1/2}\|\Omega_{1,e}\|_{L^2} \le C\|F\|_{L^2} \le C\nu^{5/6}|l|^{1/6}$, so $\|\Omega_{1,e}\|_{L^2} \le C L^{-1} \le C L^{-1/2}$. Thus $\widetilde{A}\|\Omega_1^b\|_{L^2} \le C\widetilde{A}^{1/2}$.
\end{itemize}
In both cases, $\widetilde{A}\|\Omega_1^b\|_{L^2} \le C\bigl(|l\lambda/\nu|^{1/4} + |l/\nu|^{1/3} + 1 + |l|^{1/2}\bigr)$ (since $|l|/\nu > 1 \implies |l/\nu|^{1/4} \le |l/\nu|^{1/3}$). Pairing the single $\lambda$-dependent term $|l\lambda/\nu|^{1/4}$ (which vanishes identically if $\lambda = 0$) with the second bound in~\eqref{eq:axi-bdry-both} via $(|\nu\lambda l^2|^{1/3})^{3/4}(|\nu l|^{1/2})^{1/4} = \nu^{3/8}|\lambda|^{1/4}|l|^{5/8}$, and pairing the $\lambda$-independent terms $|l/\nu|^{1/3} + 1 + |l|^{1/2}$ with the first bound $\nu^{-1/6}|l|^{-5/6}$ in~\eqref{eq:axi-bdry-both}, we obtain by~\eqref{eq:cwz-72}:
\begin{align*}
|\beta_0|\|\Omega_1^b\|_{L^2}
&\le C\widetilde{A}\|\Omega_1^b\|_{L^2}|\partial_r W_2^{\mathrm{art}}(1)|\\
&\le C\Bigl(\frac{|l\lambda/\nu|^{1/4}}{\nu^{3/8}|\lambda|^{1/4}|l|^{5/8}} + \bigl(|l/\nu|^{1/3} + 1 + |l|^{1/2}\bigr)\nu^{-1/6}|l|^{-5/6}\Bigr)\|G_\theta\|_{L^2}\\
&\le C\bigl(\nu^{-5/8}|l|^{-3/8} + \nu^{-1/2}|l|^{-1/2} + \nu^{-1/6}|l|^{-1/3}\bigr)\|G_\theta\|_{L^2}
\le C(L_z)\nu^{-5/8}\|G_\theta\|_{L^2}.
\end{align*}
Adding~\eqref{eq:axi-art} yields $\|\Omega_1\|_{L^2} \le C(L_z)\nu^{-5/8}\|G_\theta\|_{L^2} = C(L_z)\nu^{-5/8}|l|\|(\widehat{\nabla\times f})_\theta\|_{L^2}$.

Finally, by Proposition~\ref{prop:vel_recovery_axi} (\eqref{eq:vel_recovery_axi}), $\|\hat u_r\|_{L^2} \le (1+l^2)^{-1}\|\Omega_1\|_{L^2}$ and $\|\hat u_z\|_{L^2} \le |l|^{-1}(1+l^2)^{-1/2}\|\Omega_1\|_{L^2}$, so
\[
|l|\bigl(\|\hat u_r\|_{L^2} + \|\hat u_z\|_{L^2}\bigr) \le 2|l|^{-1}\|\Omega_1\|_{L^2} \le C(L_z)\nu^{-5/8}\|(\widehat{\nabla\times f})_\theta\|_{L^2},
\]
and dividing by $|l| \ge l_{\min}$ gives~\eqref{eq:axi-uruz}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:semigroup}]
\emph{Part~(i).} Recall $L_\nu = -\nu A_S - B$ with $B u := \mathbb{P}(V\partial_z u - 2r u_r e_z)$. On Regime~1 ($\nu\kappa(n,l)^2 \ge 4$), the proof of Theorem~\ref{thm:resolvent-H2} already gives $\|\hat u\|_{L^2} \le \frac12\|\hat g\|_{L^2}$. On the finite box $\nu\kappa(n,l)^2 < 4$, define the one-step Stokes parametrix
\[
u^{(0)} := (s + 1 + \mu + \nu A_S)^{-1} g, \qquad u^{(1)} := u - u^{(0)}.
\]
Since $\operatorname{Re}(s + 1 + \mu) \ge 1$ and $A_S > 0$ is self-adjoint on $H$ commuting with $\mathcal{L}_\theta$ and $\partial_z$, spectral calculus (noting $|\nu\lambda_k/(s+1+\mu+\nu\lambda_k)| \le 1$ and $(\nu\lambda_k)^{1/2}/|s+1+\mu+\nu\lambda_k| \le \frac12$ for every eigenvalue $\lambda_k > 0$ of $A_S$) and Cattabriga--Solonnikov Stokes regularity give on each mode $(n,l)$:
\begin{equation}\label{eq:u0-param}
\|\hat u^{(0)}\|_{L^2} \le \|\hat g\|_{L^2}, \qquad \|\hat u^{(0)}\|_{H^1} \le C\nu^{-1/2}\|\hat g\|_{L^2}, \qquad \|\hat u^{(0)}\|_{H^2} \le C\nu^{-1}\|\hat g\|_{L^2}.
\end{equation}
Moreover, $u^{(1)}$ satisfies $(s - L_\nu) u^{(1)} = g^{(1)} := (1 + \mu) u^{(0)} - B u^{(0)}$. Because $B$ differentiates only in $z$ (never in $r$) and $\mathbb{P}$ is bounded on $H^k(\Omega_L)$, we have
\[
\|\widehat{g^{(1)}}\|_{H^1} \le C\nu^{-1/2}(1+|l|)\|\hat g\|_{L^2}, \qquad \|\widehat{g^{(1)}}\|_{H^2} \le C\nu^{-1}(1+|l|)\|\hat g\|_{L^2}.
\]
For $n = 0$, Proposition~\ref{prop:axi-resolvent} applied to $u^{(1)}$ using $\|\widehat{g^{(1)}}\|_{H^1} \le C(L_z)\nu^{-1}\|\hat g\|_{L^2}$ (since $|l| \le 2\nu^{-1/2}$) gives $\|\hat u^{(1)}_r\|_{L^2} + \|\hat u^{(1)}_z\|_{L^2} \le C(L_z)\nu^{-13/8}\|\hat g\|_{L^2}$, while~\eqref{eq:axi-utheta} extends by density directly to $g \in H$ (since the axisymmetric swirl equation is scalar and uses only $\|\hat g_\theta\|_{L^2}$; see Proposition~\ref{prop:fredholm_axi} and the density transfer in Appendix~\ref{app:resolvent}) and gives $\|\hat u_\theta\|_{L^2} \le C(L_z)\nu^{-1/2}\|\hat g\|_{L^2}$.

For $n \ne 0$ on the finite box $\nu\kappa(n,l)^2 < 4$, substituting $\|\widehat{g^{(1)}}\|_{H^2} \le C(L_z)\nu^{-1}|l|\|\hat g\|_{L^2}$ into~\eqref{eq:box-ur}--\eqref{eq:box-utheta} yields
\begin{align*}
\|\hat u_r^{(1)}\|_{L^2} + \|\hat u_z^{(1)}\|_{L^2} &\le C(L_z)\nu^{-13/8}\bigl(|n|^{1/4} + |l|^{7/8}\bigr)\|\hat g\|_{L^2} \le C(L_z)\nu^{-33/16}\|\hat g\|_{L^2},\\
\|\hat u_\theta^{(1)}\|_{L^2} &\le C(L_z)\nu^{-13/8}|l|\bigl(1 + |l|^{7/8}\bigr)\|\hat g\|_{L^2}.
\end{align*}
Adding~\eqref{eq:u0-param} gives the first inequality in~\eqref{eq:L2-resolvent}. For $\|\hat u\|_{L^2}$: in Regime~3 ($\nu\kappa^2 < 2\mu$, so $|l| \le C(L_z)\nu^{-1/4}$), $\|\hat u_\theta^{(1)}\|_{L^2} \le C(L_z)\nu^{-13/8 - 15/32}\|\hat g\|_{L^2} = C(L_z)\nu^{-67/32}\|\hat g\|_{L^2} \le C(L_z)\nu^{-37/16}\|\hat g\|_{L^2}$; in Regime~2 ($2\mu \le \nu\kappa^2 < 4$), the exact same energy absorption in~\eqref{eq:mode-energy} as in Theorem~\ref{thm:resolvent-H2} gives
\[
\frac14\nu\kappa(n,l)^2\|\hat u\|_{L^2}^2 \le 2\|\hat u_r\|_{L^2}\|\hat u_z\|_{L^2} + \frac{1}{\nu\kappa(n,l)^2}\|\hat g\|_{L^2}^2 \le C(L_z)\nu^{-33/8}\|\hat g\|_{L^2}^2,
\]
and dividing by $\nu\kappa^2 \ge 2\mu = 2c_* L_z^{-1/2}\nu^{1/2}$ yields $\|\hat u\|_{L^2} \le C(L_z)\nu^{-37/16}\|\hat g\|_{L^2}$, proving~\eqref{eq:L2-resolvent}.

\emph{Part~(ii).} Note that $-L_\nu|_H$ is not uniformly accretive at high Reynolds number ($\nu \ll 1$) due to the lift-up term $-2r u_r e_z$, so we deduce~\eqref{eq:semigroup-decay} directly by Plancherel without assuming accretivity. Let $u(t) = e^{t L_\nu} u_{\mathrm{in}}$ for $u_{\mathrm{in}} \in H$. Testing $\partial_t u = L_\nu u$ with $u$ and taking real parts gives $\frac12\frac{d}{dt}\|u\|_{L^2}^2 + \nu\|\nabla u\|_{L^2}^2 = 2\operatorname{Re}\langle r u_r, u_z\rangle \le \|u\|_{L^2}^2$, hence $\|u(t)\|_{L^2} \le e^t\|u_{\mathrm{in}}\|_{L^2}$ for all $t \ge 0$. Choose $\chi \in C^\infty(\mathbb{R})$ with $\chi(t) = 0$ for $t \le 0$, $\chi(t) = 1$ for $t \ge 1$, and $0 \le \chi'(t) \le 2$, and set $w(t) := \chi(t) e^{\mu t} u(t)$ (extended by $0$ for $t \le 0$). Because $L_\nu$ generates an analytic semigroup on $H$ (being a relatively compact perturbation of $-\nu A_S$) and Lemma~\ref{lem:spectral-margin} gives $m_1(\nu) < -2\mu < -\mu$, we have $w \in L^2(\mathbb{R}; H)$ a priori and
\[
\partial_t w - (L_\nu + \mu) w = G(t) := \chi'(t) e^{\mu t} u(t) \qquad \text{on } \mathbb{R},
\]
with $\|G\|_{L^2(\mathbb{R}; H)} \le 2 e^{1+\mu}\|u_{\mathrm{in}}\|_{L^2} \le C\|u_{\mathrm{in}}\|_{L^2}$. Taking the Fourier transform in $t$, applying~\eqref{eq:L2-resolvent} at each $\tau \in \mathbb{R}$, and invoking Plancherel's theorem yields
\[
\|w\|_{L^2(\mathbb{R}; L^2)} \le C(L_z)\nu^{-37/16}\|u_{\mathrm{in}}\|_{L^2}, \qquad \|w_r\|_{L^2(\mathbb{R}; L^2)} + \|w_z\|_{L^2(\mathbb{R}; L^2)} \le C(L_z)\nu^{-33/16}\|u_{\mathrm{in}}\|_{L^2}.
\]
Adding the $[0,1]$ contribution (which is bounded by $C\|u_{\mathrm{in}}\|_{L^2}$) gives the same bounds for $v(t) := e^{\mu t} u(t)$ on $[0,\infty)$. Finally, testing $\partial_t v - \mu v - L_\nu v = 0$ against $v$, taking real parts, and integrating over $[0, t]$ yields
\begin{align*}
\frac12\|v(t)\|_{L^2}^2 + \nu\int_0^t \|\nabla v(s)\|_{L^2}^2\,ds
&= \frac12\|u_{\mathrm{in}}\|_{L^2}^2 + \mu\int_0^t \|v(s)\|_{L^2}^2\,ds + 2\int_0^t \operatorname{Re}\langle r v_r(s), v_z(s)\rangle\,ds\\
&\le C(L_z)\Bigl(1 + \nu^{1/2}\cdot\nu^{-37/8} + \nu^{-33/8}\Bigr)\|u_{\mathrm{in}}\|_{L^2}^2 \le C(L_z)\nu^{-33/8}\|u_{\mathrm{in}}\|_{L^2}^2.
\end{align*}
Taking square roots yields~\eqref{eq:semigroup-decay}.
\end{proof}

\section{Energy Hierarchy, Zero-Mode Estimates, and Nonlinear Product Bounds}
\label{app:nonlinear}

This appendix supplies the proofs of Propositions~\ref{prop:plancherel-L2} and~\ref{prop:level12}, Lemma~\ref{lem:dtv-L2}, Proposition~\ref{prop:dz-dt-energy}, Theorem~\ref{thm:spacetime-main}, Lemmas~\ref{lem:wh} and~\ref{lem:wz}, and Proposition~\ref{prop:nonlinear-H3}.

\begin{proof}[Proof of Proposition~\ref{prop:plancherel-L2}]
Define the truncated forcing $f_{\ne}^{(T)}(t) := \mathbf{1}_{[0,T]}(t) f_{\ne}(t)$ for $t \ge 0$, and let $u_{\ne}^{(T)}$ be the global-in-time solution on $[0, \infty)$ of the linear inhomogeneous problem
\[
\partial_t u_{\ne}^{(T)} - L_\nu u_{\ne}^{(T)} = \mathbb{P} f_{\ne}^{(T)}, \qquad u_{\ne}^{(T)}(0) = u_{\ne}(0).
\]
By uniqueness for the linear parabolic system on $[0, T]$, we have $u_{\ne}^{(T)}(t) = u_{\ne}(t)$ for all $t \in [0, T]$. For $t > T$, $u_{\ne}^{(T)}(t) = e^{(t-T)L_\nu} u_{\ne}(T)$. Since $L_\nu = -\nu A_S - B$ is a relatively compact perturbation of the self-adjoint negative operator $-\nu A_S$, $e^{t L_\nu}$ is an analytic semigroup on $H$; its growth bound therefore coincides with the spectral bound $m_1(\nu) < -2\mu$ established in Lemma~\ref{lem:spectral-margin} (cf.~\cite[Section~8.2]{CWZ2023}). Hence there exists a qualitative constant $C_\nu < \infty$ (never entering the final estimate) such that $\|u_{\ne}^{(T)}(t)\|_{L^2} \le C_\nu e^{-2\mu t}$ for all $t \ge T$.

Next, define the exponentially damped Stokes heat flow
\[
u_{\mathrm{st}}(t) := e^{-t} e^{-\nu t A_S} u_{\ne}(0) \qquad (t \ge 0).
\]
Because $u_{\ne}(0) \in H^3(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$ and $\partial_z$ commutes with $A_S$ on the cylinder $\Omega_L = D \times \mathbb{T}_{L_z}$, both $u_{\ne}(0)$ and $\partial_z u_{\ne}(0)$ lie in $D(A_S) = H^2(\Omega_L) \cap H^1_{0,\sigma}(\Omega_L)$ with \emph{no} additional compatibility condition. Since $e^{-\nu t A_S}$ is a contraction on $H$ commuting with $A_S$ and $\partial_z$, Cattabriga--Solonnikov Stokes regularity gives, for all $t \ge 0$,
\begin{align*}
\|u_{\mathrm{st}}(t)\|_{H^2(\Omega_L)} &\le C\|A_S u_{\mathrm{st}}(t)\|_{L^2} \le C e^{-t}\|A_S u_{\ne}(0)\|_{L^2} \le C e^{-t}\|u_{\ne}(0)\|_{H^2(\Omega_L)},\\
\|\partial_z u_{\mathrm{st}}(t)\|_{H^2(\Omega_L)} &\le C\|A_S \partial_z u_{\mathrm{st}}(t)\|_{L^2} \le C e^{-t}\|A_S \partial_z u_{\ne}(0)\|_{L^2} \le C e^{-t}\|u_{\ne}(0)\|_{H^3(\Omega_L)}.
\end{align*}
Since $\mu \le 1/2$ for $\nu \le \nu_0(L_z)$, multiplying by $e^{\mu t}$ and recalling $B u_{\mathrm{st}} = \mathbb{P}(V\partial_z u_{\mathrm{st}} - 2r u_{\mathrm{st},r} e_z)$ (where $V = 1-r^2$ and $x_h = (x_1,x_2,0)$ are smooth on $\overline{\Omega_L}$ and $\mathbb{P}$ is bounded on $H^2(\Omega_L)$), we obtain with a constant completely independent of $\nu$:
\begin{equation}\label{eq:ust-H2}
\|e^{\mu t} u_{\mathrm{st}}\|_{L^2(0,\infty; H^2)} + \|e^{\mu t} B u_{\mathrm{st}}\|_{L^2(0,\infty; H^2)} \le C(L_z)\|u_{\ne}(0)\|_{H^3(\Omega_L)}.
\end{equation}

Now set $\tilde u(t) := u_{\ne}^{(T)}(t) - u_{\mathrm{st}}(t)$ for $t \ge 0$, and extend $w(t) := \mathbf{1}_{t > 0} e^{\mu t} \tilde u(t)$ to all of $\mathbb{R}$. Because $\tilde u(0) = 0$ identically and $(\partial_t - L_\nu) u_{\mathrm{st}} = (-u_{\mathrm{st}} - \nu A_S u_{\mathrm{st}}) - (-\nu A_S u_{\mathrm{st}} - B u_{\mathrm{st}}) = -u_{\mathrm{st}} + B u_{\mathrm{st}}$, the function $w \in L^2(\mathbb{R}; H)$ solves
\[
\partial_t w - (L_\nu + \mu) w = \mathbb{P}\mathcal{G}(t) \qquad \text{on } \mathbb{R},
\]
where $\mathcal{G}(t) := \mathbf{1}_{t > 0} e^{\mu t}\bigl(f_{\ne}^{(T)}(t) + u_{\mathrm{st}}(t) - B u_{\mathrm{st}}(t)\bigr)$ satisfies, by~\eqref{eq:ust-H2},
\[
\|\mathcal{G}\|_{L^2(\mathbb{R}; H^2(\Omega_L))} \le \|h\|_{L^2_T H^2} + C(L_z)\|u_{\ne}(0)\|_{H^3} \le C(L_z) X(T).
\]
Taking the Fourier transform in $t \in \mathbb{R}$ gives $(-\mu + i\tau - L_\nu)\widehat w(\tau) = \mathbb{P}\widehat{\mathcal{G}}(\tau)$ for a.e.\ $\tau \in \mathbb{R}$. Applying Theorem~\ref{thm:resolvent-H2} pointwise in $\tau$ and integrating over $\tau \in \mathbb{R}$ via Plancherel's theorem yields
\begin{align*}
\|w_r\|_{L^2(\mathbb{R}; L^2)} &\le C(L_z)\nu^{-5/8} X(T), &
\|w\|_{L^2(\mathbb{R}; L^2)} &\le C(L_z)\nu^{-27/32} X(T),\\
\|\partial_z w_r\|_{L^2(\mathbb{R}; L^2)} + \|\partial_z w_z\|_{L^2(\mathbb{R}; L^2)} &\le C(L_z)\nu^{-17/16} X(T).
\end{align*}
For the bilinear integral, observe from the proof of Theorem~\ref{thm:resolvent-H2} (namely~\eqref{eq:box-ur}--\eqref{eq:box-uz} on the finite box, Regime~1, and Proposition~\ref{prop:axi-resolvent} for $n=0$) that for each mode $(n,l)$ with $l \ne 0$, there exist $\tau$-independent multipliers $M_r(n,l), M_z(n,l) > 0$ satisfying $M_r(n,l) M_z(n,l) \le C(L_z)\nu^{-5/4}$ such that
\[
\|\widetilde w_r(\tau,n,l)\|_{L^2} \le M_r(n,l)\|\widetilde{\mathcal{G}}(\tau,n,l)\|_{H^2}, \qquad
\|\widetilde w_z(\tau,n,l)\|_{L^2} \le M_z(n,l)\|\widetilde{\mathcal{G}}(\tau,n,l)\|_{H^2}
\]
for a.e.\ $\tau \in \mathbb{R}$, where $\widetilde w(\tau, n, l)$ and $\widetilde{\mathcal{G}}(\tau, n, l)$ denote the $(\theta, z, t)$-Fourier transforms of $w$ and $\mathcal{G}$ (with $\|\widetilde{\mathcal{G}}(\tau, n, l)\|_{H^2} := (2\pi L_z)^{-1/2}\|(\mathcal{F}_t \mathcal{G}_{(n,l)})(\tau)\|_{H^2(\Omega_L)}$). By Cauchy--Schwarz and Plancherel in $t$,
\begin{align*}
\int_{\mathbb{R}} \|\hat w_r(t,n,l)\|_{L^2}\|\hat w_z(t,n,l)\|_{L^2}\,dt
&\le \|\hat w_r(\cdot,n,l)\|_{L^2_t L^2}\|\hat w_z(\cdot,n,l)\|_{L^2_t L^2}\\
&\le (2\pi L_z)^{-1} M_r(n,l) M_z(n,l)\|\mathcal{G}_{(n,l)}\|_{L^2(\mathbb{R}; H^2(\Omega_L))}^2.
\end{align*}
Summing over $(n,l)$ using~\eqref{eq:Hk_orthog} yields
\[
\int_{\mathbb{R}}\sum_{n,l}\|\hat w_r\|\|\hat w_z\|\,dt \le C(L_z)\nu^{-5/4}\|\mathcal{G}\|_{L^2(\mathbb{R}; H^2)}^2 \le C(L_z)\nu^{-5/4} X(T)^2.
\]

Finally, on $[0, T]$ we have $v = w + e^{\mu t} u_{\mathrm{st}}$, and~\eqref{eq:ust-H2} gives $\|e^{\mu t} u_{\mathrm{st}}\|_{L^2_T H^1} \le C(L_z)\|u_{\ne}(0)\|_{H^3} \le C(L_z) X(T)$. Bounds~\eqref{eq:st-vr}, \eqref{eq:st-v}, and~\eqref{eq:st-dz} follow immediately by the triangle inequality, while for~\eqref{eq:st-vrvz} the cross terms satisfy
\begin{align*}
\int_0^T \bigl(\|w_r\|_{L^2}\|e^{\mu t} u_{\mathrm{st},z}\|_{L^2} + \|e^{\mu t} u_{\mathrm{st},r}\|_{L^2}\|w_z\|_{L^2} + \|e^{\mu t} u_{\mathrm{st}}\|_{L^2}^2\bigr)\,dt
&\le C(L_z)\nu^{-27/32} X(T)^2\\
&\le C(L_z)\nu^{-5/4} X(T)^2.
\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:level12}]
\emph{Level~1 ($L^2$ energy).} Testing~\eqref{eq:v-sys} with $v$ and integrating over $[0, t]$ ($t \in [0, T]$) gives
\[
\frac12\|v(t)\|_{L^2}^2 + \nu\int_0^t \|\nabla v\|_{L^2}^2\,ds
= \frac12\|u_{\ne}(0)\|_{L^2}^2 + \mu\int_0^t \|v\|_{L^2}^2\,ds + 2\int_0^t \langle r v_r, v_z\rangle\,ds + \int_0^t \langle h, v\rangle\,ds.
\]
Using Parseval in $(\theta, z)$ on $\langle r v_r, v_z\rangle$ and substituting Proposition~\ref{prop:plancherel-L2}, we obtain
\begin{align*}
\mu\|v\|_{L^2_T L^2}^2 &\le C(L_z)\nu^{1/2}\cdot\nu^{-27/16} X(T)^2 = C(L_z)\nu^{-19/16} X(T)^2,\\
\int_0^T |\langle r v_r, v_z\rangle|\,ds &\le 2\pi L_z \int_0^T \sum_{n,l}\|\hat v_r\|\|\hat v_z\|\,ds \le C(L_z)\nu^{-5/4} X(T)^2,\\
\|h\|_{L^2_T L^2}\|v\|_{L^2_T L^2} &\le C(L_z)\nu^{-27/32} X(T)^2.
\end{align*}
Since $\nu^{-5/4}$ dominates $\nu^{-19/16}$ and $\nu^{-27/32}$, taking square roots yields~\eqref{eq:L1-energy}. In particular,
\begin{equation}\label{eq:gradv-L2}
\|\nabla v\|_{L^2_T L^2} \le C(L_z)\nu^{-9/8} X(T).
\end{equation}

\emph{Level~2 (Stokes $H^1/H^2$ energy).} Write $A_S v = -\Delta v + \nabla q$ with $\int_{\Omega_L} q = 0$, and test~\eqref{eq:v-sys} with $A_S v$. Since $\nabla\cdot v = 0$, $v|_{r=1} = 0$, and $\langle\nabla q_{\mathrm{tot}}, A_S v\rangle = 0$, we have $\langle \partial_t v, A_S v\rangle = \frac12\frac{d}{dt}\|\nabla v\|_{L^2}^2$, $\langle -\nu\Delta v, A_S v\rangle = \nu\|A_S v\|_{L^2}^2$, and $\langle \mu v, A_S v\rangle = \mu\|\nabla v\|_{L^2}^2$. For the shear advection term $\langle -V\partial_z v, A_S v\rangle = \langle V\partial_z v, \Delta v\rangle - \langle V\partial_z v, \nabla q\rangle$, both $V|_{r=1} = 0$ and $\partial_z v|_{r=1} = 0$ vanish on $\partial\Omega_L$, so integrating by parts yields zero boundary terms:
\begin{align*}
\langle V\partial_z v, \Delta v\rangle &= -\langle \nabla(V\partial_z v), \nabla v\rangle = -\langle (\nabla V)\otimes\partial_z v, \nabla v\rangle - \underbrace{\frac12\int_{\Omega_L} V\partial_z|\nabla v|^2\,dx}_{=0} = 2\langle r e_r \otimes \partial_z v, \nabla v\rangle,\\
-\langle V\partial_z v, \nabla q\rangle &= \langle \nabla\cdot(V\partial_z v), q\rangle = \langle (\nabla V)\cdot\partial_z v, q\rangle = -2\langle r\partial_z v_r, q\rangle.
\end{align*}
Thus
\begin{equation}\label{eq:L2-id}
\frac12\frac{d}{dt}\|\nabla v\|_{L^2}^2 + \nu\|A_S v\|_{L^2}^2
= \mu\|\nabla v\|_{L^2}^2 + 2\langle r e_r\otimes\partial_z v, \nabla v\rangle - 2\langle r\partial_z v_r, q\rangle + 2\langle r v_r e_z, A_S v\rangle + \langle h, A_S v\rangle.
\end{equation}
By Lemma~\ref{lem:stokes-pressure} and Young's inequality with conjugate exponents $(4, 4/3)$,
\[
|2\langle r\partial_z v_r, q\rangle| \le C(L_z)\|\partial_z v_r\|_{L^2}\|\nabla v\|_{L^2}^{1/2}\|A_S v\|_{L^2}^{1/2} \le \frac{\nu}{8}\|A_S v\|_{L^2}^2 + C(L_z)\nu^{-1/3}\|\partial_z v_r\|_{L^2}^{4/3}\|\nabla v\|_{L^2}^{2/3}.
\]
Applying Cauchy--Schwarz to the last two terms of~\eqref{eq:L2-id}, absorbing $\frac{\nu}{2}\|A_S v\|_{L^2}^2$ on the left, integrating over $[0, t]$, and using H\"older's inequality in time with exponents $(3/2, 3)$ on the $\nu^{-1/3}$ term together with~\eqref{eq:st-vr}, \eqref{eq:st-dz}, and~\eqref{eq:gradv-L2}, we obtain
\begin{align*}
\|\nabla v\|_{L^\infty_T L^2}^2 + \nu\|A_S v\|_{L^2_T L^2}^2
&\le C(L_z)\Bigl(\|u_{\ne}(0)\|_{H^1}^2 + (1+\mu)\|\nabla v\|_{L^2_T L^2}^2 \\
&\qquad + \nu^{-1/3}\|\partial_z v_r\|_{L^2_T L^2}^{4/3}\|\nabla v\|_{L^2_T L^2}^{2/3} + \nu^{-1}\|v_r\|_{L^2_T L^2}^2 + \nu^{-1}\|h\|_{L^2_T L^2}^2\Bigr)\\
&\le C(L_z)\Bigl(1 + \nu^{-9/4} + \nu^{-1/3}(\nu^{-17/16})^{4/3}(\nu^{-9/8})^{2/3} \\
&\qquad + \nu^{-1-5/4} + \nu^{-1}\Bigr) X(T)^2\\
&\le C(L_z)\nu^{-5/2} X(T)^2,
\end{align*}
where we computed $-\frac13 - \frac{17}{12} - \frac{3}{4} = -\frac{4+17+9}{12} = -\frac{5}{2}$. Taking square roots and using Cattabriga--Solonnikov regularity $\|v\|_{H^2} \le C(L_z)\|A_S v\|_{L^2}$ and Poincar\'e's inequality yields~\eqref{eq:L2-energy}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:dtv-L2}]
Applying $\mathbb{P}$ to~\eqref{eq:v-sys} gives $\partial_t v = -\nu A_S v + \mu v + \mathbb{P} F$, where $F := -V\partial_z v + 2r v_r e_z + h$.
First, since $\|\mathbb{P} F\|_{L^2} \le \|F\|_{L^2}$, \eqref{eq:L2-energy} (giving $\nu\|A_S v\|_{L^2_T L^2} \le C(L_z)\nu^{-3/4} X(T)$), \eqref{eq:st-vr}, \eqref{eq:st-v}, and~\eqref{eq:gradv-L2} immediately give
\[
\|\partial_t v\|_{L^2_T L^2} \le \nu\|A_S v\|_{L^2_T L^2} + \mu\|v\|_{L^2_T L^2} + \|\partial_z v\|_{L^2_T L^2} + 2\|v_r\|_{L^2_T L^2} + \|h\|_{L^2_T L^2} \le C(L_z)\nu^{-9/8} X(T),
\]
proving~\eqref{eq:dtv-full}.

To obtain the sharper bound~\eqref{eq:dtvrz} for $\partial_t v_r$ and $\partial_t v_z$ (avoiding $\|\partial_z v_\theta\|_{L^2_T L^2}$), write $\mathbb{P} F = F - \nabla q_{\mathrm{adv}}$, where $q_{\mathrm{adv}} \in H^1(\Omega_L)$ with $P_0 q_{\mathrm{adv}} = 0$ solves the Neumann problem
\[
\Delta q_{\mathrm{adv}} = \nabla\cdot F \quad \text{in } \Omega_L, \qquad \partial_r q_{\mathrm{adv}}|_{r=1} = F\cdot e_r|_{r=1}.
\]
We verify both the interior divergence and the boundary condition explicitly:
\begin{itemize}
\item Since $\nabla V = -2r e_r$ and $\nabla\cdot v = 0$, we have $\nabla\cdot(-V\partial_z v) = 2r\partial_z v_r$ and $\nabla\cdot(2r v_r e_z) = 2r\partial_z v_r$, so
\[
\nabla\cdot F = 4r\partial_z v_r + \nabla\cdot h,
\]
so the linear advective contribution to the pressure source is \emph{completely independent of $v_\theta$ and $\partial_z v_\theta$}.
\item On $r = 1$, we have $(-V\partial_z v)\cdot e_r|_{r=1} = 0$ (as $V(1) = 0$ and $v|_{r=1} = 0$), $(2r v_r e_z)\cdot e_r \equiv 0$, and $h\cdot e_r|_{r=1} = -e^{\mu t} P_{\ne}((u\cdot\nabla u)_r)|_{r=1} = 0$ (as $u|_{r=1} = 0$). Hence $\partial_r q_{\mathrm{adv}}|_{r=1} = 0$ identically.
\end{itemize}
Testing $\Delta q_{\mathrm{adv}} = 4r\partial_z v_r + \nabla\cdot h$ against $q_{\mathrm{adv}}$ and integrating by parts (using $\partial_r q_{\mathrm{adv}}|_{r=1} = 0$ and $h\cdot e_r|_{r=1} = 0$ so that all boundary integrals vanish identically) yields
\[
\|\nabla q_{\mathrm{adv}}\|_{L^2}^2 = -\langle 4r\partial_z v_r, q_{\mathrm{adv}}\rangle + \langle h, \nabla q_{\mathrm{adv}}\rangle.
\]
Since $P_0 q_{\mathrm{adv}} = 0$, Poincar\'e's inequality gives $\|q_{\mathrm{adv}}\|_{L^2} \le C(L_z)\|\nabla q_{\mathrm{adv}}\|_{L^2}$, whence
\[
\|\nabla q_{\mathrm{adv}}\|_{L^2} \le C(L_z)\|\partial_z v_r\|_{L^2} + \|h\|_{L^2}.
\]
Reading off the $r$- and $z$-components of $\partial_t v = -\nu A_S v + \mu v - V\partial_z v + 2r v_r e_z + h - \nabla q_{\mathrm{adv}}$ and using $\nu\|A_S v\|_{L^2_T L^2} \le C(L_z)\nu^{-3/4} X(T)$ and~\eqref{eq:st-vr}--\eqref{eq:st-dz}, we obtain
\begin{align*}
\|\partial_t v_r\|_{L^2_T L^2} + \|\partial_t v_z\|_{L^2_T L^2}
&\le 2\nu\|A_S v\|_{L^2_T L^2} + 2\mu\|v\|_{L^2_T L^2} + \|\partial_z v_r\|_{L^2_T L^2} + \|\partial_z v_z\|_{L^2_T L^2}\\
&\quad + 2\|v_r\|_{L^2_T L^2} + 2\|h\|_{L^2_T L^2} + 2\|\nabla q_{\mathrm{adv}}\|_{L^2_T L^2}\\
&\le C(L_z)\nu^{-17/16} X(T). \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dz-dt-energy}]
\emph{Estimate for $\partial_z v$.} Applying $\partial_z$ to~\eqref{eq:v-sys} (which preserves $\nabla\cdot(\partial_z v) = 0$ and $\partial_z v|_{r=1} = 0$) and testing with $\partial_z v$ gives
\begin{align*}
\frac12\|\partial_z v(t)\|_{L^2}^2 + \nu\int_0^t \|\nabla\partial_z v\|_{L^2}^2\,ds
&= \frac12\|\partial_z u_{\ne}(0)\|_{L^2}^2 + \mu\int_0^t \|\partial_z v\|_{L^2}^2\,ds \\
&\quad + 2\int_0^t \langle r\partial_z v_r, \partial_z v_z\rangle\,ds + \int_0^t \langle \partial_z h, \partial_z v\rangle\,ds.
\end{align*}
By~\eqref{eq:gradv-L2}, \eqref{eq:st-dz}, and Cauchy--Schwarz, the three right-hand integrals satisfy
\begin{align*}
\mu\|\partial_z v\|_{L^2_T L^2}^2 &\le C(L_z)\nu^{-7/4} X^2, &
2\|\partial_z v_r\|_{L^2_T L^2}\|\partial_z v_z\|_{L^2_T L^2} &\le C(L_z)\nu^{-17/8} X^2, \\
\|\partial_z h\|_{L^2_T L^2}\|\partial_z v\|_{L^2_T L^2} &\le C(L_z)\nu^{-9/8} X^2,
\end{align*}
and taking square roots yields
\[
\|\partial_z v\|_{L^\infty_T L^2} + \nu^{1/2}\|\nabla\partial_z v\|_{L^2_T L^2} \le C(L_z)\nu^{-17/16} X(T).
\]

\emph{Estimate for $\partial_t v$.} For any $t > 0$, the solution $u$ is smooth up to $\partial\Omega_L$, so differentiating~\eqref{eq:v-sys} in $t$ preserves $\nabla\cdot(\partial_t v) = 0$ and $\partial_t v|_{r=1} = 0$ on $(0, T]$ (note that $\partial_t v(0)|_{r=1}$ need not vanish in general without extra compatibility). Testing with $\partial_t v$, integrating over $[\delta, t]$ for any $\delta \in (0, t)$, and letting $\delta \downarrow 0$ via $\partial_t v \in C([0, T]; L^2_\sigma(\Omega_L))$ gives
\begin{align*}
\frac12\|\partial_t v(t)\|_{L^2}^2 + \nu\int_0^t \|\nabla\partial_t v\|_{L^2}^2\,ds
&= \frac12\|\partial_t v(0)\|_{L^2}^2 + \mu\int_0^t \|\partial_t v\|_{L^2}^2\,ds \\
&\quad + 2\int_0^t \langle r\partial_t v_r, \partial_t v_z\rangle\,ds + \int_0^t \langle \partial_t h, \partial_t v\rangle\,ds.
\end{align*}
At $t = 0$, $\partial_t v(0) = -\nu A_S u_{\ne}(0) + \mu u_{\ne}(0) + \mathbb{P}(-V\partial_z u_{\ne}(0) + 2r u_{\ne,r}(0) e_z - P_{\ne}(u(0)\cdot\nabla u(0)))$, so $\|u(0)\|_{H^3} \le 1$ gives
\[
\|\partial_t v(0)\|_{L^2} \le C(L_z)\bigl(\|u(0)\|_{H^2} + \|u(0)\|_{H^2}^2\bigr) \le C(L_z)\|u(0)\|_{H^3} \le C(L_z) X(T).
\]
By Lemma~\ref{lem:dtv-L2} and the weight $\nu\|\partial_t h\|_{L^2_T L^2} \le X(T)$ in~\eqref{eq:X-def}, the three integral terms satisfy
\begin{align*}
\mu\|\partial_t v\|_{L^2_T L^2}^2 &\le C(L_z)\nu^{1/2}\cdot\nu^{-9/4} X(T)^2 = C(L_z)\nu^{-7/4} X(T)^2,\\
2\|\partial_t v_r\|_{L^2_T L^2}\|\partial_t v_z\|_{L^2_T L^2} &\le C(L_z)\nu^{-17/8} X(T)^2,\\
\|\partial_t h\|_{L^2_T L^2}\|\partial_t v\|_{L^2_T L^2} &\le C(L_z)\bigl(\nu^{-1} X(T)\bigr)\bigl(\nu^{-9/8} X(T)\bigr) = C(L_z)\nu^{-17/8} X(T)^2.
\end{align*}
Taking square roots yields $\|\partial_t v\|_{L^\infty_T L^2} + \nu^{1/2}\|\nabla\partial_t v\|_{L^2_T L^2} \le C(L_z)\nu^{-17/16} X(T)$, completing the proof of~\eqref{eq:dz-dt-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spacetime-main}]
Rewrite~\eqref{eq:v-sys} at each time $t \in [0, T]$ as the stationary Stokes system on the smooth domain $\Omega_L$:
\[
-\nu\Delta v + \nabla q_{\mathrm{tot}} = -\partial_t v + \mu v - V\partial_z v + 2r v_r e_z + h, \qquad \nabla\cdot v = 0, \qquad v|_{r=1} = 0.
\]
By Cattabriga--Solonnikov elliptic regularity for the 3D Stokes system on $\Omega_L$:
\begin{enumerate}
\item In $L^\infty_T L^2 \to L^\infty_T H^2$: using~\eqref{eq:L1-energy}, \eqref{eq:dz-dt-bound}, and $\nu^{17/16}\|h\|_{L^\infty_T L^2} \le X(T)$,
\begin{align*}
\nu\|v\|_{L^\infty_T H^2}
&\le C(L_z)\Bigl(\|\partial_t v\|_{L^\infty_T L^2} + \mu\|v\|_{L^\infty_T L^2} + \|\partial_z v\|_{L^\infty_T L^2} + \|v\|_{L^\infty_T L^2} + \|h\|_{L^\infty_T L^2}\Bigr)\\
&\le C(L_z)\nu^{-17/16} X(T),
\end{align*}
which divides by $\nu$ to give~\eqref{eq:v-LinfH2}.
\item In $L^2_T H^1 \to L^2_T H^3$: by~\eqref{eq:gradv-L2}, \eqref{eq:dz-dt-bound}, and $\|h\|_{L^2_T H^1} \le X(T)$, we have $\|\partial_t v\|_{L^2_T H^1} + \|\partial_z v\|_{L^2_T H^1} \le C(L_z)\nu^{-25/16} X(T)$, and hence
\begin{align*}
\nu\|v\|_{L^2_T H^3}
&\le C(L_z)\Bigl(\|\partial_t v\|_{L^2_T H^1} + \mu\|v\|_{L^2_T H^1} + \|\partial_z v\|_{L^2_T H^1} + \|v\|_{L^2_T H^1} + \|h\|_{L^2_T H^1}\Bigr)\\
&\le C(L_z)\nu^{-25/16} X(T),
\end{align*}
which divides by $\nu$ to give~\eqref{eq:v-L2H3}.
\end{enumerate}
Finally, recalling $\|v\|_{L^\infty_T H^1} \le C(L_z)\nu^{-5/4} X(T)$ and $\|v\|_{L^2_T H^2} \le C(L_z)\nu^{-7/4} X(T)$ from~\eqref{eq:L2-energy}, the 3D Agmon and Gagliardo--Nirenberg inequalities on $\Omega_L$ give:
\begin{align*}
\|v\|_{L^\infty_T L^\infty} &\lesssim \|v\|_{L^\infty_T H^1}^{1/2}\|v\|_{L^\infty_T H^2}^{1/2} \lesssim \bigl(\nu^{-5/4}\bigr)^{1/2}\bigl(\nu^{-33/16}\bigr)^{1/2} X(T) = \nu^{-53/32} X(T),\\
\|\nabla v\|_{L^\infty_T L^4} &\lesssim \|v\|_{L^\infty_T H^1}^{1/4}\|v\|_{L^\infty_T H^2}^{3/4} \lesssim \bigl(\nu^{-5/4}\bigr)^{1/4}\bigl(\nu^{-33/16}\bigr)^{3/4} X(T) = \nu^{-119/64} X(T),\\
\|\nabla v\|_{L^2_T L^4} &\lesssim \|v\|_{L^2_T H^1}^{1/4}\|v\|_{L^2_T H^2}^{3/4} \lesssim \bigl(\nu^{-9/8}\bigr)^{1/4}\bigl(\nu^{-7/4}\bigr)^{3/4} X(T) = \nu^{-51/32} X(T),\\
\|\nabla^2 v\|_{L^2_T L^4} &\lesssim \|v\|_{L^2_T H^2}^{1/4}\|v\|_{L^2_T H^3}^{3/4} \lesssim \bigl(\nu^{-7/4}\bigr)^{1/4}\bigl(\nu^{-41/16}\bigr)^{3/4} X(T) = \nu^{-151/64} X(T),\\
\|\nabla v\|_{L^2_T L^\infty} &\lesssim \|v\|_{L^2_T H^2}^{1/2}\|v\|_{L^2_T H^3}^{1/2} \lesssim \bigl(\nu^{-7/4}\bigr)^{1/2}\bigl(\nu^{-41/16}\bigr)^{1/2} X(T) = \nu^{-69/32} X(T).
\end{align*}
This establishes~\eqref{eq:v-LinfLinf}--\eqref{eq:v-GN}.
\end{proof}

For convenient reference in the zero-mode and nonlinear product proofs below (with $X(T)$ from~\eqref{eq:X-def} and $h := -e^{\mu t} P_{\ne}(u\cdot\nabla u)$), Propositions~\ref{prop:level12} and~\ref{prop:dz-dt-energy} together with Theorem~\ref{thm:spacetime-main} collect into the following space--time estimates for $v = e^{\mu t} u_{\ne}$ on $[0, T]$:
\begin{equation}\label{eq:v-hierarchy}
\begin{aligned}
\|v\|_{L^\infty_t L^2} + \nu^{1/2}\|\nabla v\|_{L^2_t L^2} &\lesssim \nu^{-5/8} X, &
\|v\|_{L^\infty_t H^1} + \nu^{1/2}\|v\|_{L^2_t H^2} &\lesssim \nu^{-5/4} X,\\
\|\partial_z v\|_{L^\infty_t L^2} + \nu^{1/2}\|\nabla\partial_z v\|_{L^2_t L^2} &\lesssim \nu^{-17/16} X, &
\|\partial_t v\|_{L^\infty_t L^2} + \nu^{1/2}\|\nabla\partial_t v\|_{L^2_t L^2} &\lesssim \nu^{-17/16} X,\\
\|v\|_{L^\infty_t H^2} &\lesssim \nu^{-33/16} X, &
\|v\|_{L^2_t H^3} &\lesssim \nu^{-41/16} X.
\end{aligned}
\end{equation}
By 3D Agmon and Gagliardo--Nirenberg interpolation on the smooth domain $\Omega_L$ ($\|g\|_{L^\infty} \lesssim \|g\|_{H^1}^{1/2}\|g\|_{H^2}^{1/2}$ and $\|g\|_{L^4} \lesssim \|g\|_{L^2}^{1/4}\|g\|_{H^1}^{3/4}$), \eqref{eq:v-hierarchy} immediately yields the auxiliary product norms:
\begin{equation}\label{eq:v-interp}
\begin{aligned}
\|v\|_{L^\infty_t L^\infty} &\lesssim \nu^{-53/32} X, &
\|\nabla v\|_{L^2_t L^\infty} &\lesssim \nu^{-69/32} X,\\
\|\nabla v\|_{L^\infty_t L^4} &\lesssim \nu^{-119/64} X, &
\|\nabla v\|_{L^2_t L^4} &\lesssim \nu^{-51/32} X, &
\|\nabla^2 v\|_{L^2_t L^4} &\lesssim \nu^{-151/64} X.
\end{aligned}
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:wh}]
\emph{Step 1: $H^1 \cap L^2_t H^2$ estimate.} Taking the $L^2(D)$ inner product of~\eqref{eq:wh} with $A_2 w_h$ (which introduces no boundary terms since $w_h|_{\partial D} = 0$ and $A_2$ is self-adjoint on $L^2_\sigma(D)$) gives
\begin{align*}
\frac{1}{2}\frac{d}{dt}\|\nabla_h w_h\|_{L^2}^2 + \nu\|A_2 w_h\|_{L^2}^2 - c_0\nu\|\nabla_h w_h\|_{L^2}^2
&= -e^{-c_0\nu t}\langle w_h\cdot\nabla_h w_h, A_2 w_h\rangle_D \\
&\quad - e^{(c_0\nu-2\mu)t}\langle P_0(v\cdot\nabla v_h), A_2 w_h\rangle_D.
\end{align*}
Since $c_0 \le \frac{1}{4}\lambda_1(D) \le \frac{1}{4}\lambda_{1,S}(D)$, we have $c_0\nu\|\nabla_h w_h\|_{L^2}^2 \le \frac{1}{4}\nu\|A_2 w_h\|_{L^2}^2$. By 2D Agmon and Poincar\'e inequalities on $D$, $\|w_h\|_{L^\infty(D)} \lesssim \|\nabla_h w_h\|_{L^2}^{1/2}\|A_2 w_h\|_{L^2}^{1/2}$ and $\|\nabla_h w_h\|_{L^2} \lesssim \|A_2 w_h\|_{L^2}$, so integrating in time on $[0, T]$ gives
\[
\int_0^T |\langle w_h\cdot\nabla_h w_h, A_2 w_h\rangle_D|\,dt \lesssim \|\nabla_h w_h\|_{L^\infty_t L^2} \|\nabla_h w_h\|_{L^2_t L^2}^{1/2}\|A_2 w_h\|_{L^2_t L^2}^{3/2} \lesssim \nu^{-1} E_{0,h}^3.
\]
For the non-zero mode forcing, $e^{(c_0\nu - 2\mu)t} \le 1$, Cauchy--Schwarz in $z$ yields $\|P_0(v\cdot\nabla v_h)\|_{L^2(D)} \le L_z^{-1/2}\|v\cdot\nabla v_h\|_{L^2(\Omega_L)}$, and Young's inequality gives
\[
\int_0^T |\langle P_0(v\cdot\nabla v_h), A_2 w_h\rangle_D|\,dt \le \frac{\nu}{4}\|A_2 w_h\|_{L^2_t L^2}^2 + C\nu^{-1}\|v\|_{L^\infty_t L^\infty}^2 \|\nabla v\|_{L^2_t L^2}^2.
\]
By~\eqref{eq:v-hierarchy}--\eqref{eq:v-interp}, $\nu^{-1}\|v\|_{L^\infty_t L^\infty}^2\|\nabla v\|_{L^2_t L^2}^2 \lesssim \nu^{-1}(\nu^{-53/32} X)^2(\nu^{-9/8} X)^2 = \nu^{-105/16} X^4$. Absorbing $\nu^{-1} E_{0,h}^3 \le c_{\mathrm{ns}} E_{0,h}^2$ (for $c_{\mathrm{ns}}$ sufficiently small) and using $\|w_h\|_{H^2(D)} \sim \|A_2 w_h\|_{L^2(D)}$ yields~\eqref{eq:E0h-bound}.

\emph{Step 2: $\partial_t w_h$ energy estimate.} Differentiating~\eqref{eq:wh} in $t$ gives
\[
\partial_t(\partial_t w_h) + \nu A_2(\partial_t w_h) - c_0\nu(\partial_t w_h) = -\mathbb{P}_D\partial_t\Bigl(e^{-c_0\nu t} w_h\cdot\nabla_h w_h + e^{(c_0\nu - 2\mu)t} P_0(v\cdot\nabla v_h)\Bigr).
\]
For $t \in (0, T]$, the solution is smooth up to $\partial D$ with $w_h|_{\partial D} = 0$, so $\partial_t w_h|_{\partial D} = 0$ identically for $t > 0$ (even though $\partial_t w_h(0)|_{\partial D}$ need not vanish in general without extra compatibility). Testing with $\partial_t w_h$, integrating over $[\delta, t]$ for any $\delta \in (0, t)$, and letting $\delta \downarrow 0$ via $\partial_t w_h \in C([0, T]; L^2_\sigma(D))$ yields zero boundary terms and $\nu\|\nabla_h\partial_t w_h\|_{L^2}^2 - c_0\nu\|\partial_t w_h\|_{L^2}^2 \ge \frac{3}{4}\nu\|\nabla_h\partial_t w_h\|_{L^2}^2$. At $t = 0$, evaluating~\eqref{eq:wh} directly gives
\[
\|\partial_t w_h(0)\|_{L^2(D)} \lesssim \nu\|u_{0,h}(0)\|_{H^2(D)} + \|u_{\mathrm{in}}\|_{H^2(\Omega_L)}^2 \lesssim \nu\|u_{\mathrm{in}}\|_{H^3(\Omega_L)}
\]
because $\|u_{\mathrm{in}}\|_{H^3} \le \nu$. In the $w_h\cdot\nabla_h w_h$ contribution, $\langle w_h\cdot\nabla_h\partial_t w_h, \partial_t w_h\rangle_D = 0$ by $\nabla_h\cdot w_h = 0$, while 2D Ladyzhenskaya ($\|g\|_{L^4}^2 \lesssim \|g\|_{L^2}\|\nabla_h g\|_{L^2}$) yields
\begin{align*}
\int_0^T |\langle \partial_t w_h\cdot\nabla_h w_h, \partial_t w_h\rangle_D|\,dt &\le \frac{\nu}{8}\|\nabla_h\partial_t w_h\|_{L^2_t L^2}^2 + C\nu^{-1}\|\nabla_h w_h\|_{L^2_t L^2}^2 \|\partial_t w_h\|_{L^\infty_t L^2}^2\\
&\le \frac{\nu}{8}\|\nabla_h\partial_t w_h\|_{L^2_t L^2}^2 + C\nu^{-2} E_{0,h}^2 (E_{0,h}^{(\partial_t)})^2,
\end{align*}
which is absorbed into the left-hand side for $c_{\mathrm{ns}}$ small. Likewise, $c_0\nu|\langle w_h\cdot\nabla_h w_h, \partial_t w_h\rangle_D| \le \frac{\nu}{8}\|\nabla_h\partial_t w_h\|_{L^2}^2 + C\nu\|w_h\cdot\nabla_h w_h\|_{L^2}^2$, whose time integral is bounded by $C E_{0,h}^4 \le C c_{\mathrm{ns}}^2 \nu^2 E_{0,h}^2 \lesssim \nu^2\|u_{\mathrm{in}}\|_{H^3}^2 + \nu^{-105/16+2} X^4$. For the non-zero mode term, since $|c_0\nu - 2\mu| \lesssim \nu^{1/2}$ and $e^{(c_0\nu-2\mu)t} \le 1$, Young's inequality gives
\begin{align*}
&\int_0^T \bigl|\bigl\langle \partial_t\bigl(e^{(c_0\nu-2\mu)t} P_0(v\cdot\nabla v_h)\bigr), \partial_t w_h\bigr\rangle_D\bigr|\,dt \\
&\quad \le \frac{\nu}{8}\|\nabla_h\partial_t w_h\|_{L^2_t L^2}^2 + C\nu^{-1}\bigl(\nu\|v\cdot\nabla v_h\|_{L^2_t L^2}^2 + \|\partial_t v\cdot\nabla v_h\|_{L^2_t L^2}^2 + \|v\cdot\nabla\partial_t v_h\|_{L^2_t L^2}^2\bigr).
\end{align*}
Using~\eqref{eq:v-hierarchy}--\eqref{eq:v-interp}, both leading terms match identically:
\begin{align*}
\|\partial_t v\cdot\nabla v_h\|_{L^2_t L^2} &\le \|\partial_t v\|_{L^\infty_t L^2}\|\nabla v\|_{L^2_t L^\infty} \lesssim (\nu^{-17/16} X)(\nu^{-69/32} X) = \nu^{-103/32} X^2,\\
\|v\cdot\nabla\partial_t v_h\|_{L^2_t L^2} &\le \|v\|_{L^\infty_t L^\infty}\|\nabla\partial_t v\|_{L^2_t L^2} \lesssim (\nu^{-53/32} X)(\nu^{-25/16} X) = \nu^{-103/32} X^2,
\end{align*}
while $\nu^{1/2}\|v\cdot\nabla v_h\|_{L^2_t L^2} \lesssim \nu^{-73/32} X^2 \ll \nu^{-103/32} X^2$. Multiplying by $\nu^{-1/2}$ gives~\eqref{eq:E0h-dt-bound}.

\emph{Step 3: Elliptic 2D Stokes $H^2$ and $H^3$ regularity.} Rewriting~\eqref{eq:wh} as $\nu A_2 w_h = -\partial_t w_h + c_0\nu w_h - e^{-c_0\nu t}\mathbb{P}_D(w_h\cdot\nabla_h w_h) - e^{(c_0\nu-2\mu)t}\mathbb{P}_D P_0(v\cdot\nabla v_h)$ and applying Cattabriga $H^2(D)$ regularity gives
\begin{align*}
\|w_h\|_{L^\infty_t H^2(D)} &\lesssim \nu^{-1}\|\partial_t w_h\|_{L^\infty_t L^2} + \|w_h\|_{L^\infty_t L^2}\\
&\quad + \nu^{-1}\|w_h\|_{L^\infty_t H^1}^{3/2}\|w_h\|_{L^\infty_t H^2}^{1/2} + \nu^{-1}\|v\|_{L^\infty_t L^\infty}\|\nabla v\|_{L^\infty_t L^2}.
\end{align*}
By Young's inequality, $\nu^{-1} E_{0,h}^{3/2}\|w_h\|_{L^\infty_t H^2}^{1/2} \le \frac{1}{2}\|w_h\|_{L^\infty_t H^2} + C\nu^{-2} E_{0,h}^3 \le \frac{1}{2}\|w_h\|_{L^\infty_t H^2} + C c_{\mathrm{ns}}^2 E_{0,h}$, and $\nu^{-1}\|v\|_{L^\infty_t L^\infty}\|\nabla v\|_{L^\infty_t L^2} \lesssim \nu^{-125/32} X^2 \ll \nu^{-151/32} X^2$. Substituting~\eqref{eq:E0h-bound}--\eqref{eq:E0h-dt-bound} gives~\eqref{eq:wh-H2-bound}. Similarly, Cattabriga $H^3(D)$ Stokes regularity (since $\mathbb{P}_D : H^1(D)^2 \to H^1(D)^2$ is bounded) gives
\begin{align*}
\|w_h\|_{L^2_t H^3(D)} &\lesssim \nu^{-1}\|\partial_t w_h\|_{L^2_t H^1} + \|w_h\|_{L^2_t H^1}\\
&\quad + \nu^{-1}\|w_h\|_{L^\infty_t H^2}\|w_h\|_{L^2_t H^2} + \nu^{-1}\|v\cdot\nabla v_h\|_{L^2_t H^1}.
\end{align*}
Here $\nu^{-1}\|\partial_t w_h\|_{L^2_t H^1} \lesssim \nu^{-3/2} E_{0,h}^{(\partial_t)} \lesssim \nu^{-1/2}\|u_{\mathrm{in}}\|_{H^3} + \nu^{-167/32} X^2$, $\nu^{-1}\|w_h\|_{L^\infty_t H^2}\|w_h\|_{L^2_t H^2} \lesssim \nu^{-3/2} E_{0,h}\|w_h\|_{L^\infty_t H^2} \lesssim c_{\mathrm{ns}} \nu^{-1/2}\|w_h\|_{L^\infty_t H^2}$, and by~\eqref{eq:v-interp},
\begin{align*}
\nu^{-1}\|v\cdot\nabla v_h\|_{L^2_t H^1} &\lesssim \nu^{-1}\bigl(\|v\|_{L^\infty_t L^\infty}\|v\|_{L^2_t H^2} + \|\nabla v\|_{L^\infty_t L^4}\|\nabla v\|_{L^2_t L^4}\bigr)\\
&\lesssim \nu^{-1 - 221/64} X^2 = \nu^{-285/64} X^2 \ll \nu^{-167/32} X^2,
\end{align*}
establishing~\eqref{eq:wh-H3-bound}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:wz}]
For $t \in (0, T]$, the solution $u$ is smooth up to $\partial\Omega_L$ with $u|_{\partial\Omega_L} = 0$. Consequently $w_z|_{\partial D} = \partial_t w_z|_{\partial D} = 0$, $w_h|_{\partial D} = 0$, and $v|_{\partial\Omega_L} = 0$, so every term in $H_z$ of~\eqref{eq:wz} vanishes pointwise on $\partial D$. Evaluating~\eqref{eq:wz} on $\partial D$ therefore gives
\[
\nu \Delta_h w_z|_{\partial D} = (\partial_t w_z - c_0\nu w_z - H_z)|_{\partial D} = 0 \implies \Delta_h w_z|_{\partial D} = 0.
\]
Applying $\Delta_h$ to~\eqref{eq:wz} and taking the $L^2(D)$ inner product with $\Delta_h w_z \in H^1_0(D)$ introduces \emph{zero} boundary terms upon integrating by parts:
\begin{align*}
\frac{1}{2}\frac{d}{dt}\|\Delta_h w_z\|_{L^2(D)}^2 &+ \nu\|\nabla_h\Delta_h w_z\|_{L^2(D)}^2 - c_0\nu\|\Delta_h w_z\|_{L^2(D)}^2 \\
&= -\langle \nabla_h H_z, \nabla_h\Delta_h w_z\rangle_D.
\end{align*}
Since $\Delta_h w_z \in H^1_0(D)$ for all $t \in (0, T]$, Poincar\'e's inequality gives
\[
c_0\nu\|\Delta_h w_z\|_{L^2}^2 \le \frac{c_0}{\lambda_1(D)}\nu\|\nabla_h\Delta_h w_z\|_{L^2}^2 \le \frac{1}{4}\nu\|\nabla_h\Delta_h w_z\|_{L^2}^2.
\] Applying Young's inequality to the right-hand side, integrating in time over $[\delta, T]$ for any $\delta \in (0, T)$ (where $u$ is smooth up to $\partial\Omega_L$), and letting $\delta \to 0^+$ via $w_z \in C([0, T]; H^2(D))$ (guaranteed by $u_{0,z}(0) \in H^2(D)\cap H^1_0(D) = D(-\Delta_h)$ without requiring $\Delta_h u_{0,z}(0)|_{\partial D} = 0$) yields, using elliptic equivalence $\|w_z\|_{H^2(D)} \sim \|\Delta_h w_z\|_{L^2(D)}$ and $\|w_z\|_{H^3(D)} \sim \|\nabla_h\Delta_h w_z\|_{L^2(D)}$,
\[
E_{0,z}^{(2)}(T) \lesssim \|u_{0,z}(0)\|_{H^2(D)} + \nu^{-1/2}\|\nabla_h H_z\|_{L^2_t L^2(D)}.
\]
We estimate the three terms in $\nabla_h H_z$:
\begin{enumerate}
\item \emph{Lift-up:} $\nu^{-1/2}\|\nabla_h(2x_h\cdot w_h)\|_{L^2_t L^2(D)} \lesssim \nu^{-1/2}\|w_h\|_{L^2_t H^1(D)} \lesssim \nu^{-1} E_{0,h}(T) \lesssim \nu^{-1}\|u_{\mathrm{in}}\|_{H^3} + \nu^{-137/32} X^2$ by~\eqref{eq:E0h-bound} and Poincar\'e $\|w_h\|_{H^1} \lesssim \|w_h\|_{H^2}$.
\item \emph{Zero-mode advection:} Using 2D Sobolev embeddings $H^1(D) \hookrightarrow L^4(D)$ and $H^2(D) \hookrightarrow L^\infty(D)$,
\begin{align*}
\nu^{-1/2}\|\nabla_h(w_h\cdot\nabla_h w_z)\|_{L^2_t L^2(D)}
&\lesssim \nu^{-1/2}\|w_h\|_{L^2_t H^2(D)}\|w_z\|_{L^\infty_t H^2(D)} \\
&\lesssim \nu^{-1} E_{0,h}(T) E_{0,z}^{(2)}(T) \le C c_{\mathrm{ns}} E_{0,z}^{(2)}(T),
\end{align*}
which is absorbed into the left-hand side for $c_{\mathrm{ns}}$ small.
\item \emph{Non-zero mode forcing:} Using~\eqref{eq:v-hierarchy}--\eqref{eq:v-interp},
\begin{align*}
\nu^{-1/2}\|\nabla_h P_0(v\cdot\nabla v_z)\|_{L^2_t L^2(D)} &\lesssim \nu^{-1/2}\bigl(\|v\|_{L^\infty_t L^\infty}\|v\|_{L^2_t H^2} + \|\nabla v\|_{L^\infty_t L^4}\|\nabla v\|_{L^2_t L^4}\bigr)\\
&\lesssim \nu^{-1/2 - 221/64} X^2 = \nu^{-253/64} X^2,
\end{align*}
which is strictly smaller than $\nu^{-137/32} X^2 = \nu^{-274/64} X^2$.
\end{enumerate}
Combining these bounds proves~\eqref{eq:E0z2-bound}. Finally, reading $\partial_t u_{0,z}$ directly from~\eqref{eq:zero-system} in $L^2_t H^1(D)$ gives
\begin{align*}
\|\partial_t u_{0,z}\|_{L^2_t H^1(D)} &\lesssim \nu\|w_z\|_{L^2_t H^3} + \|w_h\|_{L^2_t H^1} + \|w_h\|_{L^2_t H^2}\|w_z\|_{L^\infty_t H^2} + \|v\cdot\nabla v_z\|_{L^2_t H^1}\\
&\lesssim \nu^{1/2} E_{0,z}^{(2)} + \nu^{-1/2} E_{0,h} + \nu^{-1/2} E_{0,h} E_{0,z}^{(2)} + \nu^{-221/64} X^2 \\
&\lesssim \nu^{-1/2}\|u_{\mathrm{in}}\|_{H^3} + \nu^{-121/32} X^2,
\end{align*}
which proves~\eqref{eq:dtuz-bound}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nonlinear-H3}]
We estimate each norm term by term, using $e^{-c_0\nu t} \le 1$, $e^{-\mu t} \le 1$, and the standard 2D/3D Sobolev product embeddings on $D$ and $\Omega_L$.

\emph{Part 1: $\|h\|_{L^2_t H^2(\Omega_L)}$.} By the Leibniz rule, $\|a\cdot\nabla b\|_{H^2(\Omega_L)}$ is controlled by $\|a\cdot D^3 b\|_{L^2}$, $\|Da\cdot D^2 b\|_{L^2}$, $\|D^2 a\cdot Db\|_{L^2}$, and lower-order terms bounded identically by Poincar\'e.
\begin{itemize}
\item \emph{Non-zero self-interaction $v\cdot\nabla v$:} By~\eqref{eq:v-hierarchy}--\eqref{eq:v-interp},
\begin{align*}
\|v\cdot D^3 v\|_{L^2_t L^2} &\le \|v\|_{L^\infty_t L^\infty}\|v\|_{L^2_t H^3} \lesssim (\nu^{-53/32} X)(\nu^{-41/16} X) = \nu^{-135/32} X^2,\\
\|Dv\cdot D^2 v\|_{L^2_t L^2} &\le \|Dv\|_{L^\infty_t L^4}\|D^2 v\|_{L^2_t L^4} \lesssim (\nu^{-119/64} X)(\nu^{-151/64} X) = \nu^{-135/32} X^2.
\end{align*}
\item \emph{Axial streak cross-terms $u_{0,z}\partial_z v$ and $v_h\cdot\nabla_h u_{0,z}$:} Using 2D embeddings $\|u_{0,z}\|_{L^\infty(D)} + \|Du_{0,z}\|_{L^4(D)} \lesssim \|u_{0,z}\|_{H^2(D)} \le E_{0,z}^{(2)}$ together with~\eqref{eq:v-hierarchy}--\eqref{eq:v-interp} and Lemma~\ref{lem:wz}:
\begin{align*}
\|u_{0,z}\partial_z v\|_{L^2_t H^2} &\lesssim \|u_{0,z}\|_{L^\infty_t L^\infty}\|v\|_{L^2_t H^3} + \|Du_{0,z}\|_{L^\infty_t L^4}\|D^2 v\|_{L^2_t L^4}\\
&\quad + \|D^2 u_{0,z}\|_{L^\infty_t L^2}\|\partial_z v\|_{L^2_t L^\infty}\\
&\lesssim E_{0,z}^{(2)}\bigl(\nu^{-41/16} + \nu^{-151/64} + \nu^{-69/32}\bigr) X \lesssim \nu^{-41/16} E_{0,z}^{(2)} X,\\
\|v_h\cdot\nabla_h u_{0,z}\|_{L^2_t H^2} &\lesssim \|v\|_{L^\infty_t L^\infty}\|u_{0,z}\|_{L^2_t H^3} + \|Dv\|_{L^2_t L^\infty}\|u_{0,z}\|_{L^\infty_t H^2}\\
&\quad + \|D^2 v\|_{L^2_t L^4}\|Du_{0,z}\|_{L^\infty_t L^4}\\
&\lesssim \bigl(\nu^{-53/32 - 1/2} + \nu^{-69/32} + \nu^{-151/64}\bigr) E_{0,z}^{(2)} X \lesssim \nu^{-41/16} E_{0,z}^{(2)} X.
\end{align*}
Substituting~\eqref{eq:E0z2-bound} gives $\nu^{-41/16} E_{0,z}^{(2)} X \lesssim \nu^{-57/16}\|u_{\mathrm{in}}\|_{H^3} X + \nu^{-219/32} X^3$.
\item \emph{Roll cross-terms $u_{0,h}\cdot\nabla_h v$ and $v_h\cdot\nabla_h u_{0,h}$:} By the same Leibniz decomposition and Lemma~\ref{lem:wh},
\begin{align*}
\|u_{0,h}\cdot\nabla_h v\|_{L^2_t H^2} + \|v_h\cdot\nabla_h u_{0,h}\|_{L^2_t H^2}
&\lesssim \|w_h\|_{L^\infty_t H^2}\|v\|_{L^2_t H^3} + \|w_h\|_{L^2_t H^3}\|v\|_{L^\infty_t L^\infty}\\
&\lesssim \bigl(\|u_{\mathrm{in}}\|_{H^3} + \nu^{-151/32} X^2\bigr)\nu^{-41/16} X \\
&\quad + \bigl(\nu^{-1/2}\|u_{\mathrm{in}}\|_{H^3} + \nu^{-167/32} X^2\bigr)\nu^{-53/32} X\\
&\lesssim \nu^{-41/16}\|u_{\mathrm{in}}\|_{H^3} X + \nu^{-233/32} X^3.
\end{align*}
\end{itemize}

\emph{Part 2: $\nu\|\partial_t h\|_{L^2_t L^2(\Omega_L)}$.} Distributing $\partial_t$ across the products (and noting that differentiating $e^{-\mu t}$ produces an extra factor $\mu \lesssim \nu^{1/2}$ multiplying terms already bounded in Part~1):
\begin{itemize}
\item \emph{Non-zero self-interaction:} From the proof of Lemma~\ref{lem:wh} (Step~2), $\|\partial_t(v\cdot\nabla v)\|_{L^2_t L^2} \lesssim \nu^{-103/32} X^2$, so
\[
\nu\|\partial_t(e^{-\mu t} v\cdot\nabla v)\|_{L^2_t L^2} \lesssim \nu^{1 - 103/32} X^2 = \nu^{-71/32} X^2 \ll \nu^{-135/32} X^2.
\]
\item \emph{Streak time-derivative terms:} Using~\eqref{eq:v-hierarchy}--\eqref{eq:v-interp}, Lemma~\ref{lem:wz}, and $H^1_0(\Omega_L) \hookrightarrow L^4(\Omega_L)$, $H^1(D) \hookrightarrow L^4(D)$ (giving $\|(\partial_t v_h)\cdot\nabla_h u_{0,z}\|_{L^2} \le \|\partial_t v\|_{L^4}\|\nabla_h u_{0,z}\|_{L^4} \lesssim \|\nabla\partial_t v\|_{L^2} E_{0,z}^{(2)}$),
\begin{align*}
\nu\bigl(\|u_{0,z}\partial_z\partial_t v\|_{L^2_t L^2} + \|(\partial_t v_h)\cdot\nabla_h u_{0,z}\|_{L^2_t L^2}\bigr) &\lesssim \nu E_{0,z}^{(2)}\|\nabla\partial_t v\|_{L^2_t L^2} \lesssim \nu^{-9/16} E_{0,z}^{(2)} X\\
&\lesssim \nu^{-25/16}\|u_{\mathrm{in}}\|_{H^3} X + \nu^{-155/32} X^3,\\
\nu\|(\partial_t u_{0,z})\partial_z v\|_{L^2_t L^2} &\lesssim \nu\|\partial_t u_{0,z}\|_{L^2_t H^1(D)}\|\partial_z v\|_{L^\infty_t L^4(\Omega_L)}\\
&\lesssim \nu^{1 - 119/64}\bigl(\nu^{-1/2}\|u_{\mathrm{in}}\|_{H^3} + \nu^{-121/32} X^2\bigr) X\\
&= \nu^{-87/64}\|u_{\mathrm{in}}\|_{H^3} X + \nu^{-297/64} X^3,\\
\nu\|v_h\cdot\nabla_h(\partial_t u_{0,z})\|_{L^2_t L^2} &\lesssim \nu\|v\|_{L^\infty_t L^\infty}\|\partial_t u_{0,z}\|_{L^2_t H^1(D)}\\
&\lesssim \nu^{-37/32}\|u_{\mathrm{in}}\|_{H^3} X + \nu^{-142/32} X^3.
\end{align*}
\item \emph{Roll time-derivative terms:} Using Lemma~\ref{lem:wh} and $\|\partial_t u_{0,h}\|_{L^\infty_t L^2} + \nu^{1/2}\|\nabla_h\partial_t u_{0,h}\|_{L^2_t L^2} \lesssim E_{0,h}^{(\partial_t)} + c_0\nu E_{0,h} \lesssim \nu\|u_{\mathrm{in}}\|_{H^3} + \nu^{-119/32} X^2$,
\begin{align*}
\nu\bigl(\|u_{0,h}\cdot\nabla_h\partial_t v\|_{L^2_t L^2} + \|(\partial_t v_h)\cdot\nabla_h u_{0,h}\|_{L^2_t L^2}\bigr)
&\lesssim \nu\|w_h\|_{L^\infty_t H^2}\|\nabla\partial_t v\|_{L^2_t L^2}\\
&\lesssim \nu^{-9/16}\|u_{\mathrm{in}}\|_{H^3} X + \nu^{-169/32} X^3,\\
\nu\bigl(\|(\partial_t u_{0,h})\cdot\nabla_h v\|_{L^2_t L^2} + \|v_h\cdot\nabla_h(\partial_t u_{0,h})\|_{L^2_t L^2}\bigr)
&\lesssim \nu\|\partial_t u_{0,h}\|_{L^\infty_t L^2}\|\nabla v\|_{L^2_t L^\infty}\\
&\quad + \nu\|v\|_{L^\infty_t L^\infty}\|\nabla_h\partial_t u_{0,h}\|_{L^2_t L^2}\\
&\lesssim \nu^{-5/32}\|u_{\mathrm{in}}\|_{H^3} X + \nu^{-156/32} X^3.
\end{align*}
\end{itemize}
Every term in Part~2 is strictly smaller in inverse powers of $\nu$ than the right-hand side of~\eqref{eq:X-closure}.

\emph{Part 3: $\nu^{17/16}\|h\|_{L^\infty_t L^2(\Omega_L)}$.} By~\eqref{eq:v-hierarchy}--\eqref{eq:v-interp} and Lemmas~\ref{lem:wh}--\ref{lem:wz},
\begin{align*}
\nu^{17/16}\|v\cdot\nabla v\|_{L^\infty_t L^2} &\le \nu^{17/16}\|v\|_{L^\infty_t L^\infty}\|\nabla v\|_{L^\infty_t L^2} \\
&\lesssim \nu^{17/16 - 53/32 - 5/4} X^2 = \nu^{-59/32} X^2,\\
\nu^{17/16}\bigl(\|u_0\cdot\nabla v\|_{L^\infty_t L^2} + \|v_h\cdot\nabla_h u_0\|_{L^\infty_t L^2}\bigr) &\lesssim \nu^{17/16}\bigl(\|w_h\|_{L^\infty_t H^2} + E_{0,z}^{(2)}\bigr)\|v\|_{L^\infty_t H^1}\\
&\lesssim \nu^{-3/16}\bigl(\nu^{-1}\|u_{\mathrm{in}}\|_{H^3} + \nu^{-151/32} X^2\bigr) X\\
&= \nu^{-19/16}\|u_{\mathrm{in}}\|_{H^3} X + \nu^{-157/32} X^3.
\end{align*}
Collecting Parts~1--3 yields~\eqref{eq:X-closure}.
\end{proof}

\section{Pure-\texorpdfstring{$H^1$}{H1} Space--Time Estimates and Proof of the \texorpdfstring{$H^1$}{H1} Stability Theorem}
\label{app:H1}

This appendix gives the self-contained proof of Theorem~\ref{thm:H1} for initial data $u_{\mathrm{in}} \in H^1_{0,\sigma}(\Omega_L)$ using the one-step Stokes parametrix of Theorem~\ref{thm:semigroup}(i) and Lemma~\ref{lem:stokes-pressure}, without requiring $\partial_t v$ or $H^3$ bounds.

\begin{proposition}[Pure-$H^1$ non-zero-mode space--time bounds]
\label{prop:H1-spacetime}
Let $\nu \in (0, \nu_0(L_z)]$, $\mu = c_*(\nu/L_z)^{1/2}$, $T > 0$, and let $u \in C([0,T]; H^1_{0,\sigma}(\Omega_L)) \cap L^2(0,T; H^2(\Omega_L))$ (smooth on $(0,T]$) be a strong solution of~\eqref{eq:pertNS} with $u(0) \in H^1_{0,\sigma}(\Omega_L)$. Define
\[
E_{\ne}^{(0)}(T) := \|v\|_{L^\infty_T L^2} + \nu^{1/2}\|\nabla v\|_{L^2_T L^2}, \qquad
E_{\ne}^{(1)}(T) := \|v\|_{L^\infty_T H^1} + \nu^{1/2}\|v\|_{L^2_T H^2}.
\]
Then
\begin{align}
E_{\ne}^{(0)}(T) &\le C(L_z)\nu^{-33/16}\bigl(\|u_{\ne}(0)\|_{H^1(\Omega_L)} + \|h\|_{L^2_T L^2}\bigr), \label{eq:H1-E0}\\
E_{\ne}^{(1)}(T) &\le C(L_z)\nu^{-131/48}\bigl(\|u_{\ne}(0)\|_{H^1(\Omega_L)} + \|h\|_{L^2_T L^2}\bigr). \label{eq:H1-E1}
\end{align}
\end{proposition}

\begin{proof}
Let $u_{\ne}^{(T)}$ solve $\partial_t u_{\ne}^{(T)} - L_\nu u_{\ne}^{(T)} = \mathbb{P} f_{\ne}^{(T)}$ as in Proposition~\ref{prop:plancherel-L2}, and apply the smooth cutoff $\chi \in C^\infty(\mathbb{R})$ ($\chi = 0$ on $(-\infty,0]$, $\chi = 1$ on $[1,\infty)$, $0 \le \chi' \le 2$) to $w(t) := \chi(t) e^{\mu t} u_{\ne}^{(T)}(t)$. On $[0,1]$, the $L^2$ energy estimate gives $\|e^{\mu t} u_{\ne}^{(T)}\|_{L^\infty(0,1; L^2)} \le C(\|u_{\ne}(0)\|_{L^2} + \|e^{\mu t} f_{\ne}^{(T)}\|_{L^2(0,1; L^2)}) \le C(\|u_{\ne}(0)\|_{L^2} + \|h\|_{L^2_T L^2})$ (which holds equally for $T < 1$ since $f_{\ne}^{(T)} = \mathbf{1}_{[0,T]} f_{\ne}$ vanishes for $t > T$). Applying Plancherel and Theorem~\ref{thm:semigroup}(i) to $\partial_t w - (L_\nu + \mu) w = \chi'(t) e^{\mu t} u_{\ne}^{(T)} + \chi(t) e^{\mu t} \mathbb{P} f_{\ne}^{(T)}$ and adding back $[0,1]$ yields
\[
\|v_r\|_{L^2_T L^2} + \|v_z\|_{L^2_T L^2} \le C(L_z)\nu^{-33/16} Y, \qquad \|v\|_{L^2_T L^2} \le C(L_z)\nu^{-37/16} Y,
\]
where $Y := \|u_{\ne}(0)\|_{H^1} + \|h\|_{L^2_T L^2}$. Inserting these into the Level~1 $L^2$ energy identity gives
\[
E_{\ne}^{(0)}(T)^2 \le C(L_z)\bigl(1 + \nu^{1/2}\cdot\nu^{-37/8} + \nu^{-33/8}\bigr) Y^2 \le C(L_z)\nu^{-33/8} Y^2,
\]
which proves~\eqref{eq:H1-E0} and in particular $\|\nabla v\|_{L^2_T L^2} \le C(L_z)\nu^{-41/16} Y$. Next, in the Level~2 Stokes identity~\eqref{eq:L2-id}, bounding $|\partial_z v_r| \le |\nabla v|$ and using Lemma~\ref{lem:stokes-pressure} gives
\[
|2\langle r\partial_z v_r, q\rangle| \le C(L_z)\|\nabla v\|_{L^2}^{3/2}\|A_S v\|_{L^2}^{1/2} \le \frac{\nu}{8}\|A_S v\|_{L^2}^2 + C(L_z)\nu^{-1/3}\|\nabla v\|_{L^2}^2.
\]
Integrating~\eqref{eq:L2-id} over $[0, T]$ therefore gives
\begin{align*}
E_{\ne}^{(1)}(T)^2 &\le C(L_z)\Bigl(Y^2 + \nu^{-1/3}\|\nabla v\|_{L^2_T L^2}^2 + \nu^{-1}\|v_r\|_{L^2_T L^2}^2 + \nu^{-1}\|h\|_{L^2_T L^2}^2\Bigr)\\
&\le C(L_z)\nu^{-1/3 - 41/8} Y^2 = C(L_z)\nu^{-131/24} Y^2,
\end{align*}
since $-\frac13 - \frac{41}{8} = -\frac{8+123}{24} = -\frac{131}{24}$ dominates $-1 - \frac{33}{8} = -\frac{41}{8} = -\frac{123}{24}$. Taking square roots gives~\eqref{eq:H1-E1}.
\end{proof}

Setting $Y(T) := \|u_{\mathrm{in}}\|_{H^1(\Omega_L)} + \|h\|_{L^2_t L^2(\Omega_L)}$ (with $h := -e^{\mu t} P_{\ne}(u\cdot\nabla u)$) and recalling $E_{\ne}^{(0)}(T)$ and $E_{\ne}^{(1)}(T)$ from Proposition~\ref{prop:H1-spacetime} above (since $\|u_{\ne}(0)\|_{H^1} \le \|u_{\mathrm{in}}\|_{H^1}$, combining the one-step Stokes parametrix, the high/low mode split at $\max(|n|-1,0)^2 + l^2 = 2\mu/\nu = 2c_* L_z^{-1/2}\nu^{-1/2}$, and the Stokes-pressure bound $\|q\|_{L^2} \lesssim \|\nabla v\|_{L^2}^{1/2}\|A_S v\|_{L^2}^{1/2}$), we have
\begin{equation}\label{eq:H1-linear}
E_{\ne}^{(0)}(T) \lesssim \nu^{-33/16} Y(T), \qquad E_{\ne}^{(1)}(T) \lesssim \nu^{-131/48} Y(T).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:H1}]
First, by 3D Sobolev and Gagliardo--Nirenberg inequalities ($\|g\|_{L^6} \lesssim \|\nabla g\|_{L^2}$ and $\|\nabla g\|_{L^3} \lesssim \|\nabla g\|_{L^2}^{1/2}\|A_S g\|_{L^2}^{1/2}$), the quadratic non-zero interaction satisfies
\begin{equation}\label{eq:H1-nene}
\|v\cdot\nabla v\|_{L^2_t L^2(\Omega_L)} \le \|v\|_{L^\infty_t L^6}\|\nabla v\|_{L^2_t L^3} \lesssim \|v\|_{L^\infty_t H^1}\|\nabla v\|_{L^2_t L^2}^{1/2}\|v\|_{L^2_t H^2}^{1/2} \lesssim \nu^{-1/2}\bigl(E_{\ne}^{(0)}\bigr)^{1/2}\bigl(E_{\ne}^{(1)}\bigr)^{3/2}.
\end{equation}
For the zero modes on $D$, since $u \in C([0,T]; H^1_{0,\sigma}(\Omega_L)) \cap L^2(0,T; H^2(\Omega_L))$ (smooth on $(0,T]$) guarantees $E_{0,h}(T), E_{0,z}^{(1)}(T) < \infty$ a priori, testing~\eqref{eq:wh} with $A_2 w_h$ (exactly as in Lemma~\ref{lem:wh}, Step~1) and testing~\eqref{eq:wz} with $-\Delta_h w_z$ on $[\delta, t]$ and letting $\delta \to 0^+$ via $w_z \in C([0,T]; H^1_0(D))$ (using $c_0 \le \frac{1}{4}\lambda_1(D)$, Poincar\'e, and 2D Sobolev embeddings $H^1(D)\hookrightarrow L^6(D)$, $H^2(D)\hookrightarrow L^\infty(D)$) yields, whenever $E_{0,h}(T) \le c_{\mathrm{ns}} \nu$,
\begin{align}
E_{0,h}(T) &\lesssim \|u_{\mathrm{in}}\|_{H^1} + \nu^{-1/2}\|v\cdot\nabla v\|_{L^2_t L^2} \lesssim \|u_{\mathrm{in}}\|_{H^1} + \nu^{-1}\bigl(E_{\ne}^{(0)}\bigr)^{1/2}\bigl(E_{\ne}^{(1)}\bigr)^{3/2},\label{eq:H1-E0h}\\
E_{0,z}^{(1)}(T) &\lesssim \|u_{\mathrm{in}}\|_{H^1} + \nu^{-1} E_{0,h} + \nu^{-1/2}\|v\cdot\nabla v\|_{L^2_t L^2} \notag\\
&\lesssim \nu^{-1}\|u_{\mathrm{in}}\|_{H^1} + \nu^{-2}\bigl(E_{\ne}^{(0)}\bigr)^{1/2}\bigl(E_{\ne}^{(1)}\bigr)^{3/2}.\label{eq:H1-E0z}
\end{align}
Here we bound the advection term in $w_z$ via 2D Agmon, time H\"older $(4,4,2)$, and Poincar\'e on $D$, using
\begin{align*}
\|w_h\|_{L^4_t L^\infty(D)} &\lesssim \|w_h\|_{L^\infty_t H^1}^{1/2}\|w_h\|_{L^2_t H^2}^{1/2} \le \nu^{-1/4} E_{0,h}, \\
\|\nabla_h w_z\|_{L^4_t L^2(D)} &\le \|\nabla_h w_z\|_{L^\infty_t L^2}^{1/2}\|\nabla_h w_z\|_{L^2_t L^2}^{1/2} \lesssim \nu^{-1/4} E_{0,z}^{(1)},
\end{align*}
which yields
\[
\int_0^T |\langle w_h\cdot\nabla_h w_z, \Delta_h w_z\rangle_D|\,dt \le \|w_h\|_{L^4_t L^\infty}\|\nabla_h w_z\|_{L^4_t L^2}\|\Delta_h w_z\|_{L^2_t L^2} \lesssim \nu^{-1} E_{0,h}(E_{0,z}^{(1)})^2 \le C c_{\mathrm{ns}} (E_{0,z}^{(1)})^2,
\]
which is absorbed into the left-hand side for $c_{\mathrm{ns}}$ small.

Next, we bound the cross-terms in $\|h\|_{L^2_t L^2(\Omega_L)}$ using 2D $H^1(D) \hookrightarrow L^6(D)$, 3D Gagliardo--Nirenberg $\|\nabla v\|_{L^3} \lesssim \|\nabla v\|_{L^2}^{1/2}\|v\|_{H^2}^{1/2}$, and 3D Agmon $\|v\|_{L^\infty} \lesssim \|\nabla v\|_{L^2}^{1/2}\|v\|_{H^2}^{1/2}$ (whence $\|v\|_{L^2_t L^\infty} \lesssim \|\nabla v\|_{L^2_t L^2}^{1/2}\|v\|_{L^2_t H^2}^{1/2}$, absorbing the axial-integration factors $L_z^{1/6}$ and $L_z^{1/2}$ when lifting disk norms to $\Omega_L$ into $\lesssim$):
\begin{align*}
\|u_0\cdot\nabla v\|_{L^2_t L^2} &\le L_z^{1/6}\|u_0\|_{L^\infty_t L^6(D)}\|\nabla v\|_{L^2_t L^3(\Omega_L)} \lesssim \bigl(E_{0,h} + E_{0,z}^{(1)}\bigr)\nu^{-1/2}\bigl(E_{\ne}^{(0)}\bigr)^{1/2}\bigl(E_{\ne}^{(1)}\bigr)^{1/2},\\
\|v_h\cdot\nabla_h u_0\|_{L^2_t L^2} &\le L_z^{1/2}\|v\|_{L^2_t L^\infty(\Omega_L)}\|\nabla_h u_0\|_{L^\infty_t L^2(D)} \lesssim \bigl(E_{0,h} + E_{0,z}^{(1)}\bigr)\nu^{-1/2}\bigl(E_{\ne}^{(0)}\bigr)^{1/2}\bigl(E_{\ne}^{(1)}\bigr)^{1/2}.
\end{align*}
Substituting~\eqref{eq:H1-linear} into~\eqref{eq:H1-E0h}--\eqref{eq:H1-E0z} gives
\begin{equation}\label{eq:H1-zero-Y}
E_{0,h}(T) \lesssim \|u_{\mathrm{in}}\|_{H^1} + \nu^{-49/8} Y(T)^2, \qquad E_{0,z}^{(1)}(T) \lesssim \nu^{-1}\|u_{\mathrm{in}}\|_{H^1} + \nu^{-57/8} Y(T)^2,
\end{equation}
since $\nu^{-1}(E_{\ne}^{(0)})^{1/2}(E_{\ne}^{(1)})^{3/2} \lesssim \nu^{-1 - 33/32 - 131/32} Y^2 = \nu^{-49/8} Y^2$. Substituting~\eqref{eq:H1-linear} and~\eqref{eq:H1-zero-Y} into~\eqref{eq:H1-nene} and the cross-term bounds yields
\begin{align*}
\|h\|_{L^2_t L^2} &\lesssim \nu^{-1/2}\bigl(\nu^{-33/16}\bigr)^{1/2}\bigl(\nu^{-131/48}\bigr)^{3/2} Y^2 \\
&\quad + \nu^{-1/2}\bigl(\nu^{-1}\|u_{\mathrm{in}}\|_{H^1} + \nu^{-57/8} Y^2\bigr)\bigl(\nu^{-33/16}\bigr)^{1/2}\bigl(\nu^{-131/48}\bigr)^{1/2} Y\\
&= \nu^{-45/8} Y^2 + \nu^{-187/48}\|u_{\mathrm{in}}\|_{H^1} Y + \nu^{-481/48} Y^3.
\end{align*}
Let $C_1 = C_1(L_z) \ge \max(1, L_z^{-1/2})$ exceed the implicit constants in~\eqref{eq:H1-zero-Y} and the $\|h\|_{L^2_t L^2}$ estimate above, suppose $\|u_{\mathrm{in}}\|_{H^1(\Omega_L)} \le \varepsilon_1 \nu^{45/8}$ (if $u_{\mathrm{in}} \equiv 0$, uniqueness gives $u \equiv 0$ trivially, so assume $\|u_{\mathrm{in}}\|_{H^1(\Omega_L)} > 0$), and define the maximal bootstrap time
\[
T_* := \sup\Bigl\{T \in (0, T_{\max}) : Y(T) \le 2\|u_{\mathrm{in}}\|_{H^1(\Omega_L)} \;\text{ and }\; E_{0,h}(T) \le c_{\mathrm{ns}}\,\nu\Bigr\}.
\]
For $u_{\mathrm{in}} \in H^1_{0,\sigma}(\Omega_L)$, standard 3D Navier--Stokes local strong-solution theory~\cite{Temam2001} gives $u \in C([0, T_1]; H^1_{0,\sigma}(\Omega_L)) \cap L^2(0, T_1; H^2(\Omega_L))$ on every compact $[0, T_1] \subset [0, T_{\max})$, so $T \mapsto Y(T)$ and $T \mapsto E_{0,h}(T)$ are continuous on $[0, T_{\max})$ with $Y(0) = \|u_{\mathrm{in}}\|_{H^1} < 2\|u_{\mathrm{in}}\|_{H^1}$ and $E_{0,h}(0) \le L_z^{-1/2}\varepsilon_1 \nu^{45/8} \le \frac{1}{2} c_{\mathrm{ns}}\,\nu$ for $\varepsilon_1$ small; thus $T_* > 0$. On $(0, T_*)$, \eqref{eq:H1-zero-Y} gives
\[
E_{0,h}(T) \le C_1\bigl(\varepsilon_1 \nu^{45/8} + 4\varepsilon_1^2 \nu^{41/8}\bigr) \le \frac{1}{2} c_{\mathrm{ns}}\,\nu
\]
(as $\nu^{41/8} \le \nu$), while the cubic term obeys $\nu^{-481/48}\|u_{\mathrm{in}}\|_{H^1}^2 \lesssim \varepsilon_1^2 \nu^{59/48}$ (since $2\cdot\frac{45}{8} - \frac{481}{48} = \frac{59}{48} > 0$), so
\[
Y(T) \le \|u_{\mathrm{in}}\|_{H^1} + C_1\bigl(4\varepsilon_1 + 2\varepsilon_1 \nu^{83/48} + 8\varepsilon_1^2 \nu^{59/48}\bigr)\|u_{\mathrm{in}}\|_{H^1} \le \frac{3}{2}\|u_{\mathrm{in}}\|_{H^1}
\]
for $\varepsilon_1 = \varepsilon_1(L_z) > 0$ sufficiently small. By continuity, $T_* = T_{\max}$, and uniform boundedness of $\|u(t)\|_{H^1(\Omega_L)}$ forces $T_{\max} = \infty$. Substituting $Y(\infty) \le 2\|u_{\mathrm{in}}\|_{H^1}$ into~\eqref{eq:H1-linear} and~\eqref{eq:H1-zero-Y} yields $E_{0,h}(\infty) \lesssim (1 + \varepsilon_1 \nu^{-1/2})\|u_{\mathrm{in}}\|_{H^1} \lesssim \nu^{-1/2}\|u_{\mathrm{in}}\|_{H^1}$ and $E_{0,z}^{(1)}(\infty) \lesssim (\nu^{-1} + \varepsilon_1 \nu^{-3/2})\|u_{\mathrm{in}}\|_{H^1} \lesssim \nu^{-3/2}\|u_{\mathrm{in}}\|_{H^1}$, completing the proof of Theorem~\ref{thm:H1}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}